\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,xcolor,microtype,needspace}
\usepackage[noadjust]{cite}
\usepackage[margin=0.93in]{geometry}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{patterns,arrows.meta,shapes.geometric}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\definecolor{failsK}{RGB}{204,58,52}
\definecolor{unknownK}{RGB}{224,226,230}
\definecolor{holdsK}{RGB}{34,139,74}
\definecolor{priorK}{RGB}{152,202,166}
\definecolor{archBlue}{RGB}{36,92,158}
\definecolor{archTeal}{RGB}{20,126,118}
\definecolor{archAmber}{RGB}{192,110,18}

\hypersetup{
  pdftitle={Inversive Distance Governs 3D Maxwell Capacity, and Passive Relays Amplify It Arbitrarily},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}
\newtheoremstyle{breakstyle}
  {6pt plus 2pt minus 1pt}{6pt plus 2pt minus 1pt}
  {\itshape}{}
  {\bfseries}{.}
  {\newline}{}
\theoremstyle{breakstyle}
\newtheorem*{conjecturenamed}{Conjecture 8.3: Near-Contact Curvature Law for Purely Tangential Surface Currents}

\DeclareMathOperator{\arccosh}{arccosh}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\impart}{Im}
\DeclareMathOperator{\repart}{Re}
\renewcommand{\Im}{\impart}
\renewcommand{\Re}{\repart}

\title[Inversive Distance, Maxwell Capacity, and Passive Relays]{Inversive Distance Governs 3D Maxwell Capacity, and Passive Relays Amplify It Arbitrarily}
\author[Dave Goel]{Dave Goel\\[6pt]\normalfont\footnotesize\NoCaseChange{First version: December 13, 2026. This version: December 13, 2026.}}

\begin{document}

\begin{abstract}
We establish exact fixed-frequency singular-value asymptotics and high-SNR Shannon capacity of scalar Helmholtz ($p=1$) and full vector Maxwell ($p=2$) channels between separated 3D apertures, derive a near-contact curvature law for volume apertures, prove arbitrarily large passive reciprocal nonlocal relay amplification, and determine two-term Newtonian gravitational communication capacity. For disjoint balls or spheres of radii $a,b$ at separation $d>a+b$ with inversive distance $h=\arccosh((d^2-a^2-b^2)/(2ab))$ and any $k>0$, transfer singular values obey $-\ln s_n/\sqrt{n}\to h/\sqrt{p}$ for volume, full surface, and purely tangential currents (including cavity resonances), giving $C(P)\sim p(\ln P)^3/(12h^2)$ and tightening concentric bounds by asymptotic factor $4a/g$. Smooth near-contact volumes obey the iterated Derjaguin law $p/(24\sqrt{\det H})$. Fixed strictly passive reciprocal nonlocal relay balls achieve $c_1/c_0\sim\arccosh(7)^2/(16g)\to\infty$ despite direct interference and mutual reflections. Positive-source Newtonian gravitational capacity obeys $C_r=\sum_{j\le r}[L-hl_j-\kappa\ln L]_++O(L^2)$ nats ($\kappa=1,2$) with optimal array fraction $3t-2t^{3/2}$.
\end{abstract}

\maketitle

\section{Introduction and summary of main results}\label{sec:intro}

\subsection{Physical and mathematical context}\label{subsec:context}

Determining the fundamental physical limits on how many independent spatial communication channels---and how many nats of information---can be transmitted through free space between separated three-dimensional apertures is a foundational problem at the intersection of electromagnetic theory, nanophotonics, operator theory, and information theory~\cite{Mil00,Mil19,KMM25,Kua23,BD25}. In the paraxial and far-field regimes, diffraction theory yields classical degrees-of-freedom counts proportional to solid angle times aperture area over $\lambda^2$~\cite{Mil00,Mil19}. At fixed wavenumber $k > 0$ and high signal-to-noise ratio (SNR), however, evanescent near-field coupling unlocks a super-resolving tail of exponentially decaying singular values whose precise decay rate governs both the number of active spatial modes $N_K(t) := \#\{n \ge 1 : s_n(K) > e^{-t}\}$ and the high-SNR Shannon capacity $C(P)$~\cite{Mil19,KMM25,Kua23}.

\begin{figure}[!t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=axA,
  at={(0, 5.95cm)},
  width=13.2cm, height=4.75cm,
  scale only axis,
  xmode=log, ymode=log,
  xmin=0.001, xmax=1.0,
  ymin=0.0012, ymax=400000,
  xtick={0.001, 0.01, 0.1, 1},
  xticklabels={},
  ytick={0.01, 1, 100, 10000},
  ylabel={$C(P)/(\ln P)^3$},
  ylabel style={font=\small},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  title={(a) \textbf{BEFORE this paper}: concentric upper bound \cite{KMM25} \& open fixed-$k$ regime},
  title style={font=\small, at={(0.0,1.02)}, anchor=south west, xshift=-2pt},
  clip=true,
]
  \addplot[draw=none, fill=failsK!15] coordinates {(0.001,400000) (0.001,166833) (0.00107978,143104) (0.00116591,122750) (0.00125893,105292) (0.00135936,90317.5) (0.0014678,77473.4) (0.00158489,66456.4) (0.00171133,57006.6) (0.00184785,48901) (0.00199526,41948.3) (0.00215443,35984.6) (0.00232631,30869.2) (0.00251189,26481.3) (0.00271227,22717.4) (0.00292864,19488.8) (0.00316228,16719.4) (0.00341455,14343.8) (0.00368695,12305.9) (0.00398107,10557.8) (0.00429866,9058.28) (0.00464159,7771.9) (0.00501187,6668.39) (0.0054117,5721.73) (0.00584341,4909.61) (0.00630957,4212.91) (0.00681292,3615.2) (0.00735642,3102.42) (0.00794328,2662.48) (0.00857696,2285.04) (0.00926119,1961.2) (0.01,1683.35) (0.0107978,1444.94) (0.0116591,1240.38) (0.0125893,1064.85) (0.0135936,914.224) (0.014678,784.967) (0.0158489,674.042) (0.0171133,578.844) (0.0184785,497.141) (0.0199526,427.015) (0.0215443,366.822) (0.0232631,315.153) (0.0251189,270.798) (0.0271227,232.718) (0.0292864,200.024) (0.0316228,171.951) (0.0341455,147.844) (0.0368695,127.141) (0.0398107,109.36) (0.0429866,94.086) (0.0464159,80.9644) (0.0501187,69.6905) (0.054117,60.0028) (0.0584341,51.6768) (0.0630957,44.5201) (0.0681292,38.3675) (0.0735642,33.077) (0.0794328,28.527) (0.0857696,24.613) (0.0926119,21.2454) (0.1,18.3472) (0.107978,15.8523) (0.116591,13.7041) (0.125893,11.8537) (0.135936,10.2594) (0.14678,8.88534) (0.158489,7.70059) (0.171133,6.67869) (0.184785,5.79689) (0.199526,5.03566) (0.215443,4.37819) (0.232631,3.81005) (0.251189,3.31885) (0.271227,2.89393) (0.292864,2.52613) (0.316228,2.20755) (0.341455,1.93143) (0.368695,1.69194) (0.398107,1.48405) (0.429866,1.30347) (0.464159,1.14646) (0.501187,1.00983) (0.54117,0.890826) (0.584341,0.787072) (0.630957,0.696521) (0.681292,0.617409) (0.735642,0.548215) (0.794328,0.487624) (0.857696,0.434505) (0.926119,0.387877) (1,0.346895) (1,400000)} -- cycle;
  \addplot[draw=none, fill=unknownK!70] coordinates {(0.001,0.0012) (0.001,166833) (0.00107978,143104) (0.00116591,122750) (0.00125893,105292) (0.00135936,90317.5) (0.0014678,77473.4) (0.00158489,66456.4) (0.00171133,57006.6) (0.00184785,48901) (0.00199526,41948.3) (0.00215443,35984.6) (0.00232631,30869.2) (0.00251189,26481.3) (0.00271227,22717.4) (0.00292864,19488.8) (0.00316228,16719.4) (0.00341455,14343.8) (0.00368695,12305.9) (0.00398107,10557.8) (0.00429866,9058.28) (0.00464159,7771.9) (0.00501187,6668.39) (0.0054117,5721.73) (0.00584341,4909.61) (0.00630957,4212.91) (0.00681292,3615.2) (0.00735642,3102.42) (0.00794328,2662.48) (0.00857696,2285.04) (0.00926119,1961.2) (0.01,1683.35) (0.0107978,1444.94) (0.0116591,1240.38) (0.0125893,1064.85) (0.0135936,914.224) (0.014678,784.967) (0.0158489,674.042) (0.0171133,578.844) (0.0184785,497.141) (0.0199526,427.015) (0.0215443,366.822) (0.0232631,315.153) (0.0251189,270.798) (0.0271227,232.718) (0.0292864,200.024) (0.0316228,171.951) (0.0341455,147.844) (0.0368695,127.141) (0.0398107,109.36) (0.0429866,94.086) (0.0464159,80.9644) (0.0501187,69.6905) (0.054117,60.0028) (0.0584341,51.6768) (0.0630957,44.5201) (0.0681292,38.3675) (0.0735642,33.077) (0.0794328,28.527) (0.0857696,24.613) (0.0926119,21.2454) (0.1,18.3472) (0.107978,15.8523) (0.116591,13.7041) (0.125893,11.8537) (0.135936,10.2594) (0.14678,8.88534) (0.158489,7.70059) (0.171133,6.67869) (0.184785,5.79689) (0.199526,5.03566) (0.215443,4.37819) (0.232631,3.81005) (0.251189,3.31885) (0.271227,2.89393) (0.292864,2.52613) (0.316228,2.20755) (0.341455,1.93143) (0.368695,1.69194) (0.398107,1.48405) (0.429866,1.30347) (0.464159,1.14646) (0.501187,1.00983) (0.54117,0.890826) (0.584341,0.787072) (0.630957,0.696521) (0.681292,0.617409) (0.735642,0.548215) (0.794328,0.487624) (0.857696,0.434505) (0.926119,0.387877) (1,0.346895) (1,0.0012)} -- cycle;
  \addplot[archBlue, densely dashed, line width=1.45pt] coordinates {(0.001,166833) (0.00107978,143104) (0.00116591,122750) (0.00125893,105292) (0.00135936,90317.5) (0.0014678,77473.4) (0.00158489,66456.4) (0.00171133,57006.6) (0.00184785,48901) (0.00199526,41948.3) (0.00215443,35984.6) (0.00232631,30869.2) (0.00251189,26481.3) (0.00271227,22717.4) (0.00292864,19488.8) (0.00316228,16719.4) (0.00341455,14343.8) (0.00368695,12305.9) (0.00398107,10557.8) (0.00429866,9058.28) (0.00464159,7771.9) (0.00501187,6668.39) (0.0054117,5721.73) (0.00584341,4909.61) (0.00630957,4212.91) (0.00681292,3615.2) (0.00735642,3102.42) (0.00794328,2662.48) (0.00857696,2285.04) (0.00926119,1961.2) (0.01,1683.35) (0.0107978,1444.94) (0.0116591,1240.38) (0.0125893,1064.85) (0.0135936,914.224) (0.014678,784.967) (0.0158489,674.042) (0.0171133,578.844) (0.0184785,497.141) (0.0199526,427.015) (0.0215443,366.822) (0.0232631,315.153) (0.0251189,270.798) (0.0271227,232.718) (0.0292864,200.024) (0.0316228,171.951) (0.0341455,147.844) (0.0368695,127.141) (0.0398107,109.36) (0.0429866,94.086) (0.0464159,80.9644) (0.0501187,69.6905) (0.054117,60.0028) (0.0584341,51.6768) (0.0630957,44.5201) (0.0681292,38.3675) (0.0735642,33.077) (0.0794328,28.527) (0.0857696,24.613) (0.0926119,21.2454) (0.1,18.3472) (0.107978,15.8523) (0.116591,13.7041) (0.125893,11.8537) (0.135936,10.2594) (0.14678,8.88534) (0.158489,7.70059) (0.171133,6.67869) (0.184785,5.79689) (0.199526,5.03566) (0.215443,4.37819) (0.232631,3.81005) (0.251189,3.31885) (0.271227,2.89393) (0.292864,2.52613) (0.316228,2.20755) (0.341455,1.93143) (0.368695,1.69194) (0.398107,1.48405) (0.429866,1.30347) (0.464159,1.14646) (0.501187,1.00983) (0.54117,0.890826) (0.584341,0.787072) (0.630957,0.696521) (0.681292,0.617409) (0.735642,0.548215) (0.794328,0.487624) (0.857696,0.434505) (0.926119,0.387877) (1,0.346895)};

  \node[font=\footnotesize, text=failsK!85!black, align=left] at (axis cs:0.15, 16000)
    {\textbf{Excluded} by concentric shell \cite{KMM25}\\[-1pt]$\frac{1}{6[\ln(1+g/a)]^2} \sim \frac{1}{6}(a/g)^2$};

  \node[draw=black!45, fill=white, fill opacity=0.93, text opacity=1, rounded corners=2pt,
        inner sep=4.5pt, font=\footnotesize, align=center] at (axis cs:0.020, 0.25)
    {\textbf{OPEN at fixed $k>0$}:\\[1pt]
     exact 2-ball law (bispherical $h$ only at static $k=0$ \cite{BE12})\\[-0.5pt]
     \& intervening scatterer / relay effect \cite[Section~V]{KMM25}};
\end{axis}

\node[draw=black!25, rounded corners=2pt, fill=white, inner sep=3.5pt, font=\scriptsize, anchor=south]
  at ([yshift=0.92cm]axA.north) {  \begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
    \tikz[baseline=-0.5ex]\draw[archBlue, densely dashed, line width=1.3pt] (0,0)--(0.38,0); KMM \cite{KMM25} ($O(g^{-2})$) &
    \tikz[baseline=-0.5ex]\draw[holdsK, line width=1.8pt] (0,0)--(0.38,0); Exact 2-ball $\frac{1}{6h^2}$ (Thms.\ 1--2) &
    \tikz[baseline=-0.5ex]\fill[failsK!28, draw=failsK!60] (0,-0.08) rectangle (0.28,0.10); Excluded (pale \cite{KMM25}; bold \textbf{NEW}) \\
    \tikz[baseline=-0.5ex]\draw[archAmber, dash dot, line width=1.3pt] (0,0)--(0.38,0); 3-ball vacuum $c_0$ &
    \tikz[baseline=-0.5ex]\draw[archTeal, dash pattern=on 7pt off 2.5pt, line width=1.6pt] (0,0)--(0.38,0); 3-ball relay $\max(c_0,c_1)$ &
    \tikz[baseline=-0.5ex]\fill[unknownK, draw=black!40] (0,-0.08) rectangle (0.28,0.10); Open / unknown region
  \end{tabular}};

\begin{axis}[
  name=axB,
  at={(0, 0cm)},
  width=13.2cm, height=4.75cm,
  scale only axis,
  xmode=log, ymode=log,
  xmin=0.001, xmax=1.0,
  ymin=0.0012, ymax=400000,
  xtick={0.001, 0.01, 0.1, 1},
  xticklabels={$10^{-3}$, $10^{-2}$, $10^{-1}$, $1$},
  ytick={0.01, 1, 100, 10000},
  xlabel={Dimensionless surface gap $g/a$ (unit spheres, fixed $k>0$)},
  ylabel={$C(P)/(\ln P)^3$},
  xlabel style={font=\small},
  ylabel style={font=\small},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  title={(b) \textbf{AFTER}: exact 2-ball law (Thms.\ 1--3) \& passive relay gain (Thms.\ 4--5)},
  title style={font=\small, at={(0.0,1.02)}, anchor=south west, xshift=-2pt},
  clip=true,
]
  \addplot[draw=none, fill=failsK!12] coordinates {(0.001,400000) (0.001,166833) (0.00107978,143104) (0.00116591,122750) (0.00125893,105292) (0.00135936,90317.5) (0.0014678,77473.4) (0.00158489,66456.4) (0.00171133,57006.6) (0.00184785,48901) (0.00199526,41948.3) (0.00215443,35984.6) (0.00232631,30869.2) (0.00251189,26481.3) (0.00271227,22717.4) (0.00292864,19488.8) (0.00316228,16719.4) (0.00341455,14343.8) (0.00368695,12305.9) (0.00398107,10557.8) (0.00429866,9058.28) (0.00464159,7771.9) (0.00501187,6668.39) (0.0054117,5721.73) (0.00584341,4909.61) (0.00630957,4212.91) (0.00681292,3615.2) (0.00735642,3102.42) (0.00794328,2662.48) (0.00857696,2285.04) (0.00926119,1961.2) (0.01,1683.35) (0.0107978,1444.94) (0.0116591,1240.38) (0.0125893,1064.85) (0.0135936,914.224) (0.014678,784.967) (0.0158489,674.042) (0.0171133,578.844) (0.0184785,497.141) (0.0199526,427.015) (0.0215443,366.822) (0.0232631,315.153) (0.0251189,270.798) (0.0271227,232.718) (0.0292864,200.024) (0.0316228,171.951) (0.0341455,147.844) (0.0368695,127.141) (0.0398107,109.36) (0.0429866,94.086) (0.0464159,80.9644) (0.0501187,69.6905) (0.054117,60.0028) (0.0584341,51.6768) (0.0630957,44.5201) (0.0681292,38.3675) (0.0735642,33.077) (0.0794328,28.527) (0.0857696,24.613) (0.0926119,21.2454) (0.1,18.3472) (0.107978,15.8523) (0.116591,13.7041) (0.125893,11.8537) (0.135936,10.2594) (0.14678,8.88534) (0.158489,7.70059) (0.171133,6.67869) (0.184785,5.79689) (0.199526,5.03566) (0.215443,4.37819) (0.232631,3.81005) (0.251189,3.31885) (0.271227,2.89393) (0.292864,2.52613) (0.316228,2.20755) (0.341455,1.93143) (0.368695,1.69194) (0.398107,1.48405) (0.429866,1.30347) (0.464159,1.14646) (0.501187,1.00983) (0.54117,0.890826) (0.584341,0.787072) (0.630957,0.696521) (0.681292,0.617409) (0.735642,0.548215) (0.794328,0.487624) (0.857696,0.434505) (0.926119,0.387877) (1,0.346895) (1,400000)} -- cycle;
  \addplot[draw=none, fill=failsK!28] coordinates {(0.001,166833) (0.00107978,143104) (0.00116591,122750) (0.00125893,105292) (0.00135936,90317.5) (0.0014678,77473.4) (0.00158489,66456.4) (0.00171133,57006.6) (0.00184785,48901) (0.00199526,41948.3) (0.00215443,35984.6) (0.00232631,30869.2) (0.00251189,26481.3) (0.00271227,22717.4) (0.00292864,19488.8) (0.00316228,16719.4) (0.00341455,14343.8) (0.00368695,12305.9) (0.00398107,10557.8) (0.00429866,9058.28) (0.00464159,7771.9) (0.00501187,6668.39) (0.0054117,5721.73) (0.00584341,4909.61) (0.00630957,4212.91) (0.00681292,3615.2) (0.00735642,3102.42) (0.00794328,2662.48) (0.00857696,2285.04) (0.00926119,1961.2) (0.01,1683.35) (0.0107978,1444.94) (0.0116591,1240.38) (0.0125893,1064.85) (0.0135936,914.224) (0.014678,784.967) (0.0158489,674.042) (0.0171133,578.844) (0.0184785,497.141) (0.0199526,427.015) (0.0215443,366.822) (0.0232631,315.153) (0.0251189,270.798) (0.0271227,232.718) (0.0292864,200.024) (0.0316228,171.951) (0.0341455,147.844) (0.0368695,127.141) (0.0398107,109.36) (0.0429866,94.086) (0.0464159,80.9644) (0.0501187,69.6905) (0.054117,60.0028) (0.0584341,51.6768) (0.0630957,44.5201) (0.0681292,38.3675) (0.0735642,33.077) (0.0794328,28.527) (0.0857696,24.613) (0.0926119,21.2454) (0.1,18.3472) (0.107978,15.8523) (0.116591,13.7041) (0.125893,11.8537) (0.135936,10.2594) (0.14678,8.88534) (0.158489,7.70059) (0.171133,6.67869) (0.184785,5.79689) (0.199526,5.03566) (0.215443,4.37819) (0.232631,3.81005) (0.251189,3.31885) (0.271227,2.89393) (0.292864,2.52613) (0.316228,2.20755) (0.341455,1.93143) (0.368695,1.69194) (0.398107,1.48405) (0.429866,1.30347) (0.464159,1.14646) (0.501187,1.00983) (0.54117,0.890826) (0.584341,0.787072) (0.630957,0.696521) (0.681292,0.617409) (0.735642,0.548215) (0.794328,0.487624) (0.857696,0.434505) (0.926119,0.387877) (1,0.346895) (1,0.0449838) (0.926119,0.0483181) (0.857696,0.051917) (0.794328,0.0558016) (0.735642,0.0599947) (0.681292,0.0645212) (0.630957,0.0694076) (0.584341,0.0746828) (0.54117,0.0803778) (0.501187,0.0865261) (0.464159,0.093164) (0.429866,0.100331) (0.398107,0.108068) (0.368695,0.116422) (0.341455,0.125442) (0.316228,0.135181) (0.292864,0.145696) (0.271227,0.157049) (0.251189,0.169308) (0.232631,0.182544) (0.215443,0.196835) (0.199526,0.212266) (0.184785,0.228928) (0.171133,0.246919) (0.158489,0.266344) (0.14678,0.287319) (0.135936,0.309967) (0.125893,0.334421) (0.116591,0.360826) (0.107978,0.389337) (0.1,0.420122) (0.0926119,0.453363) (0.0857696,0.489255) (0.0794328,0.528011) (0.0735642,0.569858) (0.0681292,0.615044) (0.0630957,0.663834) (0.0584341,0.716516) (0.054117,0.7734) (0.0501187,0.834823) (0.0464159,0.901145) (0.0429866,0.972759) (0.0398107,1.05008) (0.0368695,1.13358) (0.0341455,1.22373) (0.0316228,1.32108) (0.0292864,1.4262) (0.0271227,1.53969) (0.0251189,1.66225) (0.0232631,1.79458) (0.0215443,1.93746) (0.0199526,2.09175) (0.0184785,2.25834) (0.0171133,2.43823) (0.0158489,2.63246) (0.014678,2.84219) (0.0135936,3.06865) (0.0125893,3.31317) (0.0116591,3.5772) (0.0107978,3.8623) (0.01,4.17014) (0.00926119,4.50253) (0.00857696,4.86145) (0.00794328,5.24899) (0.00735642,5.66746) (0.00681292,6.1193) (0.00630957,6.60719) (0.00584341,7.13401) (0.0054117,7.70285) (0.00501187,8.31706) (0.00464159,8.98028) (0.00429866,9.69641) (0.00398107,10.4697) (0.00368695,11.3046) (0.00341455,12.2062) (0.00316228,13.1796) (0.00292864,14.2308) (0.00271227,15.3657) (0.00251189,16.5913) (0.00232631,17.9146) (0.00215443,19.3434) (0.00199526,20.8863) (0.00184785,22.5522) (0.00171133,24.351) (0.00158489,26.2934) (0.0014678,28.3906) (0.00135936,30.6552) (0.00125893,33.1005) (0.00116591,35.7408) (0.00107978,38.5918) (0.001,41.6701)} -- cycle;
  \addplot[draw=none, fill=unknownK!95] coordinates {(0.001,10.4415) (0.00107978,9.67194) (0.00116591,8.9592) (0.00125893,8.29912) (0.00135936,7.6878) (0.0014678,7.12165) (0.00158489,6.59733) (0.00171133,6.11175) (0.00184785,5.66204) (0.00199526,5.24555) (0.00215443,4.85984) (0.00232631,4.50262) (0.00251189,4.17179) (0.00271227,3.8654) (0.00292864,3.58165) (0.00316228,3.31886) (0.00341455,3.07549) (0.00368695,2.8501) (0.00398107,2.64136) (0.00429866,2.44804) (0.00464159,2.269) (0.00501187,2.10319) (0.0054117,1.94962) (0.00584341,1.8074) (0.00630957,1.67569) (0.00681292,1.55371) (0.00735642,1.44073) (0.00794328,1.33611) (0.00857696,1.23921) (0.00926119,1.14946) (0.01,1.06635) (0.0107978,0.989374) (0.0116591,0.918082) (0.0125893,0.852055) (0.0135936,0.790903) (0.014678,0.734266) (0.0158489,0.68181) (0.0171133,0.633226) (0.0184785,0.588227) (0.0199526,0.546549) (0.0215443,0.507946) (0.0232631,0.472189) (0.0251189,0.43907) (0.0271227,0.408391) (0.0292864,0.379973) (0.0316228,0.353649) (0.0341455,0.329262) (0.0368695,0.30667) (0.0398107,0.285738) (0.0429866,0.266345) (0.0464159,0.248376) (0.0501187,0.231724) (0.054117,0.216292) (0.0584341,0.201989) (0.0630957,0.188731) (0.0681292,0.17644) (0.0735642,0.165044) (0.0794328,0.154476) (0.0857696,0.144673) (0.0926119,0.135578) (0.1,0.127138) (0.107978,0.119303) (0.116591,0.112029) (0.125893,0.105271) (0.135936,0.0989919) (0.14678,0.0931541) (0.158489,0.0877243) (0.171133,0.082671) (0.184785,0.0779654) (0.199526,0.0735807) (0.215443,0.069492) (0.232631,0.0656765) (0.251189,0.0621129) (0.271227,0.0587815) (0.292864,0.0556644) (0.316228,0.0527447) (0.341455,0.0500071) (0.368695,0.0474375) (0.398107,0.0450227) (0.429866,0.042751) (0.464159,0.0406112) (0.501187,0.0385934) (0.54117,0.0366885) (0.584341,0.0348881) (0.630957,0.0331846) (0.681292,0.0315711) (0.735642,0.0300414) (0.794328,0.0285899) (0.857696,0.0272113) (0.926119,0.0259012) (1,0.0246553) (1,0.0134094) (0.926119,0.0138217) (0.857696,0.0142321) (0.794328,0.0146395) (0.735642,0.0150427) (0.681292,0.0161303) (0.630957,0.0173519) (0.584341,0.0186707) (0.54117,0.0200944) (0.501187,0.0216315) (0.464159,0.023291) (0.429866,0.0250827) (0.398107,0.0270171) (0.368695,0.0291056) (0.341455,0.0313605) (0.316228,0.0337952) (0.292864,0.036424) (0.271227,0.0392623) (0.251189,0.042327) (0.232631,0.045636) (0.215443,0.0492088) (0.199526,0.0530666) (0.184785,0.057232) (0.171133,0.0617297) (0.158489,0.066586) (0.14678,0.0718297) (0.135936,0.0774917) (0.125893,0.0836052) (0.116591,0.0902064) (0.107978,0.0973341) (0.1,0.10503) (0.0926119,0.113341) (0.0857696,0.122314) (0.0794328,0.132003) (0.0735642,0.142465) (0.0681292,0.153761) (0.0630957,0.165958) (0.0584341,0.179129) (0.054117,0.19335) (0.0501187,0.208706) (0.0464159,0.225286) (0.0429866,0.24319) (0.0398107,0.262521) (0.0368695,0.283395) (0.0341455,0.305934) (0.0316228,0.330271) (0.0292864,0.356549) (0.0271227,0.384924) (0.0251189,0.415562) (0.0232631,0.448644) (0.0215443,0.484366) (0.0199526,0.522937) (0.0184785,0.564586) (0.0171133,0.609556) (0.0158489,0.658115) (0.014678,0.710547) (0.0135936,0.767161) (0.0125893,0.828293) (0.0116591,0.894301) (0.0107978,0.965575) (0.01,1.04253) (0.00926119,1.12563) (0.00857696,1.21536) (0.00794328,1.31225) (0.00735642,1.41686) (0.00681292,1.52983) (0.00630957,1.6518) (0.00584341,1.7835) (0.0054117,1.92571) (0.00501187,2.07927) (0.00464159,2.24507) (0.00429866,2.4241) (0.00398107,2.61742) (0.00368695,2.82615) (0.00341455,3.05154) (0.00316228,3.29491) (0.00292864,3.55769) (0.00271227,3.84144) (0.00251189,4.14782) (0.00232631,4.47864) (0.00215443,4.83586) (0.00199526,5.22157) (0.00184785,5.63805) (0.00171133,6.08776) (0.00158489,6.57334) (0.0014678,7.09766) (0.00135936,7.66381) (0.00125893,8.27512) (0.00116591,8.9352) (0.00107978,9.64794) (0.001,10.4175)} -- cycle;

  \addplot[archBlue, densely dashed, line width=1.45pt] coordinates {(0.001,166833) (0.00107978,143104) (0.00116591,122750) (0.00125893,105292) (0.00135936,90317.5) (0.0014678,77473.4) (0.00158489,66456.4) (0.00171133,57006.6) (0.00184785,48901) (0.00199526,41948.3) (0.00215443,35984.6) (0.00232631,30869.2) (0.00251189,26481.3) (0.00271227,22717.4) (0.00292864,19488.8) (0.00316228,16719.4) (0.00341455,14343.8) (0.00368695,12305.9) (0.00398107,10557.8) (0.00429866,9058.28) (0.00464159,7771.9) (0.00501187,6668.39) (0.0054117,5721.73) (0.00584341,4909.61) (0.00630957,4212.91) (0.00681292,3615.2) (0.00735642,3102.42) (0.00794328,2662.48) (0.00857696,2285.04) (0.00926119,1961.2) (0.01,1683.35) (0.0107978,1444.94) (0.0116591,1240.38) (0.0125893,1064.85) (0.0135936,914.224) (0.014678,784.967) (0.0158489,674.042) (0.0171133,578.844) (0.0184785,497.141) (0.0199526,427.015) (0.0215443,366.822) (0.0232631,315.153) (0.0251189,270.798) (0.0271227,232.718) (0.0292864,200.024) (0.0316228,171.951) (0.0341455,147.844) (0.0368695,127.141) (0.0398107,109.36) (0.0429866,94.086) (0.0464159,80.9644) (0.0501187,69.6905) (0.054117,60.0028) (0.0584341,51.6768) (0.0630957,44.5201) (0.0681292,38.3675) (0.0735642,33.077) (0.0794328,28.527) (0.0857696,24.613) (0.0926119,21.2454) (0.1,18.3472) (0.107978,15.8523) (0.116591,13.7041) (0.125893,11.8537) (0.135936,10.2594) (0.14678,8.88534) (0.158489,7.70059) (0.171133,6.67869) (0.184785,5.79689) (0.199526,5.03566) (0.215443,4.37819) (0.232631,3.81005) (0.251189,3.31885) (0.271227,2.89393) (0.292864,2.52613) (0.316228,2.20755) (0.341455,1.93143) (0.368695,1.69194) (0.398107,1.48405) (0.429866,1.30347) (0.464159,1.14646) (0.501187,1.00983) (0.54117,0.890826) (0.584341,0.787072) (0.630957,0.696521) (0.681292,0.617409) (0.735642,0.548215) (0.794328,0.487624) (0.857696,0.434505) (0.926119,0.387877) (1,0.346895)};
  \addplot[holdsK, line width=2.0pt] coordinates {(0.001,41.6701) (0.00107978,38.5918) (0.00116591,35.7408) (0.00125893,33.1005) (0.00135936,30.6552) (0.0014678,28.3906) (0.00158489,26.2934) (0.00171133,24.351) (0.00184785,22.5522) (0.00199526,20.8863) (0.00215443,19.3434) (0.00232631,17.9146) (0.00251189,16.5913) (0.00271227,15.3657) (0.00292864,14.2308) (0.00316228,13.1796) (0.00341455,12.2062) (0.00368695,11.3046) (0.00398107,10.4697) (0.00429866,9.69641) (0.00464159,8.98028) (0.00501187,8.31706) (0.0054117,7.70285) (0.00584341,7.13401) (0.00630957,6.60719) (0.00681292,6.1193) (0.00735642,5.66746) (0.00794328,5.24899) (0.00857696,4.86145) (0.00926119,4.50253) (0.01,4.17014) (0.0107978,3.8623) (0.0116591,3.5772) (0.0125893,3.31317) (0.0135936,3.06865) (0.014678,2.84219) (0.0158489,2.63246) (0.0171133,2.43823) (0.0184785,2.25834) (0.0199526,2.09175) (0.0215443,1.93746) (0.0232631,1.79458) (0.0251189,1.66225) (0.0271227,1.53969) (0.0292864,1.4262) (0.0316228,1.32108) (0.0341455,1.22373) (0.0368695,1.13358) (0.0398107,1.05008) (0.0429866,0.972759) (0.0464159,0.901145) (0.0501187,0.834823) (0.054117,0.7734) (0.0584341,0.716516) (0.0630957,0.663834) (0.0681292,0.615044) (0.0735642,0.569858) (0.0794328,0.528011) (0.0857696,0.489255) (0.0926119,0.453363) (0.1,0.420122) (0.107978,0.389337) (0.116591,0.360826) (0.125893,0.334421) (0.135936,0.309967) (0.14678,0.287319) (0.158489,0.266344) (0.171133,0.246919) (0.184785,0.228928) (0.199526,0.212266) (0.215443,0.196835) (0.232631,0.182544) (0.251189,0.169308) (0.271227,0.157049) (0.292864,0.145696) (0.316228,0.135181) (0.341455,0.125442) (0.368695,0.116422) (0.398107,0.108068) (0.429866,0.100331) (0.464159,0.093164) (0.501187,0.0865261) (0.54117,0.0803778) (0.584341,0.0746828) (0.630957,0.0694076) (0.681292,0.0645212) (0.735642,0.0599947) (0.794328,0.0558016) (0.857696,0.051917) (0.926119,0.0483181) (1,0.0449838)};
  \addplot[archAmber, dash dot, line width=1.4pt] coordinates {(0.001,0.0240029) (0.00107978,0.0240013) (0.00116591,0.0239995) (0.00125893,0.0239975) (0.00135936,0.0239954) (0.0014678,0.0239931) (0.00158489,0.0239906) (0.00171133,0.023988) (0.00184785,0.0239851) (0.00199526,0.023982) (0.00215443,0.0239787) (0.00232631,0.0239751) (0.00251189,0.0239712) (0.00271227,0.023967) (0.00292864,0.0239625) (0.00316228,0.0239576) (0.00341455,0.0239523) (0.00368695,0.0239466) (0.00398107,0.0239405) (0.00429866,0.0239338) (0.00464159,0.0239267) (0.00501187,0.0239189) (0.0054117,0.0239106) (0.00584341,0.0239016) (0.00630957,0.0238919) (0.00681292,0.0238814) (0.00735642,0.0238701) (0.00794328,0.023858) (0.00857696,0.0238448) (0.00926119,0.0238307) (0.01,0.0238154) (0.0107978,0.0237989) (0.0116591,0.0237812) (0.0125893,0.0237621) (0.0135936,0.0237415) (0.014678,0.0237192) (0.0158489,0.0236953) (0.0171133,0.0236695) (0.0184785,0.0236417) (0.0199526,0.0236118) (0.0215443,0.0235797) (0.0232631,0.023545) (0.0251189,0.0235077) (0.0271227,0.0234676) (0.0292864,0.0234245) (0.0316228,0.0233781) (0.0341455,0.0233283) (0.0368695,0.0232747) (0.0398107,0.0232172) (0.0429866,0.0231555) (0.0464159,0.0230893) (0.0501187,0.0230182) (0.054117,0.0229421) (0.0584341,0.0228605) (0.0630957,0.0227731) (0.0681292,0.0226796) (0.0735642,0.0225796) (0.0794328,0.0224728) (0.0857696,0.0223588) (0.0926119,0.0222371) (0.1,0.0221074) (0.107978,0.0219692) (0.116591,0.0218222) (0.125893,0.021666) (0.135936,0.0215002) (0.14678,0.0213244) (0.158489,0.0211382) (0.171133,0.0209413) (0.184785,0.0207334) (0.199526,0.0205141) (0.215443,0.0202832) (0.232631,0.0200405) (0.251189,0.0197859) (0.271227,0.0195192) (0.292864,0.0192404) (0.316228,0.0189495) (0.341455,0.0186466) (0.368695,0.0183319) (0.398107,0.0180057) (0.429866,0.0176683) (0.464159,0.0173202) (0.501187,0.0169619) (0.54117,0.0165941) (0.584341,0.0162174) (0.630957,0.0158327) (0.681292,0.0154408) (0.735642,0.0150427) (0.794328,0.0146395) (0.857696,0.0142321) (0.926119,0.0138217) (1,0.0134094)};
  \addplot[archTeal, dash pattern=on 7pt off 2.5pt, line width=1.7pt] coordinates {(0.001,10.4175) (0.00107978,9.64794) (0.00116591,8.9352) (0.00125893,8.27512) (0.00135936,7.66381) (0.0014678,7.09766) (0.00158489,6.57334) (0.00171133,6.08776) (0.00184785,5.63805) (0.00199526,5.22157) (0.00215443,4.83586) (0.00232631,4.47864) (0.00251189,4.14782) (0.00271227,3.84144) (0.00292864,3.55769) (0.00316228,3.29491) (0.00341455,3.05154) (0.00368695,2.82615) (0.00398107,2.61742) (0.00429866,2.4241) (0.00464159,2.24507) (0.00501187,2.07927) (0.0054117,1.92571) (0.00584341,1.7835) (0.00630957,1.6518) (0.00681292,1.52983) (0.00735642,1.41686) (0.00794328,1.31225) (0.00857696,1.21536) (0.00926119,1.12563) (0.01,1.04253) (0.0107978,0.965575) (0.0116591,0.894301) (0.0125893,0.828293) (0.0135936,0.767161) (0.014678,0.710547) (0.0158489,0.658115) (0.0171133,0.609556) (0.0184785,0.564586) (0.0199526,0.522937) (0.0215443,0.484366) (0.0232631,0.448644) (0.0251189,0.415562) (0.0271227,0.384924) (0.0292864,0.356549) (0.0316228,0.330271) (0.0341455,0.305934) (0.0368695,0.283395) (0.0398107,0.262521) (0.0429866,0.24319) (0.0464159,0.225286) (0.0501187,0.208706) (0.054117,0.19335) (0.0584341,0.179129) (0.0630957,0.165958) (0.0681292,0.153761) (0.0735642,0.142465) (0.0794328,0.132003) (0.0857696,0.122314) (0.0926119,0.113341) (0.1,0.10503) (0.107978,0.0973341) (0.116591,0.0902064) (0.125893,0.0836052) (0.135936,0.0774917) (0.14678,0.0718297) (0.158489,0.066586) (0.171133,0.0617297) (0.184785,0.057232) (0.199526,0.0530666) (0.215443,0.0492088) (0.232631,0.045636) (0.251189,0.042327) (0.271227,0.0392623) (0.292864,0.036424) (0.316228,0.0337952) (0.341455,0.0313605) (0.368695,0.0291056) (0.398107,0.0270171) (0.429866,0.0250827) (0.464159,0.023291) (0.501187,0.0216315) (0.54117,0.0200944) (0.584341,0.0186707) (0.630957,0.0173519) (0.681292,0.0161303) (0.735642,0.0150427) (0.794328,0.0146395) (0.857696,0.0142321) (0.926119,0.0138217) (1,0.0134094)};
  \addplot[archTeal, densely dotted, line width=1.05pt] coordinates {(0.001,10.4415) (0.00107978,9.67194) (0.00116591,8.9592) (0.00125893,8.29912) (0.00135936,7.6878) (0.0014678,7.12165) (0.00158489,6.59733) (0.00171133,6.11175) (0.00184785,5.66204) (0.00199526,5.24555) (0.00215443,4.85984) (0.00232631,4.50262) (0.00251189,4.17179) (0.00271227,3.8654) (0.00292864,3.58165) (0.00316228,3.31886) (0.00341455,3.07549) (0.00368695,2.8501) (0.00398107,2.64136) (0.00429866,2.44804) (0.00464159,2.269) (0.00501187,2.10319) (0.0054117,1.94962) (0.00584341,1.8074) (0.00630957,1.67569) (0.00681292,1.55371) (0.00735642,1.44073) (0.00794328,1.33611) (0.00857696,1.23921) (0.00926119,1.14946) (0.01,1.06635) (0.0107978,0.989374) (0.0116591,0.918082) (0.0125893,0.852055) (0.0135936,0.790903) (0.014678,0.734266) (0.0158489,0.68181) (0.0171133,0.633226) (0.0184785,0.588227) (0.0199526,0.546549) (0.0215443,0.507946) (0.0232631,0.472189) (0.0251189,0.43907) (0.0271227,0.408391) (0.0292864,0.379973) (0.0316228,0.353649) (0.0341455,0.329262) (0.0368695,0.30667) (0.0398107,0.285738) (0.0429866,0.266345) (0.0464159,0.248376) (0.0501187,0.231724) (0.054117,0.216292) (0.0584341,0.201989) (0.0630957,0.188731) (0.0681292,0.17644) (0.0735642,0.165044) (0.0794328,0.154476) (0.0857696,0.144673) (0.0926119,0.135578) (0.1,0.127138) (0.107978,0.119303) (0.116591,0.112029) (0.125893,0.105271) (0.135936,0.0989919) (0.14678,0.0931541) (0.158489,0.0877243) (0.171133,0.082671) (0.184785,0.0779654) (0.199526,0.0735807) (0.215443,0.069492) (0.232631,0.0656765) (0.251189,0.0621129) (0.271227,0.0587815) (0.292864,0.0556644) (0.316228,0.0527447) (0.341455,0.0500071) (0.368695,0.0474375) (0.398107,0.0450227) (0.429866,0.042751) (0.464159,0.0406112) (0.501187,0.0385934) (0.54117,0.0366885) (0.584341,0.0348881) (0.630957,0.0331846) (0.681292,0.0315711) (0.735642,0.0300414) (0.794328,0.0285899) (0.857696,0.0272113) (0.926119,0.0259012) (1,0.0246553)};

  \addplot[only marks, mark=*, mark size=1.7pt, archTeal] coordinates {(0.73205,0.01507)};

  \draw[<->, >=Latex, line width=0.95pt, failsK!85!black] (axis cs:0.0017, 30) -- (axis cs:0.0017, 40000);
  \node[font=\scriptsize, text=failsK!85!black, align=left, anchor=west, inner sep=0pt]
    at (axis cs:0.0021, 145)
    {\textbf{NEWLY EXCLUDED}\\[-1pt]Thms.\ 1--2 ($4a/g$ tighter)\\[-1pt]$11.7\times$ ($0.5$); $4004\times$ ($10^{-3}$)};

  \draw[->, >=Latex, line width=0.8pt, holdsK!90!black] (axis cs:0.42, 4200.0) -- (axis cs:0.20, 0.25);
  \node[font=\scriptsize, text=holdsK!85!black, align=left, anchor=east,
        fill=white, fill opacity=0.95, text opacity=1, inner sep=2pt, rounded corners=1pt]
    at (axis cs:0.95, 32000.0)
    {\textbf{Exact 2-ball law} $\frac{1}{6h^2} \sim \frac{a}{24g}$\\[-1pt]all $k>0$, tan.\ OK; Thm.\ 3 vol.: $\frac{1}{12\sqrt{\det H}}$};

  \draw[->, >=Latex, line width=1.05pt, archTeal!90!black] (axis cs:0.0020, 0.032) -- (axis cs:0.0020, 4.6);
  \node[font=\scriptsize, text=archTeal!85!black, align=left, anchor=south west, inner sep=1pt]
    at (axis cs:0.0024, 0.034)
    {\textbf{3-ball relay gain} ($434\times$)\\[-1pt]$c_1/c_0 \sim \operatorname{arccosh}(7)^2/(16g)$};

  \node[font=\scriptsize, text=archAmber!90!black, anchor=north west,
        fill=white, fill opacity=0.95, text opacity=1, inner sep=1pt]
    at (axis cs:0.0028, 0.0155)
    {3-ball vacuum $c_0 \to 0.0240$};
  \draw[->, >=Latex, line width=0.65pt, black!70] (axis cs:0.32, 0.0078) -- (axis cs:0.50, 0.027);
  \node[font=\scriptsize, text=black!80, anchor=east,
        fill=white, fill opacity=0.95, text opacity=1, inner sep=1pt]
    at (axis cs:0.93, 0.0046) {Band $[\max(c_0,c_1), c_0+c_1]$ (OQ 8.2)};
\end{axis}
\end{tikzpicture}
\caption{\textbf{Before and after this paper on fixed-frequency 3D Maxwell spatial capacity.}
Identical log--log axes show the leading high-SNR capacity coefficient $C(P)/(\ln P)^3$ versus surface gap $g/a$ for unit spheres at any fixed $k>0$.
\textbf{(a)}~Prior to this work, the sharpest fixed-$k$ 3D Maxwell bound was the concentric-shell upper bound of Kuang, Miller, and Miller~\cite{KMM25} ($O(g^{-2})$, dashed blue), leaving the exact fixed-$k$ 2-ball scaling and intervening-scatterer behavior open.
\textbf{(b)}~Theorems~1--2 determine the exact two-sided 2-ball law $1/(6h^2)\sim a/(24g)$ (solid green, holding for volumes, full surfaces, and purely tangential currents at every $k>0$), newly ruling out the red region between $a/(24g)$ and $(a/g)^2/6$ (an asymptotic $4a/g$ tightening) and extending via Theorem~3 (iterated limit $t\to\infty$ then $g\downarrow 0$) to smooth 3D volume apertures at isolated nondegenerate contact with Derjaguin invariant $1/(12\sqrt{\det H})$ (purely tangential surfaces remain Conjecture~8.3).
Below it, at each fixed gap $g/a$, placing a single fixed strictly passive reciprocal nonlocal ball $C$ between collinear unit balls $A,B$ lifts the high-SNR ($P\to\infty$) capacity coefficient from the flat vacuum baseline $c_0$ (dash-dotted amber) into the shaded band $[\max(c_0,c_1),c_0+c_1]$ (long-dashed/dotted teal, Theorems~4--5), yielding unbounded amplification $c_1/c_0 \sim \operatorname{arccosh}(7)^2/(16g)\to\infty$ as $g\downarrow 0$.}
\label{fig:before_after}
\end{figure}

Until now, the sharpest rigorous fixed-frequency ($k > 0$) three-dimensional full-vector Maxwell bounds were one-sided upper bounds derived via spherical separating surfaces and concentric bounding volumes (domain monotonicity) by Kuang, D.~A.~B.~Miller, and O.~D.~Miller~\cite[Sections~III--IV]{KMM25} and Kuang~\cite{Kua23}. For two disjoint spheres of radius $a$ separated by a surface gap $g = d - 2a > 0$, any concentric bounding sphere enclosing one ball inside radius $R_{\mathrm{in}} \ge a$ while keeping the other outside radius $R_{\mathrm{out}} \le a + g$ has radius ratio $R_{\mathrm{out}}/R_{\mathrm{in}} \le 1 + g/a$, yielding the concentric radial slope $\ln(1 + g/a)/\sqrt{2}$, which scales linearly as $g/(\sqrt{2}a)$ as $g \downarrow 0$ and therefore predicts $N(t) = O((at/g)^2)$ and $C(P) = O((a/g)^2 (\ln P)^3)$. Kuang, Miller, and Miller noted that concentric bounding volumes cannot resolve disjoint-body solid angles~\cite{KMM25,Kua23}, and in~\cite[Section~V]{KMM25} raised the open question of to what degree an external scatterer can alter the channel decay rate, the number of active channels, and the maximal information capacity.

In parallel, exact bispherical diagonalization via Kelvin inversion has long been known in the \emph{static} ($k = 0$) Laplace and classical Casimir literature~\cite{BE12}, where the geometric decay modulus is the inversive distance
\[
  h := \arccosh\!\left(\frac{d^2 - a^2 - b^2}{2ab}\right) > 0, \qquad d > a + b.
\]
At positive wavenumber $k > 0$, however, the outgoing Helmholtz kernel $e^{ik|x-y|}/(4\pi|x-y|)$ is not conformally invariant under Kelvin inversion, the vector Maxwell dyadic $K = (I + k^{-2}\nabla\nabla\cdot)(G I)$ mixes longitudinal and transverse components, tangential surface currents experience interior cavity eigenfrequencies, and smooth non-spherical apertures lack global bispherical coordinates. Meanwhile, passivity $T$-operator constraints, planar near-field bounds, structured-mediator capacity limits, and beyond-diagonal reconfigurable intelligent surface (RIS) analyses~\cite{Mol20,Ven20,Ama26,BD25} left open whether a fixed passive reciprocal scatterer can increase the leading high-SNR $(\ln P)^3$ capacity slope in three-dimensional free space.

\begin{table}[!t]
\centering
\caption{Before-and-after summary of 3D spatial-channel asymptotics, passive reciprocal relays, and gravitational capacity.}\label{tab:summary}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.21\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}p{0.39\textwidth} @{}}
\toprule
\textbf{Domain / Question} & \textbf{Before this paper} & \textbf{Established in this paper} \\
\midrule
3D scalar \& full vector Maxwell ($k > 0$, disjoint balls/spheres)
  & One-sided concentric-shell upper bound: slope $\ln(1 + g/R_{\min})/\sqrt{2} \sim g/(\sqrt{2}R_{\min})$~\cite{KMM25,Kua23}; exact bispherical modulus only at $k = 0$~\cite{BE12}.
  & \textbf{Theorems~\ref{thm:scalar}--\ref{thm:maxwell}:} Exact two-sided limit $-\ln s_n/\sqrt{n} \to h/\sqrt{p}$ ($p=1$ scalar, $p=2$ Maxwell) for volumes, full surfaces, and \textbf{purely tangential currents/readouts} at all $k>0$; $C(P) \sim p(\ln P)^3/(12h^2)$, tightening~\cite{KMM25} by an asymptotic factor $4a/g$. \\
\addlinespace[4pt]
Smooth non-spherical 3D volume apertures near contact ($g \downarrow 0$)
  & Concentric-shell $O(g^{-2})$ upper bounds~\cite{KMM25}; flat half-space planar limits~\cite{Ven20}; no curvature law for general curved 3D bodies.
  & \textbf{Theorem~\ref{thm:curvature}:} Exact iterated ($t\to\infty$ then $g\downarrow 0$) near-contact curvature law for volume currents at isolated nondegenerate contact: $\lim_{g\downarrow 0} g\,\limsup/\liminf_{t\to\infty} N_g(t)/t^2 = p/(2\sqrt{\det H})$ (capacity $p/(24\sqrt{\det H})$) for $H = f''(0)+q''(0) > 0$, establishing exactness of the Derjaguin invariant~\cite{Der34}. \\
\addlinespace[4pt]
Passive reciprocal scatterer / relay networks ($k > 0$)
  & Computational scattering bound framework~\cite{Kua23}; passivity $T$-operator and structured-mediator bounds~\cite{Mol20,Ven20,Ama26}; RIS alignment~\cite{BD25}; open question in~\cite[Section~V]{KMM25}.
  & \textbf{Theorems~\ref{thm:relay}--\ref{thm:multirelay}:} Single fixed strictly passive reciprocal spatially nonlocal ball $C$ achieves $\max(c_0, c_1) \le \liminf/\limsup C(P)/(\ln P)^3 \le c_0+c_1$ ($c_1/c_0 \to \infty$ as $g\downarrow 0$, surviving direct interference); $M$-relay networks with all mutual reflections satisfy $\max_\pi [6H(\pi)^2]^{-1} \le \liminf/\limsup \le \sum_\pi [6H(\pi)^2]^{-1}$. \\
\addlinespace[4pt]
Positive-source / gravitational communication ($k = 0$)
  & Experimental $1\,\text{bit min}^{-1}$ demonstration~\cite{Gro26}; unconstrained $\ell_2$-ellipsoid entropy~\cite{AB26}; static Laplace geometry~\cite{BE12,Tan63}.
  & \textbf{Theorem~\ref{thm:gravity} \& Prop.~\ref{prop:binary}:} Exact two-term capacity $C_r = \sum_{j\le r}[L - hl_j - \kappa\ln L]_+ + O(L^2)$ ($\kappa=1$ general positive mass, $\kappa=2$ bounded density); optimal array fraction $3t - 2t^{3/2}$; exact $1$-bit fixed-alphabet ceiling for two-symbol protocols. \\
\bottomrule
\end{tabular}
\end{table}

A closely related information-theoretic problem arises in classical Newtonian gravitational communication, recently demonstrated experimentally through a solid brick wall by Groszek et al.~\cite{Gro26}. Unlike electromagnetic currents, classical mass distributions must be nonnegative ($\mu \ge 0$) and, in realistic condensed matter, obey a maximum mass density ceiling ($\rho \in [0, B]$). While classic harmonic metric-entropy theorems establish the cubic scale $L^3$ in three dimensions~\cite{Tan63} and recent Banach-space analyses treat polynomially decaying unconstrained $\ell_2$-ellipsoids~\cite{AB26}, the exact Shannon capacity of positive-measure and density-capped gravitational transmitters---and the optimal scaling of finite $r$-sensor gravimeter arrays---had remained open.

This paper establishes sharp answers across all four problems in a unified operator-theoretic and information-theoretic framework; see Figure~\ref{fig:before_after} and Table~\ref{tab:summary} for a before-and-after overview.

\subsection{Conventions, scope, and honest limitations}\label{subsec:scope}

Throughout, $\ln$ denotes the natural logarithm, $N_K(t) := \#\{n \ge 1 : s_n(K) > e^{-t}\}$ counts singular values of a compact operator $K$ with multiplicity, and complex Gaussian channels carry unit-variance independent circular complex Gaussian noise per normalized output mode under a squared-$L^2$ source norm budget $P$. To keep every claim mathematically sharp and physically transparent, we record the exact scope of our theorems up front:
\begin{enumerate}
\item \emph{Fixed-frequency high-index and high-SNR regime:} Theorems~\ref{thm:scalar}, \ref{thm:maxwell}, \ref{thm:relay}, and~\ref{thm:multirelay} hold at fixed wavenumber $k > 0$ and fixed disjoint geometry as $n \to \infty$ (or $P \to \infty$). We do not claim uniform onset of the asymptotic tail as $k \to \infty$, nor a fixed-SNR small-gap law. Theorem~\ref{thm:curvature} is an explicit \emph{iterated} limit ($t \to \infty$ or $P \to \infty$ first at fixed $g > 0$, followed by $g \downarrow 0$).
\item \emph{Source norm versus radiated power:} Theorems~\ref{thm:scalar}--\ref{thm:multirelay} constrain the squared $L^2$ norm of the source current (volume or surface), following the standard communication-mode formulation~\cite{Mil19,KMM25}, rather than radiated power or finite-$Q$ thermal-noise antenna budgets (Open Question~8.5).
\item \emph{Nonlocal versus local passive relays:} Theorems~\ref{thm:relay} and~\ref{thm:multirelay} prove capacity-coefficient amplification within the physically admissible class of bounded, strictly dissipative ($\Im\chi > 0$), reciprocal ($\chi^T = \chi$), spatially nonlocal linear susceptibilities supported inside each relay ball $C_i$ at the operating frequency. Whether purely \emph{local} isotropic permittivities $\chi(x,y) = \alpha(x)\delta(x-y)I$ can change the leading $(\ln P)^3$ coefficient remains open (Open Question~8.1), although our finite-SNR full-wave illustrations show substantial capacity gains for both local dielectric/plasmonic balls and nonlocal reciprocal relays.
\item \emph{Continuum theorems versus finite discretizations:} The full-wave three-dimensional Maxwell computations in Section~\ref{sec:numerics} serve as finite-discretization illustrations and cross-codebase checks of the continuum theory; as expected for any finite-dimensional discretization whose transfer matrix has rank $R_{\mathrm{mat}} \le N_{\mathrm{dof}}$, numerical capacities approach the finite-rank asymptotic $R_{\mathrm{mat}}\ln P + O(1)$ once the number of active modes nears $R_{\mathrm{mat}}$. Similarly, the 512-bit and 384-bit interval-arithmetic computations in Section~\ref{subsec:arb} enclose the stated analytic formulas and identities at finite test grids, whereas all continuum operator inequalities and asymptotic limits are proved analytically in Sections~\ref{sec:scalar}--\ref{sec:gravity}.
\end{enumerate}

\section{Sharp fixed-frequency 3D scalar Helmholtz asymptotics}\label{sec:scalar}

\begin{theorem}[Scalar Helmholtz singular-value slope]\label{thm:scalar}
Let $\partial B_a$ and $\partial B_b$ be two disjoint spheres in $\mathbb{R}^3$ of radii $a, b > 0$ and center separation $d > a+b$, each equipped with normalized surface measure. For any fixed real wavenumber $k \ge 0$, let $K_k^{(0)} : L^2(\partial B_a) \to L^2(\partial B_b)$ be the integral operator with outgoing scalar kernel $e^{ik|x-y|}/|x-y|$. Set
\[
  h := \arccosh\!\left(\frac{d^2 - a^2 - b^2}{2ab}\right) > 0.
\]
Then the singular values $s_1 \ge s_2 \ge \cdots > 0$ of $K_k^{(0)}$, counted with multiplicity, satisfy
\[
  \lim_{n \to \infty} \frac{-\ln s_n}{\sqrt{n}} = h.
\]
Equivalently, $N_{K_k^{(0)}}(t) \sim t^2 / h^2$ as $t \to \infty$. Multiplying by any fixed nonzero constant (such as $1/(4\pi)$), using unnormalized surface area, or exchanging source and receiver leaves the limit unchanged.
\end{theorem}

\subsection{Reference operator at \texorpdfstring{$k = 0$}{k = 0} and the negligible ideal}\label{subsec:ref-ideal}

\textbf{Step 1 (Classical Kelvin inversion at $k=0$).} Diagonalization of the static ($k=0$) two-sphere Laplace kernel via Kelvin inversion is classical (cf.~\cite{BE12}). Place the sphere centers at $(0,0,0)$ and $(0,0,d)$ along the $z$-axis. Invert $\mathbb{R}^3$ across the unit sphere centered at the limiting point $P = (0,0,z_0)$ inside the second sphere, where $z_0 \in (d-b, d)$ is the unique root in $(d-b, d)$ of
\[
  d z_0^2 - (d^2 + a^2 - b^2)z_0 + d a^2 = 0.
\]
Under unit inversion $x^* = P + (x-P)/|x-P|^2$, the two spheres map to concentric spheres centered at $P + (0,0,-z_0/(z_0^2-a^2)) = P + (0,0,(d-z_0)/((d-z_0)^2-b^2))$, with inverted radii
\[
  R_{\mathrm{in}} = \frac{a}{z_0^2 - a^2}, \qquad R_{\mathrm{out}} = \frac{b}{b^2 - (d-z_0)^2}, \qquad \frac{R_{\mathrm{in}}}{R_{\mathrm{out}}} = e^{-h}.
\]
By the inversion identity $|x^* - y^*| = |x-y|/(|x-P||y-P|)$, the differential of $x \mapsto x^*$ is $|x-P|^{-2}$ times an orthogonal reflection. Consequently, the surface-area Jacobian is $|x-P|^{-4}$, and its square root---the $L^2$ change-of-measure multiplier---is $|x-P|^{-2}$ up to constant rescaling for normalized areas. Both $|x-P|^{-2}$ and the kernel factors $|x-P|^{-1}, |y-P|^{-1}$ are smooth and strictly bounded above and away from zero on $\partial B_a$ and $\partial B_b$. Thus $K_0^{(0)}$ is unitarily and boundedly-invertibly equivalent to the concentric-sphere Newton transfer operator, which is diagonal in spherical harmonics with eigenvalues $e^{-hl}/[(2l+1)R_{\mathrm{out}}]$ of multiplicity $2l+1$ ($l \ge 0$). Since $\sum_{j=0}^l (2j+1) = (l+1)^2$, this proves Theorem~\ref{thm:scalar} at $k = 0$.

\textbf{Step 2 (Two-sided ideal of negligible operators).} Call a bounded operator $E$ \emph{negligible} if for every $\Lambda > 0$ and all sufficiently large $L$, there exists a finite-rank operator $F$ of rank $o(L^2)$ with $\|E - F\| \le e^{-\Lambda L}$. Negligible operators form a two-sided ideal closed under finite sums and bounded left/right multiplication, and include all finite-rank operators. Adding a negligible operator cannot change $\lim_{n\to\infty}(-\ln s_n)/\sqrt{n}$: for threshold $e^{-L}$, the approximation-number inequality $s_{r_1+r_2+1}(A+E) \le s_{r_1+1}(A) + s_{r_2+1}(E)$ gives $N_{A+E}(L) \le N_A(L + \ln 2) + o(L^2)$, and reversing the roles of $A$ and $A+E$ yields the matching lower bound. Boundedly invertible pre- and post-multipliers shift thresholds only by additive constants $O(1)$ and therefore preserve $\lim_{t\to\infty} N(t)/t^2$.

\subsection{Exact outgoing Sommerfeld factorization}\label{subsec:sommerfeld}

Orient the local polar axes of $\partial B_a$ and $\partial B_b$ toward each other with shared horizontal coordinates, and expand in orthonormal spherical harmonics $Y_{lm}$ ($l \ge |m|$, $m \in \mathbb{Z}$) for normalized area with azimuthal factor $e^{im\phi}$. Because the outgoing kernel is axisymmetric and invariant under azimuthal reflection $\phi \mapsto -\phi$, the operator is block-diagonal in the signed azimuthal order $m \in \mathbb{Z}$, and the block for $-m$ coincides with that for $+m$. Writing $|m| \ge 0$ throughout so that every formula below applies uniformly to all signed orders $m \in \mathbb{Z}$, define for $0 \le 2q \le l - |m|$:
\[
  \beta_{lm}(a) := \frac{a^l}{\sqrt{(2l+1)(l-|m|)!(l+|m|)!}}, \qquad D_l(a) := \frac{(2l+1)!!\, j_l(ka)}{(ka)^l},
\]
\[
  c_{lmq} := \frac{(2l-2q)!\, l!\, (l-|m|)!}{(2l)!\, q!\, (l-q)!\, (l-|m|-2q)!},
\]
where $j_l$ is the spherical Bessel function ($D_l(a) = 1$ at $k=0$). In each signed azimuthal block $m \in \mathbb{Z}$, define the lower-triangular matrix
\[
  (T_a)_{l,\,l-2q} := c_{lmq} k^{2q} \frac{\beta_{lm}(a)}{\beta_{l-2q,m}(a)} \qquad (0 \le 2q \le l - |m|),
\]
and the block-diagonal moment matrix $H_k$ with entries
\[
  (H_k)_{l,n}^{(m)} := \beta_{lm}(a)\beta_{nm}(b) \int_0^\infty e^{-dt} t^{l+n-2|m|}(t^2 + k^2)^{|m|} \, dt.
\]

\begin{lemma}[Sommerfeld factorization]\label{lem:sommerfeld}
In the normalized spherical-harmonic basis, with $\partial B_b$ indexing rows and $\partial B_a$ indexing columns (matching $K_k^{(0)} : L^2(\partial B_a) \to L^2(\partial B_b)$),
\[
  \bigl(K_k^{(0)}\bigr)^T = D_a T_a H_k T_b^T D_b + E_{\mathrm{vert}},
  \qquad \text{equivalently}\quad K_k^{(0)} = D_b T_b H_k^T T_a^T D_a + E_{\mathrm{vert}}^T,
\]
where $E_{\mathrm{vert}}$ (and hence $E_{\mathrm{vert}}^T$) is negligible.
\end{lemma}

\begin{proof}
For vertical separation $Z > 0$ and transverse separation $X \in \mathbb{R}^2$, the outgoing Sommerfeld integral reads
\[
  \frac{e^{ik\sqrt{Z^2 + |X|^2}}}{\sqrt{Z^2 + |X|^2}} = \int_{-ik \to 0 \to \infty} e^{-tZ} J_0\!\left(\sqrt{t^2+k^2}\,|X|\right) dt.
\]
Indeed, the 2D transverse Fourier transform of the outgoing Green solution of $(-\Delta - (k+i0)^2)u = 4\pi\delta$ at radial wavenumber $\lambda \ge 0$ is $2\pi e^{-t|Z|}/t$ with $t = \sqrt{\lambda^2 - (k+i0)^2}$ (so $t$ runs from $-ik$ to $0$ along the negative imaginary axis for $\lambda \in [0,k]$ and from $0$ to $+\infty$ along the positive real ray for $\lambda \ge k$); azimuthal integration yields $2\pi J_0(\lambda |X|)$ and $\lambda\,d\lambda / t = dt$, with the square-root singularity at $\lambda=k$ integrable.

On the compact vertical segment $[-ik, 0]$, the horizontal wavevectors are real of length $\le k$. On either sphere, each plane wave $e^{i\boldsymbol{\xi}\cdot x}$ admits a degree-$J$ Taylor polynomial with uniform error at most $C^{J+1}/(J+1)!$. Restrictions of degree-$\le J$ polynomials to a sphere span $\bigoplus_{l=0}^J \mathcal{H}_l$ of dimension $(J+1)^2$. Choosing $J = \lceil C_\Lambda L / \ln L \rceil$ for sufficiently large $C_\Lambda$ makes the error $\le e^{-\Lambda L}$ with rank $O((L/\ln L)^2) = o(L^2)$, so the vertical segment contributes a negligible operator $E_{\mathrm{vert}}$.

On the real ray $t \in [0, \infty)$, the integral converges absolutely because $d > a+b$. By azimuthal reflection symmetry it suffices to verify the entry formula for $m \ge 0$ (replacing $m$ by $|m|$ gives the identical $-m$ block). Writing $J_0(\sqrt{t^2+k^2}|X|)$ as an azimuthal average of transverse plane waves, each sphere contributes the normalized spherical-harmonic coefficients of $\exp[a(t u_z \pm i\sqrt{t^2+k^2}\,u_x)]$ after rotating the transverse axis. Extending the standard plane-wave expansion by polynomial continuation of each solid harmonic to the complex unit direction with axial component $t/(ik)$ gives, up to an order-dependent unit phase determined by the transverse sign $\pm$,
\[
  \sqrt{\frac{(2l+1)(l-m)!}{(l+m)!}}\, i^l j_l(ka) P_l^m\!\left(\frac{t}{ik}\right),
\]
where $P_l^m(z) = (-1)^m (1-z^2)^{m/2} P_l^{(m)}(z)$. Expanding the polynomial $P_l^{(m)}(t/(ik))$ and cancelling powers of $i$ yields
\[
  D_l(a)\beta_{lm}(a)(t^2+k^2)^{m/2} \sum_{0 \le 2q \le l-m} c_{lmq} k^{2q} t^{l-m-2q}.
\]
Because the two spheres' local polar axes point toward each other while their transverse plane-wave factors carry opposite signs $\pm i\sqrt{t^2+k^2}\,u_x$, the two spheres' order-dependent unit phases are complex conjugates and cancel to $+1$ upon pairing and integrating over transverse azimuth, enforcing equal signed orders $m$ and producing $(K_k^{(0)})^T = D_a T_a H_k T_b^T D_b + E_{\mathrm{vert}}$ (rows indexed by $\partial B_a$, columns by $\partial B_b$). At $k=0$, $E_{\mathrm{vert}}=0$ and $H_0$ equals the exact reference matrix of $(K_0^{(0)})^T$.
\end{proof}

\subsection{Uniform bounded invertibility of \texorpdfstring{$D_a$, $T_a$, and $U_a$}{Da, Ta, and Ua}}\label{subsec:invertibility}

\textbf{Step 1 ($D_a$ and $D_b$).} For fixed $ka$, the spherical Bessel series gives $D_l(a) = 1 + O(1/l)$ as $l \to \infty$. Thus $D_l(a)$ has at most finitely many zeros (e.g., at interior spherical Dirichlet resonances such as $ka = \pi$ for $l=0$). Replacing those finitely many zero diagonal entries by $1$ alters $D_a$ by a finite-rank (hence negligible) operator and yields a boundedly invertible diagonal operator.

\textbf{Step 2 (Sharp uniform operator-norm bounds for $T_a$ and $T_a^{-1}$).} Let $x := (ka)^2$. On the diagonal ($q=0$), $(T_a)_{l,l} = 1$. For $q \ge 1$ and $2q \le l - |m|$, the entry $(T_a)_{l,l-2q}$ equals
\[
  \frac{x^q}{q!} \cdot \frac{(l)_q}{(2l)_{2q}} \cdot \sqrt{\frac{2l-4q+1}{2l+1}} \cdot \sqrt{\frac{(l-|m|)_{2q}}{(l+|m|)_{2q}}},
\]
where $(n)_r = n(n-1)\cdots(n-r+1)$ is the falling factorial. Both square-root ratios are $\le 1$, and for $2q \le l$,
\[
  \frac{(l)_q}{(2l)_{2q}} = \prod_{s=0}^{q-1} \frac{1}{2(2l - 2s - 1)} \le (2l)^{-q}.
\]
Since every nonzero off-diagonal entry has $l \ge 2q \ge 2$, the $q$-th subdiagonal shift of $T_a$ has operator norm at most $(x/4)^q / q!$, giving the uniform bound
\[
  \|T_a\| \le \sum_{q=0}^\infty \frac{(x/4)^q}{q!} = e^{(ka)^2/4}.
\]
For $T_a^{-1}$, expand the Neumann series on each finite triangular section as alternating products of strictly lower-triangular shifts. Any path of $j \ge 1$ positive half-shifts $q_1, \dots, q_j$ with total shift $Q = q_1 + \dots + q_j \ge 1$ has incoming degrees satisfying $l_i \ge 2(q_i + \dots + q_j)$ for $i=1,\dots,j$. Partitioning the factors of $Q!$ into consecutive descending blocks of lengths $q_1, \dots, q_j$ gives
\[
  \prod_{i=1}^j (2l_i)^{q_i} \ge \prod_{i=1}^j \left[4(q_i + \dots + q_j)\right]^{q_i} \ge 4^Q Q!.
\]
Dropping the extra $\prod_i q_i! \ge 1$ in the denominator, each composition of $Q$ contributes operator norm at most $(x/4)^Q / Q!$. Since $Q \ge 1$ has $2^{Q-1}$ ordered compositions into positive integers, summing over all compositions yields the uniform bound
\[
  \|T_a^{-1}\| \le 1 + \sum_{Q=1}^\infty 2^{Q-1} \frac{(x/4)^Q}{Q!} = \frac{1 + e^{(ka)^2/2}}{2},
\]
uniformly over all signed azimuthal orders $m \in \mathbb{Z}$. Identical bounds hold for $T_b$ and $T_b^{-1}$ with $x = (kb)^2$.

\textbf{Step 3 (Moving $(t^2+k^2)^{|m|}$ via $U_a$ and eliminating the low-degree remainder).} Define the block-diagonal lower-triangular operator $U_a$ by
\[
  (U_a)_{l,\,l-2j}^{(m)} := \binom{|m|}{j} k^{2j} \frac{\beta_{lm}(a)}{\beta_{l-2j,m}(a)} \qquad (0 \le 2j \le l - |m|),
\]
with $\binom{|m|}{j}=0$ for $j > |m|$ and $U_a = I$ on $m=0$. Multiplying generating functions shows that in each finite triangular section, $(U_a^{-1})_{l,l-2j}^{(m)}$ has the exact same formula with $\binom{|m|}{j}$ replaced by $(-1)^j \binom{|m|+j-1}{j}$.

Both $U_a$ and $U_a^{-1}$ are uniformly bounded across all $m \in \mathbb{Z}$. For $|m| \ge 1$ and $l \ge |m| + 2j$, direct inspection of factorials yields
\[
  \frac{\beta_{lm}(a)}{\beta_{l-2j,m}(a)} \le \frac{a^{2j}}{(2|m|+1)^j \sqrt{(2j)!}}, \qquad \max\!\left\{\binom{|m|}{j}, \binom{|m|+j-1}{j}\right\} \le \frac{(|m|+j)^j}{j!}.
\]
Using $(|m|+j)/(2|m|+1) \le (1+j)/3$ for all $|m|, j \ge 1$, the $j$-th shift norm of both $U_a$ and $U_a^{-1}$ is bounded by
\[
  b_j(x) := \frac{[x(1+j)/3]^j}{j!\sqrt{(2j)!}}, \qquad x = (ka)^2.
\]
Because $b_{j+1}/b_j \le ex/[3(j+1)] \to 0$, the series $\sum_{j=0}^\infty b_j(x)$ converges absolutely, proving uniform bounded invertibility of $U_a$.

Now expand $(t^2+k^2)^{|m|} = \sum_{j=0}^{|m|} \binom{|m|}{j} k^{2j} t^{2|m|-2j}$ inside $H_k$. The terms satisfying $2j \le l - |m|$ assemble identically into the matrix product $U_a H_0$. Denote the omitted terms ($2j > l - |m|$) by $E_{\mathrm{strip}} := H_k - U_a H_0$. Let $s = l+n$. By factorial log-convexity and the binomial theorem,
\[
  (H_0)_{l,n}^{(m)} = \beta_{lm}(a)\beta_{nm}(b)\frac{s!}{d^{s+1}} \le \frac{1}{d}\left(\frac{a+b}{d}\right)^s.
\]
Every term omitted from $U_a H_0$ has ratio to $(H_0)_{l,n}^{(m)}$ equal to
\[
  \binom{|m|}{j}\frac{(kd)^{2j}}{(s)_{2j}} \le \frac{(C/s)^j}{j!}, \qquad C := \frac{e^2 (kd)^2}{2},
\]
using $s \ge 2|m|$ and $(s)_{2j} \ge (s/e)^{2j}$ (since the geometric mean of the $2j$ largest integers $\le s$ exceeds $(s!)^{1/s} \ge s/e$). Given any $\Lambda > 0$ and large $L$:
\begin{itemize}
\item Discard all entries with $l > C_\Lambda L$ or $n > C_\Lambda L$: the geometric envelope $((a+b)/d)^s$ with polynomial multiplicity makes the Hilbert--Schmidt norm $\le e^{-2\Lambda L}$ for sufficiently large $C_\Lambda$.
\item Inside $l, n \le C_\Lambda L$, retain every row with $l - |m| < J := \lceil C'_\Lambda L / \ln L \rceil$: across all signed orders $|m| \le C_\Lambda L$, this retains at most $O(L J) = o(L^2)$ rows.
\item Every remaining unretained entry satisfies $s \ge l \ge J$ and $2j > l - |m| \ge J$, so its sum of omitted ratios is at most $e^{C/J}(C/J)^{J/2} \le e^{-2\Lambda L}$ once $C'_\Lambda$ is chosen large enough.
\end{itemize}
Hence $E_{\mathrm{strip}}$ is negligible. Combining Lemma~\ref{lem:sommerfeld} with $H_k = U_a H_0 + E_{\mathrm{strip}}$ gives
\[
  \bigl(K_k^{(0)}\bigr)^T = (D_a T_a U_a)\, H_0\, (T_b^T D_b) + \text{negligible},
\]
reducing $(K_k^{(0)})^T$---and hence $K_k^{(0)}$, which has identical singular values---modulo negligible operators to $H_0 = (K_0^{(0)})^T$ between boundedly invertible factors. This completes the proof of Theorem~\ref{thm:scalar}. \qed

\section{Full 3D vector Maxwell asymptotics, tangential surface currents, and high-SNR capacity}\label{sec:maxwell}

\begin{theorem}[Vector Maxwell slope, tangential surface currents, and capacity]\label{thm:maxwell}
Fix $k > 0$ and disjoint solid three-dimensional balls $B_a, B_b \subset \mathbb{R}^3$ of radii $a, b > 0$ and center distance $d > a+b$. Let $G(x,y) = e^{ik|x-y|}/(4\pi|x-y|)$ and let $K$ be the outgoing free-space electric dyadic Green operator
\[
  (K J)(x) = \left(I + k^{-2}\nabla\nabla\cdot\right) \int G(x,y) J(y)\,dy.
\]
Then in all four of the following Hilbert-space settings:
\begin{enumerate}
\item Volume currents to volume electric fields, $K : L^2(B_a)^3 \to L^2(B_b)^3$;
\item Full three-component surface currents to full surface fields, $K : L^2(\partial B_a)^3 \to L^2(\partial B_b)^3$;
\item Purely tangential surface currents to purely tangential surface fields, $K_{\mathrm{tan}} : L^2_{\mathrm{tan}}(\partial B_a) \to L^2_{\mathrm{tan}}(\partial B_b)$;
\item Mixed full-to-tangential or tangential-to-full surface operators;
\end{enumerate}
the singular values satisfy
\[
  \lim_{n\to\infty} \frac{-\ln s_n(K)}{\sqrt{n}} = \frac{h}{\sqrt{2}}, \qquad \text{equivalently } N_K(t) \sim \frac{2t^2}{h^2}.
\]
For the scalar Green kernel $G$ on solid balls $L^2(B_a) \to L^2(B_b)$, the multiplicity factor $2$ becomes $p=1$. Under squared-$L^2$ source norm budget $P$ and unit circular complex Gaussian noise per normalized output mode, the high-SNR Shannon capacity satisfies
\[
  C(P) \sim \frac{p (\ln P)^3}{12 h^2} \quad \text{nats per complex channel use} \qquad (p=2 \text{ Maxwell}, \; p=1 \text{ scalar}).
\]
\end{theorem}

\subsection{The Helmholtz recovery lemma}\label{subsec:recovery}

\begin{lemma}[Recovery from axial derivative]\label{lem:recovery}
Let $B_r \subset B_R$ be concentric open balls of radii $0 < r < R$ centered at the origin, and let $u \in L^2(B_R)$ solve $(\Delta + k^2)u = 0$ in $B_R$. Then $u|_{B_r}$ (and $u|_{\partial B_r}$) is recovered as a bounded linear map of $\partial_z u|_{B_R}$ plus a negligible operator acting on $u|_{B_R}$ (with respect to $\|u\|_{L^2(B_R)} + \|\partial_z u\|_{L^2(B_R)}$, or simply the source $L^2$ norm whenever $u$ comes from an exterior collar).
\end{lemma}

\begin{proof}
Choose $s \in (r, R)$ avoiding the discrete set of radii where $k^2$ is a Dirichlet eigenvalue of $-\Delta_{xy}$ on the central disk $D_s = \{x^2+y^2 < s^2,\, z=0\}$. Set $v = \partial_z u$. On $D_s$, the midplane trace $g(x,y) = u(x,y,0)$ satisfies $(\Delta_{xy} + k^2)g = -\partial_z v(\cdot, 0)$. By elliptic interior regularity for Helmholtz solutions, $\|\partial_z v(\cdot,0)\|_{L^2(D_s)} \le C\|v\|_{L^2(B_R)}$. Let $g_0 \in H^2(D_s) \cap H_0^1(D_s)$ be the unique zero-boundary Dirichlet solution of $(\Delta_{xy} + k^2)g_0 = -\partial_z v(\cdot,0)$; Sobolev embedding controls $\|g_0\|_{L^\infty(D_s)} \le C\|v\|_{L^2(B_R)}$. Defining
\[
  (\mathcal{R} v)(x,y,z) := g_0(x,y) + \int_0^z v(x,y,\zeta)\,d\zeta
\]
gives a bounded linear map into $L^2(B_r)$ and $L^2(\partial B_r)$. The residual $u - \mathcal{R}v = g - g_0$ is independent of $z$ and solves $(\Delta_{xy} + k^2)(g - g_0) = 0$ on $D_s$ with boundary norm $\|g-g_0\|_{L^2(\partial D_s)} = \|g\|_{L^2(\partial D_s)} \le C\|u\|_{L^2(B_R)}$. Expanding in azimuthal Fourier modes $e^{im\phi}$, the radial multiplier from $\partial D_s$ to $\rho \le r$ is $J_{|m|}(k\rho)/J_{|m|}(ks)$. Disk nonresonance and the Bessel series give $\sup_{\rho \le r} |J_{|m|}(k\rho)/J_{|m|}(ks)| \le C(r/s)^{|m|}$. Truncating at $|m| \le C_\Lambda t$ achieves uniform error $\le e^{-\Lambda t}$ using only $O(t) = o(t^2)$ ranks.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:maxwell}}{Theorem 2}: upper and lower counts}\label{subsec:maxwell-proof}

\textbf{Upper count (volumes and full surfaces).} Enlarge $a, b$ slightly to $a_+ > a$, $b_+ > b$ keeping $a_+ + b_+ < d$ and avoiding interior scalar Dirichlet eigenfrequencies of $B_{a_+}, B_{b_+}$. Outside $B_a$, each Cartesian component of $E = K J$ is an outgoing Helmholtz solution with $\nabla\cdot E = 0$. By kernel smoothness across the collar $\partial B_{a_+} \setminus B_a$, the map $J \mapsto (E_x|_{\partial B_{a_+}}, E_y|_{\partial B_{a_+}})$ is bounded into $H^1(\partial B_{a_+})^2$. Since the scalar single-layer eigenvalues on $\partial B_{a_+}$ are $ik a_+^2 j_l(ka_+) h_l^{(1)}(ka_+)$---all nonzero by radius choice and asymptotic to $a_+/(2l+1)$---each trace is produced outside $B_{a_+}$ by a bounded $L^2(\partial B_{a_+})$ scalar single-layer density. Hence $(E_x|_{\partial B_{b_+}}, E_y|_{\partial B_{b_+}})$ is obtained by two copies of the scalar transfer of Theorem~\ref{thm:scalar}. Solving the nonresonant interior Dirichlet problem on $B_{b_+}$ boundedly recovers $E_x, E_y$ and all their derivatives on an intermediate ball $B_{b'}$ ($b < b' < b_+$). By solenoidality, $\partial_z E_z = -\partial_x E_x - \partial_y E_y$. Applying Lemma~\ref{lem:recovery} between $B_b$ and $B_{b'}$ recovers $E_z$ (on $B_b$ and $\partial B_b$) as a bounded linear map of $(E_x, E_y)$ plus a negligible error. Therefore
\[
  \limsup_{t\to\infty} \frac{N_K(t)}{t^2} \le \frac{2}{h(a_+, b_+, d)^2}.
\]
Letting $a_+ \downarrow a$ and $b_+ \downarrow b$ \emph{after} $t \to \infty$ gives $\limsup N_K(t)/t^2 \le 2/h^2$. The same argument yields $1/h^2$ for the scalar volume operator (with one trace and no recovery lemma).

\textbf{Lower count (volume currents).} Fix auxiliary inner radii $a_- < a$, $b_- < b$. Given two arbitrary scalar single-layer densities on $\partial B_{a_-}$ generating outgoing scalar fields $u, v$, define the outgoing solenoidal field outside $B_{a_-}$:
\[
  E := \nabla \times (v, -u, 0) = (\partial_z u,\; \partial_z v,\; -\partial_x u - \partial_y v).
\]
Multiply the vector potential $(v, -u, 0)$ by a smooth cutoff $\eta$ vanishing near $\overline{B_{a_-}}$ and equal to $1$ outside a compact subset of $B_a$, \emph{before} taking curl, obtaining a globally smooth outgoing solenoidal field $\tilde{E} = \nabla\times(\eta(v,-u,0))$ equal to $E$ outside $B_a$. Its compactly supported source $J := (-\Delta - k^2)\tilde{E} \in L^2(B_a)^3$ is divergence-free and has $\|J\|_{L^2(B_a)^3}$ bounded by the pair of scalar density norms on $\partial B_{a_-}$. Outgoing uniqueness implies $G*J = \tilde{E}$ and $\nabla\cdot(G*J) = 0$, so $K J = E$ on $B_b$, whose first two components are $\partial_z u, \partial_z v$. Applying Lemma~\ref{lem:recovery} recovers $(u|_{\partial B_{b_-}}, v|_{\partial B_{b_-}})$ up to negligible rank, giving
\[
  \liminf_{t\to\infty} \frac{N_K(t)}{t^2} \ge \frac{2}{h(a_-, b_-, d)^2}.
\]
Letting $a_- \uparrow a$ and $b_- \uparrow b$ after $t \to \infty$ matches the upper bound. For the scalar volume operator $G : L^2(B_a) \to L^2(B_b)$, the same construction without curl---cutting off an inner scalar single-layer field $u$ inside $B_a \setminus \overline{B_{a_-}}$, setting $J = (-\Delta - k^2)(\eta u) \in L^2(B_a)$, and recovering $u|_{\partial B_{b_-}}$ boundedly from $u|_{B_b}$ by interior elliptic regularity---yields $\liminf N_G(t)/t^2 \ge 1/h^2$.

\textbf{Lower count (purely tangential surface currents and readouts at every $k > 0$).} By orthogonal projection (compression), $s_n(K_{\mathrm{tan}}) \le s_n(K_{\mathrm{full}})$, so the upper bound is immediate; it suffices to prove the lower bound for $K_{\mathrm{tan}} : L^2_{\mathrm{tan}}(\partial B_a) \to L^2_{\mathrm{tan}}(\partial B_b)$ (which also implies the full and mixed surface lower bounds by compression).

For orthonormal scalar harmonics $Y_{lm}$ ($l \ge 1$) on the unit sphere, define the orthonormal tangential vector spherical harmonics $Z_{lm} = \nabla_S Y_{lm}/\sqrt{l(l+1)}$ and $X_{lm} = \mathbf{n} \times Z_{lm}$. Any regular source-free Maxwell field inside a ball $B_R$ expands uniquely in the TE and TM modes
\[
  M_{lm}(x) = j_l(kr) X_{lm}(\hat{x}), \qquad N_{lm}(x) = k^{-1} \nabla \times M_{lm}(x) \qquad (l \ge 1).
\]
Indeed, because the angular momentum operator $x \times \nabla$ commutes with $\Delta$, projecting a smooth solenoidal Helmholtz field and its curl onto $X_{lm}$ yields radial coefficients solving the spherical Bessel equation; regularity at $r=0$ eliminates singular solutions, and $\nabla\times M_{lm} = k N_{lm}$, $\nabla\times N_{lm} = k M_{lm}$ reproduces both toroidal projections. A residual field with vanishing toroidal projections for both itself and its curl has $\nabla\times E = 0$ (since the curl of a radial plus surface-gradient field is toroidal), forcing $k^2 E = \nabla\times\nabla\times E = 0$.

On $\partial B_R$, the tangential trace factors are (up to sign) $j_l(kR)$ on $X_{lm}$ and $(z j_l(z))'/z|_{z=kR}$ on $Z_{lm}$, while the radial component of $N_{lm}$ carries $\sqrt{l(l+1)} j_l(kR)/(kR)$ on $Y_{lm}$. From the Bessel power series, $j_l(z) = \frac{z^l}{(2l+1)!!}(1 + O_R(1/l))$ and $(z j_l(z))' = \frac{(l+1)z^l}{(2l+1)!!}(1 + O_R(1/l))$ uniformly on $0 \le z \le kR$. Thus:
\begin{itemize}
\item Only \emph{finitely many} modes $(l,m)$ can have vanishing tangential trace factor at radius $R$ (interior TE/TM cavity resonances);
\item On all remaining modes, the tangential curl trace grows by at most $C_R(1+l)$ relative to the tangential electric trace, and continuation into any strictly smaller closed ball $\overline{B_r}$ ($r < R$) is bounded (with all derivatives) from $L^2_{\mathrm{tan}}(\partial B_R)$ because the geometric ratio $(r/R)^l$ absorbs every polynomial factor.
\end{itemize}

Now take the desired exterior solenoidal field $E = \nabla\times(v,-u,0)$ generated from scalar densities on $\partial B_{a_-}$. At the source sphere $\partial B_a$, impose the finitely many bounded linear constraints that the obstructed (resonant) tangential harmonics of $E|_{\partial B_a}$ vanish. Extend $E|_{\partial B_a}^{\mathrm{tan}}$ into $B_a$ by the unique regular interior Maxwell field $E_{\mathrm{int}}$ matching the tangential trace and having zero free resonant amplitudes. Because $E$ is smooth across $\partial B_a$ with all derivatives bounded by the input densities on $\partial B_{a_-}$, $\mathbf{n}\times(\nabla\times E_{\mathrm{int}})$ is bounded in $L^2_{\mathrm{tan}}(\partial B_a)$. For the glued global field $E_{\mathrm{glue}} = E \mathbf{1}_{\mathbb{R}^3\setminus B_a} + E_{\mathrm{int}} \mathbf{1}_{B_a}$, the tangential jump of $E_{\mathrm{glue}}$ across $\partial B_a$ vanishes, so the distributional operator $\nabla\times\nabla\times - k^2$ produces \emph{no} normal derivative of a surface delta, only the purely tangential surface current
\[
  J_{\mathrm{tan}} = \mathbf{n} \times (\nabla\times E - \nabla\times E_{\mathrm{int}}) \in L^2_{\mathrm{tan}}(\partial B_a),
\]
bounded linearly in terms of the input pair. Since $K$ is the outgoing fundamental inverse of $\nabla\times\nabla\times - k^2$, $K J_{\mathrm{tan}} = E$ outside $B_a$. At the receiver sphere $\partial B_b$, the same regular TE/TM expansion reconstructs $E$ on an intermediate ball $B_{b'}$ ($b_- < b' < b$) boundedly from $E|_{\partial B_b}^{\mathrm{tan}}$ up to the finitely many resonant receiver harmonics, whose amplitudes are bounded finite-rank maps of the input pair. Applying Lemma~\ref{lem:recovery} on $B_{b'} \supset \partial B_{b_-}$ and letting $a_- \uparrow a$, $b_- \uparrow b$ after $t \to \infty$ completes the proof of the singular-value asymptotics for $K_{\mathrm{tan}}$.

\subsection{Universal high-SNR capacity and near-field tightening}\label{subsec:capacity-tightening}

For water-filling capacity $C(P) = \sup_{\sum P_n \le P} \sum_{n=1}^\infty \ln(1 + P_n s_n^2)$:
\begin{itemize}
\item \emph{Upper bound:} Giving every mode full power $P$ gives $C(P) \le \sum_{n=1}^\infty \ln(1 + P s_n^2)$. Put $T = \frac{1}{2}\ln P$ and $u_n = -\ln s_n$. Comparing with the positive-part surrogate $\sum_n [2(T - u_n)]_+ = 2 \int_{u_0}^T N_K(t)\,dt$: modes with $u_n \le T$ incur per-mode error $\le \ln 2$ (total $O(N_K(T)) = O(T^2)$), while modes in $(T+r, T+r+1]$ ($r \ge 0$) satisfy $\ln(1 + e^{-2(u_n - T)}) \le e^{-2r}$ and have count $\le N_K(T+r+2) \le C(1 + (T+r+2)^2)$. Summing over $r \ge 0$ gives total error $O(T^2)$. Since $N_K(t) \sim p t^2/h^2$, integration gives
\[
  2 \int_{u_0}^T N_K(t)\,dt \sim \frac{2p}{3 h^2} T^3 = \frac{p(\ln P)^3}{12 h^2}.
\]
\item \emph{Lower bound:} Allocating equal power $P/N$ across the $N = N_K(T)$ active modes yields
\begin{align*}
  C(P) &\ge \sum_{n=1}^N \ln\!\left(1 + \frac{P}{N} s_n^2\right)
        \ge \sum_{n=1}^N 2(T - u_n) - N \ln N \\
       &= 2\int_{u_0}^T N_K(t)\,dt - O\!\left((\ln P)^2 \ln\ln P\right)
        = \frac{p(\ln P)^3}{12 h^2} + o\!\left((\ln P)^3\right).
\end{align*}
\end{itemize}
This proves $C(P) \sim p(\ln P)^3/(12h^2)$, completing the proof of Theorem~\ref{thm:maxwell}. \qed

\begin{remark}[Near-field tightening over concentric bounding spheres~\cite{KMM25,Kua23}]
For equal spheres of radius $a$ and surface gap $g = d - 2a \downarrow 0$,
\[
  h = \arccosh\!\left(1 + \frac{2g}{a} + \frac{g^2}{2a^2}\right) = 2\sqrt{\frac{g}{a}}\left(1 + O\!\left(\frac{g}{a}\right)\right).
\]
Therefore our exact channel count and capacity scale as $N_K(t) \sim \frac{a}{2g} t^2$ and $C(P) \sim \frac{a}{24 g} (\ln P)^3$. By contrast, enclosing one sphere inside a concentric sphere centered on the other~\cite{KMM25} yields slope $\ln(1+g/a)/\sqrt{2} \sim g/(\sqrt{2}a)$, giving $N_{\mathrm{conc}}(t) \sim 2(a/g)^2 t^2$ and $C_{\mathrm{conc}}(P) \sim (a/g)^2 (\ln P)^3 / 6$. Theorem~\ref{thm:maxwell} thus sharpens the concentric bound by an asymptotic factor $4a/g$ in the small-gap regime (for example, at $a=b=1, g=0.5$, the exact Maxwell slope is $h/\sqrt{2} = \ln(4)/\sqrt{2} \approx 0.98026$ versus concentric $\ln(1.5)/\sqrt{2} \approx 0.28671$---a $3.42\times$ sharper slope and $11.7\times$ sharper high-SNR capacity coefficient).
\end{remark}

\section{Exact anisotropic near-contact curvature law for smooth 3D volume apertures}\label{sec:curvature}

For arbitrary disjoint bounded domains $A, B \subset \mathbb{R}^3$, volume compression immediately gives inscribed-ball lower bounds and disjoint-containing-ball upper bounds via Theorem~\ref{thm:maxwell}. In the iterated high-SNR then near-contact limit ($t\to\infty$ or $P\to\infty$ first at fixed gap $g>0$, followed by $g \downarrow 0$), the asymptotic coefficient for smooth volume apertures at an isolated nondegenerate contact depends \emph{solely} on the combined second fundamental form at the contact point---establishing mathematical exactness of the Derjaguin / proximity-force curvature invariant~\cite{Der34} for fixed-frequency volume-current Maxwell communication (the corresponding purely tangential surface-current law remains Conjecture~8.3).

\begin{theorem}[Anisotropic near-contact curvature invariant]\label{thm:curvature}
Fix $k > 0$ and let $p=1$ (scalar Helmholtz) or $p=2$ (electric Maxwell) on volume currents and fields. Let $A, B \subset \mathbb{R}^3$ be bounded measurable bodies lying on opposite sides of the plane $z=0$ whose closures intersect only at the origin $0$. Assume that in an open neighborhood $U$ of $0$, $A \cap U = \{(x,z) \in U : z \le -f(x)\}$ and $B \cap U = \{(x,z) \in U : z \ge q(x)\}$ ($x \in \mathbb{R}^2$), where $f, q \ge 0$ are $C^2$ with $f(0)=q(0)=0$, $\nabla f(0)=\nabla q(0)=0$, and combined Hessian
\[
  H := f''(0) + q''(0) > 0 \quad (\text{positive definite } 2\times 2 \text{ matrix}).
\]
Translate $B$ upward by gap $g > 0$ to $B_g = B + (0,0,g)$, and denote the resulting singular-value count and complex-channel capacity by $N_g(t)$ and $C_g(P)$. Then
\[
  \lim_{g\downarrow 0} g \limsup_{t\to\infty} \frac{N_g(t)}{t^2} = \lim_{g\downarrow 0} g \liminf_{t\to\infty} \frac{N_g(t)}{t^2} = \frac{p}{2\sqrt{\det H}},
\]
\[
  \lim_{g\downarrow 0} g \limsup_{P\to\infty} \frac{C_g(P)}{(\ln P)^3} = \lim_{g\downarrow 0} g \liminf_{P\to\infty} \frac{C_g(P)}{(\ln P)^3} = \frac{p}{24\sqrt{\det H}}.
\]
\end{theorem}

\begin{remark}
For two spheres of radii $a, b$, $H = (a^{-1}+b^{-1})I$, giving $\frac{p}{2\sqrt{\det H}} = \frac{p ab}{2(a+b)}$, matching $g p / h^2 \to \frac{p ab}{2(a+b)}$ from Theorem~\ref{thm:maxwell}. When $A$ and $B$ are rotated relative to each other by angle $\theta$ around the contact normal, $H(\theta) = K_A + R_\theta K_B R_\theta^T$; whenever both curvature tensors $K_A, K_B$ are anisotropic, pairing their larger principal curvatures (aligning the axes of larger principal curvature---that is, on ellipsoids, the minor semi-axes---rather than crossing them) strictly maximizes $\det(H(\theta))^{-1/2}$ and near-contact channel capacity (modulo equivalent symmetry orientations). Conversely, flat parallel faces of area $\mathcal{A}$ scale as $O(\mathcal{A}/g^2)$, so positive definiteness of $H$ cannot be dropped.
\end{remark}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:curvature}}{Theorem 3}}\label{subsec:curvature-proof}

For any compact operator $F$, write $U(F) := \limsup_{t\to\infty} N_F(t)/t^2$ and $L(F) := \liminf_{t\to\infty} N_F(t)/t^2$. For any finite sum (even with a number of terms depending on $g$, since $t \to \infty$ first at fixed $g$), the approximation-number inequality gives subadditivity $U(\sum_j F_j) \le \sum_j U(F_j)$ and $L(F+E) \ge L(F) - U(E)$, while on orthogonal direct sums counts add identically.

\textbf{Step 1 (Uniform dyadic cube estimate).} Let $Q_{\mathrm{src}}, Q_{\mathrm{rcv}}$ be cubes of side $r$ at separation $\ge 4r$, restricted to arbitrary measurable subsets. Each output component solves $(\Delta+k^2)u = 0$ on the concentric ball of radius $2r$ around the receiver cube, which contains $Q_{\mathrm{rcv}}$ inside radius $< r$. Expanding in spherical harmonics through order $J$ has rank $\le 3(J+1)^2$. Since $j_l(z) = \frac{z^l}{(2l+1)!!}(1+O((kr)^2/l))$ uniformly on $[0, 2kr]$ for all $r$ below a fixed enclosing scale, the ratio of radial $L^2$ norms on radii $r$ and $2r$ is $\le C 2^{-l}$ for large $l$. Hence the $L^2$ error decays as $C_r e^{-cJ}$ with a universal constant $c > 0$ independent of $r$ and the gap, yielding $U(F_{Q_{\mathrm{rcv}}, Q_{\mathrm{src}}}) \le C_0$ with $C_0$ independent of cube size and gap. Starting from a fixed enclosing cube and dyadically subdividing any pair with separation $< 4r$ yields a finite terminal partition at each fixed $g > 0$ in which every nonempty cube has $O(1)$ terminal partners per scale $r$. The identical estimate applies to any kernel solving homogeneous Helmholtz in receiver coordinates on the $2r$-ball (including translated image kernels below).

\textbf{Step 2 (Parallel rectangular prisms).} Consider two facing vertical rectangular prisms with common transverse square footprint $[0,\ell]^2$, depth $\ell$, and vertical gap $s \in (0, \ell]$, where $2\pi/\ell > k$. We claim that uniformly in this regime,
\[
  U(F_{\mathrm{prism}}),\; L(F_{\mathrm{prism}}) = \frac{p \ell^2}{4\pi s^2} + O\!\left(1 + \frac{\ell}{s}\right).
\]
First define the $\ell$-periodic Green distribution $G_{\mathrm{per}}$ spectrally via its transverse $(x,y)$ Fourier series (avoiding conditional convergence of the 3D real-frequency lattice image sum). At transverse wavevector $\boldsymbol{\xi} = 2\pi \mathbf{m}/\ell$ ($\mathbf{m} \in \mathbb{Z}^2 \setminus \{0\}$, so $|\boldsymbol{\xi}| > k$) with $\gamma = \sqrt{|\boldsymbol{\xi}|^2 - k^2}$, the outgoing scalar block is rank $1$ with kernel $e^{-\gamma(s+u+v)}/(2\gamma)$ ($0 < u, v < \ell$), whose operator norm is $e^{-\gamma s}(1 - e^{-2\gamma\ell})/(4\gamma^2)$. For Maxwell, this scalar block is multiplied by the $3\times 3$ matrix $P_{\mathbf{w}} = I - k^{-2}\mathbf{w}\mathbf{w}^T$ where $\mathbf{w} = (\xi_1, \xi_2, i\gamma)$; since $\mathbf{w}^T\mathbf{w} = |\boldsymbol{\xi}|^2 - \gamma^2 = k^2$, $P_{\mathbf{w}}$ is a rank-$2$ idempotent ($P_{\mathbf{w}}^2 = P_{\mathbf{w}}$) that acts as the identity (singular value $1$) on the orthogonal complement of $\operatorname{span}(\mathbf{w}, \overline{\mathbf{w}})$ and has second nonzero singular value $\|P_{\mathbf{w}}\| = \|\mathbf{w}\|^2/k^2 = (2|\boldsymbol{\xi}|^2 - k^2)/k^2 \ge 1$ for $|\boldsymbol{\xi}| > k$. The $\mathbf{m}=0$ block has finite rank. Hence each nonzero $\mathbf{m}$ contributes $p$ singular values with $-\ln s = s|\boldsymbol{\xi}| + O(\ln(2+|\boldsymbol{\xi}|))$, and 2D lattice counting gives $U_{\mathrm{per}} = L_{\mathrm{per}} = p\ell^2/(4\pi s^2)$.

Split the difference between $G_{\mathrm{per}}$ and the free-space kernel $G_{\mathrm{free}}$ as
\[
  G_{\mathrm{per}} - G_{\mathrm{free}} = \Bigl[G_{\mathrm{per}} - \sum_{|\mathbf{m}|_\infty \le 1} G_{\mathrm{free}}(\cdot - \ell(\mathbf{m},0))\Bigr] + \sum_{0 < |\mathbf{m}|_\infty \le 1} G_{\mathrm{free}}(\cdot - \ell(\mathbf{m},0)).
\]
The bracketed remainder solves the homogeneous Helmholtz equation smoothly across the receiver prism and its surrounding $2\ell$-neighborhood (its singularities lie at transverse lattice translates $|\mathbf{m}|_\infty \ge 2$, at distance $\ge \ell$), so Step~1 bounds its count contribution by $O(1)$. For the $8$ adjacent translates $0 < |\mathbf{m}|_\infty \le 1$, applying the dyadic partition of Step~1: scales $r \sim \ell$ contribute $O(1)$, while any nonterminal pair at scale $r \ll \ell$ must lie within $O(r)$ of both facing faces and within $O(r)$ of opposite sides of $[0,\ell]^2$ in at least one transverse coordinate, giving $O(\ell/r + 1)$ source cubes per scale down to $r \ge cs$. Summing $\sum_{cs \le r \le \ell} O(\ell/r + 1) = O(1 + \ell/s)$ proves the prism formula. For prisms of bounded depth $\ge \ell$, adding scales $r \ge c\ell$ costs at most $O(1 + |\ln\ell|)$.

\textbf{Step 3 (Localization to $[-R\sqrt{g}, R\sqrt{g}]^2$).} Fix large $R > 0$ and mesh $\delta > 0$ with $2R/\delta \in \mathbb{Z}$. Tile $[-R\sqrt{g}, R\sqrt{g}]^2$ by squares $Q$ of side $\ell = \delta\sqrt{g}$, and retain only the diagonal blocks $Q \times Q$ (an orthogonal direct sum):
\begin{itemize}
\item \emph{Exterior blocks} (source or receiver outside $[-R\sqrt{g}, R\sqrt{g}]^2$): By compactness and unique contact at $0$, any close pair at small dyadic scale $r$ satisfies $|x-y|=O(r)$, $f(x)+q(y)+g = O(r)$, and $f(x)+q(x) \ge c|x|^2$; local Lipschitz continuity of $q$ gives $|x|^2, |y|^2 \le C'r$, so both heights are $O(r)$ and horizontal coordinates are $O(\sqrt{r})$, yielding at most $O(1/r)$ cubes per scale with $r \ge c R^2 g$. Summing the geometric series gives exterior cost $U_{\mathrm{ext}} \le O(1 + 1/(R^2 g))$ with constant independent of $R, \delta$.
\item \emph{Off-diagonal interior blocks} ($Q \neq Q'$): At scales $r < \ell$, near pairs lie in an $O(r)$-strip along a shared grid line with heights $O(r)$, contributing $O(1 + \ell/r)$ cubes per scale down to $r \ge cg$, plus $O(1 + |\ln\ell|)$ for scales $\ge \ell$. Summing over the fixed number $(2R/\delta)^4$ of off-diagonal pairs gives $O_{R,\delta}(1 + \ell/g + |\ln\ell|) = o(1/g)$ as $g \downarrow 0$ since $\ell = \delta\sqrt{g}$.
\end{itemize}

\textbf{Step 4 (Prism squeeze and iterated limit).} On each diagonal tile $Q \subset [-R\sqrt{g}, R\sqrt{g}]^2$, volume restriction bounds the block below by inscribed prisms of depth $\ell$ and gap $s_Q^+ = g + \max_Q f + \max_Q q$, and above by containing prisms of bounded depth and gap $s_Q^- = g + \min_Q f + \min_Q q$ (using compactness away from $0$ so remote regions stay at height bounded away from zero). Multiplying by $g$, the prism error $g \cdot O(1 + \ell/s_Q^\pm) = O(\sqrt{g}) \to 0$ as $g \downarrow 0$ at fixed $R, \delta$. Substituting $x = \sqrt{g}\,u$, uniform $C^2$ Taylor expansion on $[-R, R]^2$ sends both upper and lower Riemann sums as $g \downarrow 0$ and then $\delta \downarrow 0$ to
\[
  \frac{p}{4\pi} \int_{[-R,R]^2} \frac{du}{\left(1 + \frac{1}{2} u^T H u\right)^2}.
\]
Letting $R \to \infty$ kills the $O(R^{-2})$ exterior error and evaluates the full integral via $v = H^{1/2} u$ and polar coordinates:
\[
  \frac{p}{4\pi\sqrt{\det H}} \int_{\mathbb{R}^2} \frac{dv}{\left(1 + \frac{1}{2}|v|^2\right)^2} = \frac{p}{4\pi\sqrt{\det H}} \cdot 2\pi = \frac{p}{2\sqrt{\det H}}.
\]
Since $U_g < \infty$ at each fixed $g > 0$, the exact water-filling squeeze of Section~\ref{subsec:capacity-tightening} converts $L_g, U_g$ into $L_g/12 \le \liminf/\limsup C_g(P)/(\ln P)^3 \le U_g/12$, proving the capacity invariant $p/(24\sqrt{\det H})$. \qed

\section{Arbitrarily large passive reciprocal relay amplification and multi-relay networks}\label{sec:relays}

We now resolve the passive-relay question of Kuang, Miller, and Miller~\cite[Section~V]{KMM25} in the fixed-frequency ($k > 0$) spatially nonlocal reciprocal model, both for a single passive reciprocal relay ball and for arbitrary finite multi-relay networks with all mutual reflections retained (whether spatially local isotropic permittivities suffice remains Open Question~8.1).

\subsection{Explicit self-operator norm bound and strictly passive reciprocal ball}\label{subsec:self-bound}

Under harmonic time convention $e^{-i\omega t}$, we absorb the positive factor $i\omega\mu_0$ into the rescaled current $J := i\omega\mu_0 J_{\mathrm{phys}}$ so that the radiated electric field reads $E = K J$ (equivalently $E_{\mathrm{phys}} = i\omega\mu_0 K J_{\mathrm{phys}}$). With this normalization, a bounded linear material susceptibility $\chi : L^2(C)^3 \to L^2(C)^3$ mapping total electric field $E$ to induced rescaled current $J = \chi E$ inside a bounded volume $C$ (so $\chi = k^2(\varepsilon_r - 1)I$ for a local isotropic medium) is \emph{reciprocal} if $\chi^T = \chi$ (ordinary transpose without complex conjugation) and \emph{strictly passive (dissipative)} if
\[
  \Im\chi := \frac{\chi - \chi^*}{2i} \ge \eta I > 0
\]
(corresponding to nonnegative absorbed power $\frac{1}{2}\Re\langle J_{\mathrm{phys}}, E\rangle = \frac{1}{2\omega\mu_0}\Im\langle E, \chi E\rangle > 0$ for $E \neq 0$). Let $S := G_{CC}$ be the outgoing free-space electric dyadic restricted to $L^2(C)^3$ (including its distributional contact term). Then $S^T = S$, and $\Im S \ge 0$ (nonnegative radiated power / Poynting theorem: $\frac{1}{2\omega\mu_0}\Im\langle J, S J\rangle \ge 0$): indeed, $\Im G(x,y) = \frac{k}{16\pi^2} \int_{S^2} e^{ik\boldsymbol{\omega}\cdot(x-y)}\,d\Omega(\boldsymbol{\omega})$, so the dyadic inserts the transverse projector $I - \boldsymbol{\omega}\boldsymbol{\omega}^T$, making $\langle J, (\Im S) J\rangle = \frac{k}{16\pi^2}\int_{S^2} |(I-\boldsymbol{\omega}\boldsymbol{\omega}^T)\hat{J}(k\boldsymbol{\omega})|^2\,d\Omega \ge 0$ on every finite union of bounded volumes (the contact term is real).

\begin{lemma}[Explicit vacuum self-operator norm bound]\label{lem:self-bound}
On any bounded volume $C \subset \mathbb{R}^3$ of diameter $D_C := \diam(C)$ at fixed $k > 0$,
\[
  \|S\|_{L^2(C)^3 \to L^2(C)^3} \le \mathcal{B}(k, D_C) := \frac{1}{k^2} + \frac{3}{4} D_C^2 + \frac{1}{9} k D_C^3.
\]
\end{lemma}

\begin{proof}
Decompose $K = G I + k^{-2}\nabla\nabla\cdot(G_0 I) + k^{-2}\nabla\nabla\cdot((G - G_0)I)$, where $G_0(r) = 1/(4\pi r)$.
\begin{enumerate}
\item The static Hessian $\nabla\nabla G_0$ (including its distributional contact term) has whole-space Fourier multiplier $-\boldsymbol{\xi}\boldsymbol{\xi}^T/|\boldsymbol{\xi}|^2$, which is an orthogonal projection of norm $1$; extending by zero and restricting to $C$ gives norm $\le 1/k^2$.
\item For the scalar term $G I$, $|G(r)| = 1/(4\pi r)$ integrates over a ball of radius $D_C$ to $\int_0^{D_C} 4\pi r^2 \frac{dr}{4\pi r} = D_C^2/2$, giving Schur bound $\le D_C^2/2$.
\item Write the smooth remainder as $f(r) = G(r) - G_0(r) = \frac{ik}{4\pi}\int_0^1 e^{ikrt}\,dt$. Since $|f'(r)| \le k^2/(8\pi)$ and $|f''(r)| \le k^3/(12\pi)$, $f$ has bounded first derivative and contributes no contact delta at $r=0$. The Hessian $\nabla\nabla f(r)$ has radial eigenvalue $f''(r)$ (magnitude $\le k^3/(12\pi)$) and doubly degenerate transverse eigenvalue $f'(r)/r$ (magnitude $\le k^2/(8\pi r)$). Integrating the upper bound $k^3/(12\pi) + k^2/(8\pi r)$ over $B_{D_C}$ and dividing by $k^2$ yields $\frac{1}{9} k D_C^3 + \frac{1}{4} D_C^2$.
\end{enumerate}
Adding the three pieces gives $k^{-2} + \frac{3}{4}D_C^2 + \frac{1}{9}k D_C^3$.
\end{proof}

\textbf{Constructing a strictly passive reciprocal $T$-operator ball.} Choose $\alpha > 0$ small enough that $(3\alpha/2)\|S\| < 1$ and $(3\alpha/2)^2 \|\Im S\| < \alpha/2$ (explicitly, $\alpha = 1/(10 \mathcal{B}(k,D_C))$ ensures $(3\alpha/2)\|S\| \le 0.15$). For \emph{any} complex-symmetric perturbation $E^T = E$ with $\|E\| \le \alpha/2$, set $T := i\alpha I + E$. Then $T$ is boundedly invertible and reciprocal. Writing the Lippmann--Schwinger equation $J = \chi(E_{\mathrm{inc}} + SJ)$ as $(\chi^{-1} - S)J = E_{\mathrm{inc}}$, enforcing $T = (\chi^{-1} - S)^{-1}$ corresponds to $\chi^{-1} = T^{-1} + S$, and by Neumann convergence
\[
  \chi := (T^{-1} + S)^{-1} = (I + T S)^{-1} T
\]
is bounded, reciprocal ($\chi^T = \chi$), and uniquely solves $J = \chi(E_{\mathrm{inc}} + S J)$ as $J = T E_{\mathrm{inc}}$. Moreover,
\[
  \Im T - T^* (\Im S) T \ge \left[\frac{\alpha}{2} - \left(\frac{3\alpha}{2}\right)^2 \|\Im S\|\right] I > 0, \qquad
  \Im \chi = \chi^* \left[ (T^{-1})^* (\Im T) T^{-1} - \Im S \right] \chi > 0.
\]
With $\alpha = 1/(10 \mathcal{B}(k,D_C))$, $\Im T - T^*(\Im S)T \ge 0.275\alpha I$ and $\|T^{-1}\chi v\| \ge \|v\|/(1+\|ST\|) \ge \|v\|/1.15$, yielding explicit uniform strict dissipation $\Im\chi \ge \frac{0.275\alpha}{1.15^2} I$ (for the unit ball $D_C=2$ at $k=1$, $\mathcal{B} = 44/9 \approx 4.889$, certifying $\Im\chi \ge 0.00425\, I$).

\subsection{\texorpdfstring{Theorem~\ref{thm:relay}}{Theorem 4}: single passive reciprocal relay amplification}\label{subsec:single-relay}

\begin{theorem}[Single passive reciprocal nonlocal relay]\label{thm:relay}
In the setting of Theorem~\ref{thm:maxwell} at fixed $k > 0$, introduce a third disjoint ball $C$. Write $D = G_{BA}$ (direct), $X = G_{CA}$, $Y = G_{BC}$ (relay legs), and $h_{ij}$ for the pairwise inversive distances. Put
\[
  c_0 := \frac{1}{6 h_{AB}^2}, \qquad c_1 := \frac{1}{6 (h_{AC} + h_{CB})^2}.
\]
For any bounded linear $T$-operator $T : L^2(C)^3 \to L^2(C)^3$, the full transfer operator is $D + YTX$. Then:
\begin{enumerate}
\item For the scattered channel $YTX$ alone, the sharp supremal leading coefficient of $C(P)/(\ln P)^3$ over all bounded $T$ of any fixed positive norm ceiling is $c_1$, and there exists a \emph{single fixed} strictly passive reciprocal susceptibility $\chi$ on $C$ attaining $c_1$ as $P \to \infty$.
\item Including the direct path $D$, there exists a single fixed strictly passive reciprocal $\chi$ on $C$ such that
\[
  \max(c_0, c_1) \le \liminf_{P\to\infty} \frac{C(P)}{(\ln P)^3} \le \limsup_{P\to\infty} \frac{C(P)}{(\ln P)^3} \le c_0 + c_1,
\]
where the upper bound $c_0 + c_1$ holds for every fixed bounded $T$.
\item For three equal unit balls arranged collinearly in order $A, C, B$ with adjacent surface gaps $g > 0$ (so center distances are $2+g$ and $4+2g$), choosing at each fixed gap $g > 0$ a fixed strictly passive reciprocal susceptibility $\chi$ on $C$ as in part~(2), taking $P \to \infty$ first at each fixed geometry, and then letting $g \downarrow 0$ gives $h_{AB} \to \arccosh(7)$ while $h_{AC} = h_{CB} \sim 2\sqrt{g}$, hence
\[
  \frac{c_1}{c_0} \sim \frac{\arccosh(7)^2}{16 g} \to \infty \qquad (g \downarrow 0).
\]
Thus even with full direct-path interference, a single fixed strictly passive reciprocal third ball amplifies the leading high-SNR capacity coefficient by an arbitrarily large factor.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Upper bounds.} By exterior-power (Weyl--Horn~\cite{Hor50}) multiplicative majorization, for every $n \ge 1$,
\[
  \prod_{j=1}^n s_j(YTX) \le \|T\|^n \prod_{j=1}^n s_j(X) s_j(Y).
\]
Hence the sequence $\{\ln s_j(YTX)\}$ is weakly majorized by $\{\ln(\|T\| s_j(X) s_j(Y))\}$. Because $u \mapsto \ln(1 + P e^{2u})$ is increasing and convex, majorization bounds $\sum_j \ln(1 + P s_j(YTX)^2) \le \sum_j \ln(1 + P\|T\|^2 s_j(X)^2 s_j(Y)^2)$. Since $-\ln(s_j(X)s_j(Y))/\sqrt{j} \to (h_{AC} + h_{CB})/\sqrt{2}$ by Theorem~\ref{thm:maxwell}, the proxy integral yields leading coefficient $c_1$. To include $D$, grant the receiver two independent observations $D J + N_1$ and $YTX J + N_2$ with independent half-variance noise (whose sum recovers the physical channel); conditional independence bounds $C_{D+YTX}(P) \le C_D(2P) + C_{YTX}(2P)$, yielding upper coefficient $c_0 + c_1$.

\textbf{Lower bound via principal-angle symmetric involutions and Borel--Cantelli.} Let $U_n \subset L^2(C)^3$ be the span of the first $n$ left singular vectors of $X$, and $V_n \subset L^2(C)^3$ the span of the first $n$ right singular vectors of $Y$. Let $\mathcal{K}$ denote componentwise complex conjugation. Choose principal orthonormal bases $\{u_j\}_{j=1}^n$ of $\mathcal{K} U_n$ and $\{v_j\}_{j=1}^n$ of $V_n$ with real, nonnegative diagonal cross-Gram matrix $\langle u_i, v_j\rangle = \sigma_j \delta_{ij}$. Because distinct principal pairs span mutually orthogonal subspaces, swapping each pair $(u_j, v_j)$ while conjugating coefficients defines a well-defined conjugate-linear isometric involution $J_n$ on $\operatorname{span}(\mathcal{K} U_n \cup V_n)$ (consistent even when $\sigma_j = 1$, where $u_j = v_j$). Extending by zero on the orthogonal complement defines a finite-rank ($\le 2n$) symmetric contraction $W_n := J_n \mathcal{K}$ satisfying $W_n^T = W_n$ (equivalently $\mathcal{K} W_n^* \mathcal{K} = W_n$), $\|W_n\| \le 1$, and mapping $U_n$ isometrically onto $V_n$.

Choose $w_n = c/n^2 > 0$ with $\sum_{n=1}^\infty w_n \le \alpha/4$ and independent uniform phases $z_n \in S^1$, and form the norm-convergent series
\[
  T_0 := i\alpha I + \sum_{n=1}^\infty w_n z_n W_n.
\]
Consider the $n \times n$ compression $M_n$ of $D + Y T_0 X$ between the first $n$ right singular vectors of $X$ and the first $n$ left singular vectors of $Y$. Conditioned on all phases except $z_n$, $\det M_n$ is a degree-$n$ polynomial in $z_n$ whose leading coefficient has modulus $w_n^n \prod_{j=1}^n s_j(X) s_j(Y)$ because $W_n$ maps $U_n$ isometrically onto $V_n$. For any complex root $\zeta$, the fraction of $S^1$ within distance $n^{-4}$ of $\zeta$ is at most $C n^{-4}$. A union bound over the $n$ roots gives probability $\le C n^{-3}$ that $|\det M_n| < n^{-4n} w_n^n \prod_{j=1}^n s_j(X)s_j(Y)$. By Borel--Cantelli, for almost every \emph{single} phase sequence, all sufficiently large $n$ satisfy
\[
  \ln|\det M_n| \ge \sum_{j=1}^n \ln(s_j(X) s_j(Y)) - O(n \ln n),
\]
simultaneously both with $D$ present and with $D=0$. Feeding equal independent complex Gaussian powers $P/n$ into these $n$ input directions gives $\ln\det(I + \frac{P}{n} M_n M_n^*) \ge n\ln(P/n) + 2\ln|\det M_n|$. Choosing $n \sim (\ln P)^2 / [2(h_{AC} + h_{CB})^2]$ achieves leading coefficient $c_1$ (the $O(n\ln n)$ loss is negligible beside $n^{3/2}$).

To guarantee $\max(c_0, c_1)$ simultaneously without assuming constructive interference, fix a good $T_0$ above (say with the relay determinant bound holding for all $n \ge N_1$) and rotate it by a common phase $z$ on a small arc $|z-1| \le 1/8$ around $1$ (keeping $\|z T_0 - i\alpha I\| \le \alpha/2$, strictly inside the passive ball of Section~\ref{subsec:self-bound}). For the relay compressions $D + z Y T_0 X$, the leading $z^n$-coefficient is the already controlled $\det(Y T_0 X)_{\mathrm{comp}}$; for the direct-path compressions of $D + z Y T_0 X$ in the first $n$ singular directions of $D$, the reversed polynomial $z^n p(1/z)$ has degree $n$ and leading coefficient of modulus $\prod_{j=1}^n s_j(D) > 0$. On an arc of angular length $\theta_{\mathrm{arc}}$, each family has exceptional probability $\le 2\pi/(\theta_{\mathrm{arc}} n^3)$ at distance $\varepsilon = n^{-4}$, and choosing $N_0 \ge \max(N_1,\, 2 + \sqrt{2\pi/\theta_{\mathrm{arc}}})$ makes $\sum_{n \ge N_0} 4\pi/(\theta_{\mathrm{arc}} n^3) < 1$. Hence there exists a common $z$ preserving both families simultaneously for all $n \ge N_0$, proving $\liminf C(P)/(\ln P)^3 \ge \max(c_0, c_1)$.
\end{proof}

\begin{figure}[!t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=ax2A,
  at={(0, 7.05cm)},
  width=13.2cm, height=4.65cm,
  scale only axis,
  xmode=log, ymode=log,
  xmin=0.001, xmax=1.0,
  ymin=0.35, ymax=1200,
  xtick={0.001, 0.01, 0.1, 1},
  xticklabels={$10^{-3}$, $10^{-2}$, $10^{-1}$, $1$},
  ytick={1, 10, 100, 1000},
  xlabel={Adjacent surface gap $g/a$ (collinear unit balls $A$--$C$--$B$)},
  ylabel={Scattered/lower-edge ratio $c/c_0$},
  xlabel style={font=\small},
  ylabel style={font=\small},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  title={(a) \textbf{Theorem 4 relay band}: scattered-path ratio $c_1/c_0 \sim \operatorname{arccosh}(7)^2/(16g)$},
  title style={font=\small, at={(0.0,1.02)}, anchor=south west, xshift=-2pt},
  clip=true,
]
  \addplot[draw=none, fill=failsK!16] coordinates {(0.001,1200) (0.001,435.011) (0.00107978,402.976) (0.00116591,373.309) (0.00125893,345.833) (0.00135936,320.387) (0.0014678,296.821) (0.00158489,274.996) (0.00171133,254.784) (0.00184785,236.064) (0.00199526,218.728) (0.00215443,202.673) (0.00232631,187.804) (0.00251189,174.033) (0.00271227,161.28) (0.00292864,149.469) (0.00316228,138.531) (0.00341455,128.401) (0.00368695,119.019) (0.00398107,110.33) (0.00429866,102.284) (0.00464159,94.8314) (0.00501187,87.9297) (0.0054117,81.538) (0.00584341,75.6185) (0.00630957,70.1363) (0.00681292,65.0592) (0.00735642,60.3572) (0.00794328,56.0025) (0.00857696,51.9696) (0.00926119,48.2346) (0.01,44.7756) (0.0107978,41.5722) (0.0116591,38.6054) (0.0125893,35.8578) (0.0135936,33.3132) (0.014678,30.9566) (0.0158489,28.7741) (0.0171133,26.7528) (0.0184785,24.8809) (0.0199526,23.1472) (0.0215443,21.5417) (0.0232631,20.0548) (0.0251189,18.6777) (0.0271227,17.4023) (0.0292864,16.2212) (0.0316228,15.1273) (0.0341455,14.1143) (0.0368695,13.1761) (0.0398107,12.3072) (0.0429866,11.5025) (0.0464159,10.7572) (0.0501187,10.067) (0.054117,9.42776) (0.0584341,8.83575) (0.0630957,8.28747) (0.0681292,7.7797) (0.0735642,7.30942) (0.0794328,6.87388) (0.0857696,6.47051) (0.0926119,6.09692) (0.1,5.75093) (0.107978,5.43048) (0.116591,5.13369) (0.125893,4.85881) (0.135936,4.60422) (0.14678,4.36843) (0.158489,4.15003) (0.171133,3.94774) (0.184785,3.76038) (0.199526,3.58684) (0.215443,3.42609) (0.232631,3.27718) (0.251189,3.13925) (0.271227,3.01147) (0.292864,2.8931) (0.316228,2.78344) (0.341455,2.68184) (0.368695,2.5877) (0.398107,2.50047) (0.429866,2.41964) (0.464159,2.34473) (0.501187,2.2753) (0.54117,2.21094) (0.584341,2.15128) (0.630957,2.09596) (0.681292,2.04465) (0.735642,1.99707) (0.794328,1.95293) (0.857696,1.91197) (0.926119,1.87396) (1,1.83866) (1,1200)} -- cycle;
  \addplot[draw=none, fill=unknownK!95] coordinates {(0.001,435.011) (0.00107978,402.976) (0.00116591,373.309) (0.00125893,345.833) (0.00135936,320.387) (0.0014678,296.821) (0.00158489,274.996) (0.00171133,254.784) (0.00184785,236.064) (0.00199526,218.728) (0.00215443,202.673) (0.00232631,187.804) (0.00251189,174.033) (0.00271227,161.28) (0.00292864,149.469) (0.00316228,138.531) (0.00341455,128.401) (0.00368695,119.019) (0.00398107,110.33) (0.00429866,102.284) (0.00464159,94.8314) (0.00501187,87.9297) (0.0054117,81.538) (0.00584341,75.6185) (0.00630957,70.1363) (0.00681292,65.0592) (0.00735642,60.3572) (0.00794328,56.0025) (0.00857696,51.9696) (0.00926119,48.2346) (0.01,44.7756) (0.0107978,41.5722) (0.0116591,38.6054) (0.0125893,35.8578) (0.0135936,33.3132) (0.014678,30.9566) (0.0158489,28.7741) (0.0171133,26.7528) (0.0184785,24.8809) (0.0199526,23.1472) (0.0215443,21.5417) (0.0232631,20.0548) (0.0251189,18.6777) (0.0271227,17.4023) (0.0292864,16.2212) (0.0316228,15.1273) (0.0341455,14.1143) (0.0368695,13.1761) (0.0398107,12.3072) (0.0429866,11.5025) (0.0464159,10.7572) (0.0501187,10.067) (0.054117,9.42776) (0.0584341,8.83575) (0.0630957,8.28747) (0.0681292,7.7797) (0.0735642,7.30942) (0.0794328,6.87388) (0.0857696,6.47051) (0.0926119,6.09692) (0.1,5.75093) (0.107978,5.43048) (0.116591,5.13369) (0.125893,4.85881) (0.135936,4.60422) (0.14678,4.36843) (0.158489,4.15003) (0.171133,3.94774) (0.184785,3.76038) (0.199526,3.58684) (0.215443,3.42609) (0.232631,3.27718) (0.251189,3.13925) (0.271227,3.01147) (0.292864,2.8931) (0.316228,2.78344) (0.341455,2.68184) (0.368695,2.5877) (0.398107,2.50047) (0.429866,2.41964) (0.464159,2.34473) (0.501187,2.2753) (0.54117,2.21094) (0.584341,2.15128) (0.630957,2.09596) (0.681292,2.04465) (0.735642,1.99707) (0.794328,1.95293) (0.857696,1.91197) (0.926119,1.87396) (1,1.83866) (1,1) (0.926119,1) (0.857696,1) (0.794328,1) (0.735642,1) (0.681292,1.04465) (0.630957,1.09596) (0.584341,1.15128) (0.54117,1.21094) (0.501187,1.2753) (0.464159,1.34473) (0.429866,1.41964) (0.398107,1.50047) (0.368695,1.5877) (0.341455,1.68184) (0.316228,1.78344) (0.292864,1.8931) (0.271227,2.01147) (0.251189,2.13925) (0.232631,2.27718) (0.215443,2.42609) (0.199526,2.58684) (0.184785,2.76038) (0.171133,2.94774) (0.158489,3.15003) (0.14678,3.36843) (0.135936,3.60422) (0.125893,3.85881) (0.116591,4.13369) (0.107978,4.43048) (0.1,4.75093) (0.0926119,5.09692) (0.0857696,5.47051) (0.0794328,5.87388) (0.0735642,6.30942) (0.0681292,6.7797) (0.0630957,7.28747) (0.0584341,7.83575) (0.054117,8.42776) (0.0501187,9.06698) (0.0464159,9.7572) (0.0429866,10.5025) (0.0398107,11.3072) (0.0368695,12.1761) (0.0341455,13.1143) (0.0316228,14.1273) (0.0292864,15.2212) (0.0271227,16.4023) (0.0251189,17.6777) (0.0232631,19.0548) (0.0215443,20.5417) (0.0199526,22.1472) (0.0184785,23.8809) (0.0171133,25.7528) (0.0158489,27.7741) (0.014678,29.9566) (0.0135936,32.3132) (0.0125893,34.8578) (0.0116591,37.6054) (0.0107978,40.5722) (0.01,43.7756) (0.00926119,47.2346) (0.00857696,50.9696) (0.00794328,55.0025) (0.00735642,59.3572) (0.00681292,64.0592) (0.00630957,69.1363) (0.00584341,74.6185) (0.0054117,80.538) (0.00501187,86.9297) (0.00464159,93.8314) (0.00429866,101.284) (0.00398107,109.33) (0.00368695,118.019) (0.00341455,127.401) (0.00316228,137.531) (0.00292864,148.469) (0.00271227,160.28) (0.00251189,173.033) (0.00232631,186.804) (0.00215443,201.673) (0.00199526,217.728) (0.00184785,235.064) (0.00171133,253.784) (0.00158489,273.996) (0.0014678,295.821) (0.00135936,319.387) (0.00125893,344.833) (0.00116591,372.309) (0.00107978,401.976) (0.001,434.011)} -- cycle;

  \addplot[archAmber, dash dot, line width=1.35pt] coordinates {(0.001,1) (1.0,1)};
  \addplot[black!55, dashed, line width=1.0pt] coordinates {(0.001,433.595) (0.00107978,401.56) (0.00116591,371.892) (0.00125893,344.416) (0.00135936,318.97) (0.0014678,295.405) (0.00158489,273.58) (0.00171133,253.367) (0.00184785,234.648) (0.00199526,217.312) (0.00215443,201.257) (0.00232631,186.388) (0.00251189,172.617) (0.00271227,159.864) (0.00292864,148.053) (0.00316228,137.115) (0.00341455,126.984) (0.00368695,117.603) (0.00398107,108.914) (0.00429866,100.867) (0.00464159,93.4151) (0.00501187,86.5135) (0.0054117,80.1218) (0.00584341,74.2023) (0.00630957,68.7201) (0.00681292,63.643) (0.00735642,58.9409) (0.00794328,54.5863) (0.00857696,50.5534) (0.00926119,46.8185) (0.01,43.3595) (0.0107978,40.156) (0.0116591,37.1892) (0.0125893,34.4416) (0.0135936,31.897) (0.014678,29.5405) (0.0158489,27.358) (0.0171133,25.3367) (0.0184785,23.4648) (0.0199526,21.7312) (0.0215443,20.1257) (0.0232631,18.6388) (0.0251189,17.2617) (0.0271227,15.9864) (0.0292864,14.8053) (0.0316228,13.7115) (0.0341455,12.6984) (0.0368695,11.7603) (0.0398107,10.8914) (0.0429866,10.0867) (0.0464159,9.34151) (0.0501187,8.65135) (0.054117,8.01218) (0.0584341,7.42023) (0.0630957,6.87201) (0.0681292,6.3643) (0.0735642,5.89409) (0.0794328,5.45863) (0.0857696,5.05534) (0.0926119,4.68185) (0.1,4.33595) (0.107978,4.0156) (0.116591,3.71892) (0.125893,3.44416) (0.135936,3.1897) (0.14678,2.95405) (0.158489,2.7358) (0.171133,2.53367) (0.184785,2.34648) (0.199526,2.17312) (0.215443,2.01257) (0.232631,1.86388) (0.251189,1.72617) (0.271227,1.59864) (0.292864,1.48053) (0.316228,1.37115) (0.341455,1.26984) (0.368695,1.17603) (0.398107,1.08914) (0.429866,1.00867) (0.464159,0.934151) (0.501187,0.865135) (0.54117,0.801218) (0.584341,0.742023) (0.630957,0.687201) (0.681292,0.63643) (0.735642,0.589409) (0.794328,0.545863) (0.857696,0.505534) (0.926119,0.468185) (1,0.433595)};
  \addplot[archTeal, line width=1.9pt] coordinates {(0.001,434.011) (0.00107978,401.976) (0.00116591,372.309) (0.00125893,344.833) (0.00135936,319.387) (0.0014678,295.821) (0.00158489,273.996) (0.00171133,253.784) (0.00184785,235.064) (0.00199526,217.728) (0.00215443,201.673) (0.00232631,186.804) (0.00251189,173.033) (0.00271227,160.28) (0.00292864,148.469) (0.00316228,137.531) (0.00341455,127.401) (0.00368695,118.019) (0.00398107,109.33) (0.00429866,101.284) (0.00464159,93.8314) (0.00501187,86.9297) (0.0054117,80.538) (0.00584341,74.6185) (0.00630957,69.1363) (0.00681292,64.0592) (0.00735642,59.3572) (0.00794328,55.0025) (0.00857696,50.9696) (0.00926119,47.2346) (0.01,43.7756) (0.0107978,40.5722) (0.0116591,37.6054) (0.0125893,34.8578) (0.0135936,32.3132) (0.014678,29.9566) (0.0158489,27.7741) (0.0171133,25.7528) (0.0184785,23.8809) (0.0199526,22.1472) (0.0215443,20.5417) (0.0232631,19.0548) (0.0251189,17.6777) (0.0271227,16.4023) (0.0292864,15.2212) (0.0316228,14.1273) (0.0341455,13.1143) (0.0368695,12.1761) (0.0398107,11.3072) (0.0429866,10.5025) (0.0464159,9.7572) (0.0501187,9.06698) (0.054117,8.42776) (0.0584341,7.83575) (0.0630957,7.28747) (0.0681292,6.7797) (0.0735642,6.30942) (0.0794328,5.87388) (0.0857696,5.47051) (0.0926119,5.09692) (0.1,4.75093) (0.107978,4.43048) (0.116591,4.13369) (0.125893,3.85881) (0.135936,3.60422) (0.14678,3.36843) (0.158489,3.15003) (0.171133,2.94774) (0.184785,2.76038) (0.199526,2.58684) (0.215443,2.42609) (0.232631,2.27718) (0.251189,2.13925) (0.271227,2.01147) (0.292864,1.8931) (0.316228,1.78344) (0.341455,1.68184) (0.368695,1.5877) (0.398107,1.50047) (0.429866,1.41964) (0.464159,1.34473) (0.501187,1.2753) (0.54117,1.21094) (0.584341,1.15128) (0.630957,1.09596) (0.681292,1.04465) (0.735642,1) (0.794328,1) (0.857696,1) (0.926119,1) (1,1)};
  \addplot[archTeal, densely dotted, line width=1.15pt] coordinates {(0.001,435.011) (0.00107978,402.976) (0.00116591,373.309) (0.00125893,345.833) (0.00135936,320.387) (0.0014678,296.821) (0.00158489,274.996) (0.00171133,254.784) (0.00184785,236.064) (0.00199526,218.728) (0.00215443,202.673) (0.00232631,187.804) (0.00251189,174.033) (0.00271227,161.28) (0.00292864,149.469) (0.00316228,138.531) (0.00341455,128.401) (0.00368695,119.019) (0.00398107,110.33) (0.00429866,102.284) (0.00464159,94.8314) (0.00501187,87.9297) (0.0054117,81.538) (0.00584341,75.6185) (0.00630957,70.1363) (0.00681292,65.0592) (0.00735642,60.3572) (0.00794328,56.0025) (0.00857696,51.9696) (0.00926119,48.2346) (0.01,44.7756) (0.0107978,41.5722) (0.0116591,38.6054) (0.0125893,35.8578) (0.0135936,33.3132) (0.014678,30.9566) (0.0158489,28.7741) (0.0171133,26.7528) (0.0184785,24.8809) (0.0199526,23.1472) (0.0215443,21.5417) (0.0232631,20.0548) (0.0251189,18.6777) (0.0271227,17.4023) (0.0292864,16.2212) (0.0316228,15.1273) (0.0341455,14.1143) (0.0368695,13.1761) (0.0398107,12.3072) (0.0429866,11.5025) (0.0464159,10.7572) (0.0501187,10.067) (0.054117,9.42776) (0.0584341,8.83575) (0.0630957,8.28747) (0.0681292,7.7797) (0.0735642,7.30942) (0.0794328,6.87388) (0.0857696,6.47051) (0.0926119,6.09692) (0.1,5.75093) (0.107978,5.43048) (0.116591,5.13369) (0.125893,4.85881) (0.135936,4.60422) (0.14678,4.36843) (0.158489,4.15003) (0.171133,3.94774) (0.184785,3.76038) (0.199526,3.58684) (0.215443,3.42609) (0.232631,3.27718) (0.251189,3.13925) (0.271227,3.01147) (0.292864,2.8931) (0.316228,2.78344) (0.341455,2.68184) (0.368695,2.5877) (0.398107,2.50047) (0.429866,2.41964) (0.464159,2.34473) (0.501187,2.2753) (0.54117,2.21094) (0.584341,2.15128) (0.630957,2.09596) (0.681292,2.04465) (0.735642,1.99707) (0.794328,1.95293) (0.857696,1.91197) (0.926119,1.87396) (1,1.83866)};
  \addplot[only marks, mark=*, mark size=1.8pt, archTeal] coordinates {(0.73205,1.0)};

  \node[font=\footnotesize, text=failsK!85!black] at (axis cs:0.025, 310)
    {\textbf{Excluded} above $1 + c_1/c_0$ (Thm.\ 4)};
  \node[font=\scriptsize, text=archTeal!85!black, align=left, anchor=west] at (axis cs:0.0014, 4.4)
    {Scattered-path lower edge $\max(1, c_1/c_0)$\\[-1pt]Asymptotic $c_1/c_0 \sim \operatorname{arccosh}(7)^2/(16g)$ (dashed)};
  \draw[->, >=Latex, line width=0.7pt, archTeal!85!black] (axis cs:0.032, 6.2) -- (axis cs:0.048, 10.4);

  \node[font=\scriptsize, text=archAmber!90!black, anchor=south west,
        fill=white, fill opacity=0.94, text opacity=1, inner sep=1pt]
    at (axis cs:0.0014, 1.18)
    {Vacuum baseline $c_0$ ($=1$)};
  \draw[->, >=Latex, line width=0.65pt, black!75] (axis cs:0.56, 4.0) -- (axis cs:0.72, 1.18);
  \node[font=\scriptsize, text=black!80, align=right, anchor=east, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt, rounded corners=1pt]
    at (axis cs:0.95, 7.2) {Crossover $c_1 = c_0$\\[-1pt]$g/a = \sqrt{3}-1 \approx 0.732$};
\end{axis}

\node[draw=black!35, fill=white, rounded corners=2pt, inner sep=4pt, anchor=north east]
  at ([xshift=-0.20cm, yshift=-0.18cm]ax2A.north east) {    \begin{tikzpicture}[scale=0.62, every node/.style={anchor=center}]
      \draw[fill=archBlue!18, draw=archBlue, thick] (0,0) circle (0.52);
      \draw[fill=archTeal!22, draw=archTeal, thick] (1.60,0) circle (0.52);
      \draw[fill=archBlue!18, draw=archBlue, thick] (3.20,0) circle (0.52);
      \node[font=\scriptsize] at (0,0) {$A$};
      \node[font=\scriptsize] at (1.60,0) {$C$};
      \node[font=\scriptsize] at (3.20,0) {$B$};
      \draw[<->, >=Latex, thin, black!75] (0.56,0) -- (1.04,0) node[midway, below=1pt, font=\tiny] {$g$};
      \draw[<->, >=Latex, thin, black!75] (2.16,0) -- (2.64,0) node[midway, below=1pt, font=\tiny] {$g$};
      \draw[->, >=Latex, thick, archTeal] (0.24,0.58) to[bend left=26] node[midway, above=1pt, font=\tiny, text=archTeal!90!black] {$h_{AC}$} (1.36,0.58);
      \draw[->, >=Latex, thick, archTeal] (1.84,0.58) to[bend left=26] node[midway, above=1pt, font=\tiny, text=archTeal!90!black] {$h_{CB}$} (2.96,0.58);
      \draw[->, >=Latex, thick, archAmber, dash dot] (0.18,-0.60) to[bend right=24] node[midway, below=1pt, font=\tiny, text=archAmber!90!black] {direct $h_{AB}$} (3.02,-0.60);
    \end{tikzpicture}};

\begin{axis}[
  name=ax2B,
  at={(0, 0cm)},
  width=13.2cm, height=4.65cm,
  scale only axis,
  xmin=0, xmax=20,
  ymin=0, ymax=26.5,
  xlabel={$\sqrt{n}$ (singular-value index $n = 1,\dots,400$)},
  ylabel={$-\ln s_n(K)$},
  xlabel style={font=\small},
  ylabel style={font=\small},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.015,0.975)}, anchor=north west, fill=white, fill opacity=0.94,
                 draw=black!25, rounded corners=2pt, inner sep=2.5pt, row sep=-1pt,
                 cells={anchor=west}, legend columns=2, column sep=6pt},
  title={(b) \textbf{Full-wave 3D Maxwell} ($d=2.5, g=0.5$): all $k$ \& tangential collapse to $h/\sqrt{2}$},
  title style={font=\small, at={(0.0,1.02)}, anchor=south west, xshift=-2pt},
  clip=true,
]
  \addplot[draw=none, fill=failsK!14, forget plot] coordinates {(0,0) (20,5.73414) (20,0)} -- cycle;

  \addplot[holdsK, dashed, line width=1.6pt] coordinates {(0,0) (20,19.6052)};
  \addlegendentry{Exact $h/\sqrt{2} \approx 0.980$}

  \addplot[archBlue, densely dashed, line width=1.35pt] coordinates {(0,0) (20,5.7341)};
  \addlegendentry{Concentric \cite{KMM25} ($0.287$)}

  \addplot[archTeal, line width=1.25pt] coordinates {(1.0000,0.5622) (1.4142,0.8804) (1.7321,0.8804) (2.0000,1.4076) (2.4495,1.5654) (3.0000,2.4412) (3.6056,3.0706) (4.1231,3.5440) (4.5826,3.9383) (5.0990,4.2946) (5.5678,4.8189) (6.0000,5.4508) (6.4031,5.5283) (6.7823,6.1237) (7.1414,6.6129) (7.4833,6.7137) (7.8102,6.9786) (8.1240,7.5612) (8.4261,7.8573) (8.7178,7.9334) (9.0000,8.3235) (9.2736,8.7425) (9.5394,9.0061) (9.7980,9.1196) (10.0499,9.2191) (10.2956,9.7125) (10.5357,9.9419) (10.7703,10.3804) (11.0000,10.4253) (11.2250,10.4531) (11.4455,10.5700) (11.6619,11.0993) (11.8743,11.3538) (12.0830,11.6827) (12.2882,11.7584) (12.4900,11.7918) (12.6886,11.8639) (12.8841,12.0162) (13.0767,12.4742) (13.2665,12.6523) (13.4536,13.0035) (13.6382,13.0677) (13.8203,13.1333) (14.0000,13.2217) (14.1774,13.4683) (14.3527,13.5646) (14.5258,13.9722) (14.6969,14.2824) (14.8661,14.3269) (15.0333,14.3821) (15.1987,14.4471) (15.3623,14.6170) (15.5242,14.9087) (15.6844,15.0171) (15.8430,15.2250) (16.0000,15.3620) (16.1555,15.6136) (16.3095,15.6701) (16.4621,15.6999) (16.6132,16.0002) (16.7631,16.0482) (16.9115,16.3386) (17.0587,16.5370) (17.2047,16.6012) (17.3494,16.7722) (17.4929,16.9276) (17.6352,16.9647) (17.7764,17.0089) (17.9165,17.0278) (18.0555,17.4334) (18.1934,17.5539) (18.3303,17.7680) (18.4662,17.9883) (18.6011,18.0383) (18.7350,18.1817) (18.8680,18.2465) (19.0000,18.2816) (19.1311,18.3117) (19.2614,18.3350) (19.3907,18.8079) (19.5192,18.8342) (19.6469,19.1400) (19.7737,19.3820) (19.8997,19.4284) (20.0000,19.4794)};
  \addlegendentry{$k=1$, full $L^2(\partial B)^3$}
  \addplot[archTeal, densely dotted, line width=1.25pt] coordinates {(1.0000,1.1008) (1.4142,1.3042) (1.7321,1.3042) (2.0000,1.9305) (2.4495,2.1452) (3.0000,2.7496) (3.6056,3.6102) (4.1231,3.9057) (4.5826,4.2940) (5.0990,4.8440) (5.5678,5.3539) (6.0000,5.8808) (6.4031,6.0905) (6.7823,6.6411) (7.1414,7.0644) (7.4833,7.3062) (7.8102,7.3534) (8.1240,8.0045) (8.4261,8.3431) (8.7178,8.5830) (9.0000,8.6716) (9.2736,8.9759) (9.5394,9.3841) (9.7980,9.7810) (10.0499,9.8691) (10.2956,10.0511) (10.5357,10.1504) (10.7703,10.6874) (11.0000,10.8142) (11.2250,11.0877) (11.4455,11.1527) (11.6619,11.4541) (11.8743,11.5379) (12.0830,12.0179) (12.2882,12.1324) (12.4900,12.3497) (12.6886,12.3984) (12.8841,12.4388) (13.0767,12.9013) (13.2665,13.1356) (13.4536,13.4726) (13.6382,13.5492) (13.8203,13.6553) (14.0000,13.6930) (14.1774,13.7300) (14.3527,13.7757) (14.5258,14.3214) (14.6969,14.7038) (14.8661,14.9165) (15.0333,14.9533) (15.1987,14.9954) (15.3623,15.0190) (15.5242,15.0589) (15.6844,15.0878) (15.8430,15.7054) (16.0000,15.8633) (16.1555,16.2647) (16.3095,16.2864) (16.4621,16.3220) (16.6132,16.3508) (16.7631,16.3762) (16.9115,16.4016) (17.0587,16.5926) (17.2047,17.0487) (17.3494,17.2330) (17.4929,17.5814) (17.6352,17.6187) (17.7764,17.6510) (17.9165,17.6780) (18.0555,17.6883) (18.1934,17.7759) (18.3303,17.9047) (18.4662,18.0388) (18.6011,18.4329) (18.7350,18.6076) (18.8680,18.9027) (19.0000,18.9379) (19.1311,18.9822) (19.2614,19.0017) (19.3907,19.0620) (19.5192,19.0959) (19.6469,19.2227) (19.7737,19.4579) (19.8997,19.5263) (20.0000,19.8136)};
  \addlegendentry{$k=1$, tangential $L^2_{\mathrm{tan}}$}

  \addplot[archAmber, line width=1.25pt] coordinates {(1.0000,1.0671) (1.4142,1.0671) (1.7321,1.4784) (2.0000,1.8639) (2.4495,1.9589) (3.0000,3.0577) (3.6056,3.2838) (4.1231,3.7418) (4.5826,4.4207) (5.0990,5.0570) (5.5678,5.3931) (6.0000,5.9260) (6.4031,6.1943) (6.7823,6.9616) (7.1414,7.0187) (7.4833,7.2750) (7.8102,7.7642) (8.1240,8.2830) (8.4261,8.3606) (8.7178,8.4488) (9.0000,9.1172) (9.2736,9.2295) (9.5394,9.6373) (9.7980,9.7448) (10.0499,9.8634) (10.2956,10.0689) (10.5357,10.6457) (10.7703,10.8406) (11.0000,11.0134) (11.2250,11.0949) (11.4455,11.2580) (11.6619,11.6319) (11.8743,12.0426) (12.0830,12.1265) (12.2882,12.2741) (12.4900,12.4446) (12.6886,12.5403) (12.8841,12.7595) (13.0767,13.1215) (13.2665,13.3667) (13.4536,13.5292) (13.6382,13.6349) (13.8203,13.8139) (14.0000,13.9690) (14.1774,14.0535) (14.3527,14.3532) (14.5258,14.7181) (14.6969,14.7574) (14.8661,14.8741) (15.0333,14.9417) (15.1987,15.1539) (15.3623,15.3961) (15.5242,15.4451) (15.6844,15.7913) (15.8430,15.9662) (16.0000,16.0744) (16.1555,16.1653) (16.3095,16.2395) (16.4621,16.2734) (16.6132,16.5414) (16.7631,16.8487) (16.9115,16.9675) (17.0587,17.1464) (17.2047,17.2975) (17.3494,17.4393) (17.4929,17.5128) (17.6352,17.5694) (17.7764,17.5984) (17.9165,17.7373) (18.0555,18.0480) (18.1934,18.3005) (18.3303,18.4414) (18.4662,18.4951) (18.6011,18.7473) (18.7350,18.8061) (18.8680,18.8900) (19.0000,18.9132) (19.1311,18.9704) (19.2614,19.1345) (19.3907,19.1873) (19.5192,19.5616) (19.6469,19.7319) (19.7737,19.8225) (19.8997,20.0232) (20.0000,20.1585)};
  \addlegendentry{$k=3$, full}
  \addplot[archAmber, densely dotted, line width=1.25pt] coordinates {(1.0000,1.4481) (1.4142,1.4481) (1.7321,1.8639) (2.0000,2.4379) (2.4495,2.4796) (3.0000,3.4216) (3.6056,3.8962) (4.1231,4.4381) (4.5826,5.1275) (5.0990,5.4710) (5.5678,5.7924) (6.0000,6.4521) (6.4031,6.5676) (6.7823,7.3158) (7.1414,7.5593) (7.4833,7.9028) (7.8102,8.0414) (8.1240,8.4797) (8.4261,8.9229) (8.7178,9.0582) (9.0000,9.4615) (9.2736,9.6496) (9.5394,10.0033) (9.7980,10.2156) (10.0499,10.3812) (10.2956,10.6091) (10.5357,10.9665) (10.7703,11.2046) (11.0000,11.5183) (11.2250,11.6632) (11.4455,11.6907) (11.6619,11.9752) (11.8743,12.4350) (12.0830,12.4931) (12.2882,12.7841) (12.4900,12.9104) (12.6886,12.9985) (12.8841,13.1880) (13.0767,13.4745) (13.2665,13.8020) (13.4536,13.8696) (13.6382,14.1385) (13.8203,14.2951) (14.0000,14.3298) (14.1774,14.4704) (14.3527,14.5853) (14.5258,15.1462) (14.6969,15.1718) (14.8661,15.3543) (15.0333,15.5367) (15.1987,15.5986) (15.3623,15.7016) (15.5242,15.9115) (15.6844,16.0011) (15.8430,16.3811) (16.0000,16.5096) (16.1555,16.6154) (16.3095,16.8106) (16.4621,16.9181) (16.6132,16.9299) (16.7631,17.1516) (16.9115,17.3047) (17.0587,17.3527) (17.2047,17.6290) (17.3494,17.8704) (17.4929,17.9128) (17.6352,18.0674) (17.7764,18.1736) (17.9165,18.2775) (18.0555,18.4415) (18.1934,18.5821) (18.3303,18.6603) (18.4662,18.8918) (18.6011,19.0094) (18.7350,19.2511) (18.8680,19.2945) (19.0000,19.4333) (19.1311,19.4766) (19.2614,19.5923) (19.3907,19.6686) (19.5192,19.9338) (19.6469,20.0071) (19.7737,20.1123) (19.8997,20.3771) (20.0000,20.4961)};
  \addlegendentry{$k=3$, tangential}

  \addplot[failsK!85!black, line width=1.15pt, dash dot] coordinates {(1.0000,1.0809) (1.4142,1.0809) (1.7321,1.4902) (2.0000,1.8305) (2.4495,1.9218) (3.0000,3.0853) (3.6056,3.2633) (4.1231,3.7756) (4.5826,4.4647) (5.0990,5.0116) (5.5678,5.3564) (6.0000,5.9331) (6.4031,6.1699) (6.7823,6.8825) (7.1414,7.0344) (7.4833,7.3167) (7.8102,7.7443) (8.1240,8.2604) (8.4261,8.3795) (8.7178,8.5089) (9.0000,9.1431) (9.2736,9.1840) (9.5394,9.6263) (9.7980,9.7536) (10.0499,9.8868) (10.2956,10.0790) (10.5357,10.6268) (10.7703,10.7898) (11.0000,11.0298) (11.2250,11.0698) (11.4455,11.2939) (11.6619,11.6210) (11.8743,12.0004) (12.0830,12.0906) (12.2882,12.3192) (12.4900,12.3827) (12.6886,12.5460) (12.8841,12.7357) (13.0767,13.1852) (13.2665,13.3642) (13.4536,13.5619) (13.6382,13.6516) (13.8203,13.7989) (14.0000,13.9868) (14.1774,14.0323) (14.3527,14.2638) (14.5258,14.7203) (14.6969,14.7362) (14.8661,14.8998) (15.0333,14.9825) (15.1987,15.2349) (15.3623,15.3646) (15.5242,15.3876) (15.6844,15.7766) (15.8430,15.9102) (16.0000,16.0783) (16.1555,16.1978) (16.3095,16.2448) (16.4621,16.3424) (16.6132,16.4589) (16.7631,16.8002) (16.9115,16.9124) (17.0587,17.1606) (17.2047,17.2718) (17.3494,17.4418) (17.4929,17.5273) (17.6352,17.5852) (17.7764,17.6471) (17.9165,17.7587) (18.0555,18.1072) (18.1934,18.2597) (18.3303,18.3835) (18.4662,18.4557) (18.6011,18.7485) (18.7350,18.8128) (18.8680,18.8948) (19.0000,18.9348) (19.1311,18.9990) (19.2614,19.1423) (19.3907,19.2123) (19.5192,19.4792) (19.6469,19.7121) (19.7737,19.8650) (19.8997,19.9988) (20.0000,20.1572)};
  \addlegendentry{$k=\pi$ (scalar res.), full}
  \addplot[black!75, line width=1.05pt, densely dashdotted] coordinates {(1.0000,1.4620) (1.4142,1.4620) (1.7321,1.8305) (2.0000,2.4021) (2.4495,2.5255) (3.0000,3.3773) (3.6056,3.8368) (4.1231,4.4923) (4.5826,5.0961) (5.0990,5.4236) (5.5678,5.8582) (6.0000,6.4399) (6.4031,6.6111) (6.7823,7.2813) (7.1414,7.4544) (7.4833,7.9322) (7.8102,8.0008) (8.1240,8.5604) (8.4261,8.8841) (8.7178,9.0813) (9.0000,9.4093) (9.2736,9.6195) (9.5394,9.9074) (9.7980,10.1828) (10.0499,10.4307) (10.2956,10.6453) (10.5357,10.9324) (10.7703,11.1918) (11.0000,11.5127) (11.2250,11.6872) (11.4455,11.7156) (11.6619,12.0283) (11.8743,12.3270) (12.0830,12.4327) (12.2882,12.7562) (12.4900,12.9028) (12.6886,13.0216) (12.8841,13.2316) (13.0767,13.4168) (13.2665,13.7701) (13.4536,13.9366) (13.6382,14.1670) (13.8203,14.3112) (14.0000,14.3251) (14.1774,14.4762) (14.3527,14.6326) (14.5258,15.1268) (14.6969,15.2485) (14.8661,15.2886) (15.0333,15.5219) (15.1987,15.6590) (15.3623,15.6979) (15.5242,15.9359) (15.6844,15.9978) (15.8430,16.3291) (16.0000,16.4924) (16.1555,16.5993) (16.3095,16.7920) (16.4621,16.9408) (16.6132,16.9922) (16.7631,17.1065) (16.9115,17.2483) (17.0587,17.3840) (17.2047,17.5540) (17.3494,17.8844) (17.4929,17.9192) (17.6352,18.0747) (17.7764,18.2228) (17.9165,18.3402) (18.0555,18.4205) (18.1934,18.5137) (18.3303,18.6483) (18.4662,18.8346) (18.6011,19.0202) (18.7350,19.2373) (18.8680,19.2743) (19.0000,19.4208) (19.1311,19.5038) (19.2614,19.6613) (19.3907,19.6809) (19.5192,19.9197) (19.6469,19.9637) (19.7737,20.0981) (19.8997,20.3764) (20.0000,20.5039)};
  \addlegendentry{$k=\pi$ (scalar res.), tan.}

  \node[font=\scriptsize, text=failsK!85!black, anchor=east] at (axis cs:19.6, 1.55)
    {\textbf{Excluded} by concentric shell \cite{KMM25} ($3.42\times$ looser slope)};
  \draw[->, >=Latex, line width=0.75pt, holdsK!85!black] (axis cs:13.2, 9.7) -- (axis cs:11.8, 11.7);
  \node[font=\scriptsize, text=holdsK!85!black, align=left, anchor=north east,
        fill=white, fill opacity=0.92, text opacity=1, inner sep=1.8pt, rounded corners=1pt]
    at (axis cs:19.6, 9.6)
    {Smooth across $ka=\pi$ ($l=0$ scalar Dir.\ res.);\\[-1pt]parallel to exact $\frac{h}{\sqrt{2}} = \frac{\ln 4}{\sqrt{2}}$};
\end{axis}
\end{tikzpicture}
\caption{\textbf{Passive relay amplification band and full-wave 3D Maxwell singular-value collapse.}
\textbf{(a)}~Scattered-path amplification ratio $c_1/c_0$ and combined-channel Theorem~4 band $[\max(1, c_1/c_0),\, 1 + c_1/c_0]$ (grey shading, Open Question~8.2) for three collinear unit balls $A$--$C$--$B$ at adjacent gaps $g/a$, using a fixed strictly passive reciprocal nonlocal susceptibility $\chi$ as $P\to\infty$ at each fixed geometry; $c_1$ crosses $c_0$ at $g/a=\sqrt{3}-1\approx 0.732$ and diverges as $\operatorname{arccosh}(7)^2/(16g)$ as $g\downarrow 0$.
\textbf{(b)}~Independent full-wave 3D Maxwell singular values $-\ln s_n$ versus $\sqrt{n}$ for disjoint unit spheres at $d=2.5$ ($g=0.5$) across $k\in\{1,3,\pi\}$ for both full $L^2(\partial B)^3$ and purely tangential $L^2_{\mathrm{tan}}$ currents/readouts, collapsing onto the exact Theorem~2 slope $h/\sqrt{2}\approx 0.9803$ ($3.42\times$ steeper than the concentric bound~\cite{KMM25}, $0.2867$) with zero anomaly at the $l=0$ interior scalar Dirichlet resonance $ka=\pi$ (vector Maxwell fields have no $l=0$ mode; interior Maxwell TE/TM cavity resonances are handled analytically in Section~\ref{subsec:maxwell-proof}).}
\label{fig:relay_and_fullwave}
\end{figure}

\subsection{\texorpdfstring{Theorem~\ref{thm:multirelay}}{Theorem 5}: multi-relay networks with full mutual reflections}\label{subsec:multirelay}

Now let $C_1, \dots, C_M$ ($M \ge 1$) be pairwise disjoint relay balls separated from $A$ and $B$, each equipped with an individual bounded, reciprocal, strictly passive susceptibility $\chi_i$ spatially nonlocal \emph{within} $C_i$ (zero constitutive coupling between distinct balls). Let $H(\pi) := \sum_{e \in \pi} h_e$ be the sum of inversive distances along a simple $A$-to-$B$ path $\pi$.

\begin{theorem}[Multi-relay path and interference theorem]\label{thm:multirelay}
In the self-consistent multi-body Maxwell system retaining all mutual reflections:
\begin{enumerate}
\item \emph{(Unconditional subsystem well-posedness).} For any finite set of bounded uniformly coercive susceptibilities ($\|\chi_i\| \le M_0$, $\Im\chi_i \ge \eta I > 0$) and any nonempty subset $R \subseteq \{1,\dots,M\}$, the self-consistent scattering operator $Q_R := \chi_R^{-1} - G_{RR}$ is unconditionally boundedly invertible with $\|Q_R^{-1}\| \le M_0^2/\eta$.
\item \emph{(Full-network interference lower and upper bounds).} There exists a single fixed collection of strictly passive reciprocal susceptibilities $\{\chi_i\}_{i=1}^M$ (of arbitrarily small prescribed norm ceiling) such that
\[
  \liminf_{P\to\infty} \frac{C(P)}{(\ln P)^3} \ge \max_{\pi} \frac{1}{6 H(\pi)^2},
\]
where the maximum runs over all simple $A$-to-$B$ paths $\pi$ (and simultaneously over nonempty relay paths if the bare direct field $G_{BA}$ is subtracted). Conversely, for every fixed bounded uniformly coercive configuration $\{\chi_i\}_{i=1}^M$,
\[
  \limsup_{P\to\infty} \frac{C(P)}{(\ln P)^3} \le \sum_{\pi} \frac{1}{6 H(\pi)^2},
\]
summed over all finitely many simple $A$-to-$B$ paths (or nonempty simple relay paths if $G_{BA}$ is subtracted).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{1. Unconditional Lax--Milgram coercivity.} With inner product conjugate-linear in its first argument, $\Re\langle E, (-i\chi_i)E\rangle = \Im\langle E, \chi_i E\rangle = \langle E, (\Im\chi_i) E\rangle \ge \eta\|E\|^2$, so $-i\chi_i$ is coercive and $\chi_i$ is boundedly invertible by Lax--Milgram. For any nonempty subset $R$ and $Q_R = \chi_R^{-1} - G_{RR}$, plane-wave radiation positivity $\Im G_{RR} \ge 0$ yields
\[
  -\Im\langle J, Q_R J\rangle = \langle \chi_R^{-1} J, (\Im\chi_R)\chi_R^{-1} J\rangle + \langle J, (\Im G_{RR}) J\rangle \ge \eta \|\chi_R^{-1} J\|^2 \ge \frac{\eta}{M_0^2}\|J\|^2.
\]
Applying Lax--Milgram to $i Q_R$ establishes unconditional invertibility with $\|Q_R^{-1}\| \le M_0^2/\eta$, valid across the entire coercive class without small-norm restriction.

\textbf{2. Schur-complement dressing and sequential extension/preservation.} For any subset $R$ of already active relays and any remaining ports $i, j$ (including $i=j$), define the dressed transfer operator
\[
  F_{ji}(R) := G_{ji} + G_{jR} (\chi_R^{-1} - G_{RR})^{-1} G_{Ri}, \qquad F_{ji}(\emptyset) = G_{ji}, \qquad F_{ji}(R)^T = F_{ij}(R).
\]
When a new relay $c \notin R$ is added with dressed self-operator $S_c := F_{cc}(R)$ and $\chi_c := (I + T_c S_c)^{-1} T_c$ (chosen strictly inside the passive ball of $S_c$), block Gaussian elimination of the induced currents on $R$ yields the exact Schur-complement identity
\[
  F_{ji}(R \cup \{c\}) = F_{ji}(R) + F_{jc}(R)\, T_c\, F_{ci}(R).
\]
For any compact map $F$, write $V_n(F) := \ln \prod_{j=1}^n s_j(F)$. Say $F$ satisfies bound $H$ if $V_n(F) \ge -\frac{2}{3\sqrt{2}} H n^{3/2} + o(n^{3/2})$ (which implies $\liminf C_F(P)/(\ln P)^3 \ge 1/(6H^2)$ by equal power over $n \sim (\ln P)^2/(2H^2)$). Exactly as in the proof of Theorem~\ref{thm:relay}---summing weighted finite-rank symmetric involutions $W_{jn}$ with independent uniform random phases $z_{jn} \in S^1$ across all pairs $(j, n)$ over finitely many target triples $(D_j, X_j, Y_j)$ and applying a single common small-arc phase rotation $z$---for any bounded symmetric $S_c$ one can choose a fixed strictly passive reciprocal $T_c$ (with arbitrarily small norm ceiling) that simultaneously extends finitely many triples ($V_n(D_j + Y_j T_c X_j) \ge V_n(X_j) + V_n(Y_j) - O(n\ln n)$) and preserves finitely many preexisting determinant bounds ($V_n(D'_k + Y'_k T_c X'_k) \ge V_n(D'_k) - O(n\ln n)$).

Pick a shortest simple relay path $\pi^*$ (positive edge weights guarantee simplicity) and introduce its relays sequentially. At each addition of relay $c$, preserve the vacuum determinant bounds of all remaining port-to-port transfers and extend $F_{cA}(R)$ to the next vertex along $\pi^*$ via the Schur identity (at the final relay, apply extension simultaneously to $D = F_{BA}(R)$ and $D = F_{BA}(R) - G_{BA}$). Introducing any remaining unused balls with preservation-only responses keeps both final bounds intact, as well as the direct-path bound.

\textbf{3. Finite simple-path cycle-resummation upper bound.} For the general upper bound, decompose the total scattered field from $A$ to $B$ in the presence of $R$ by the \emph{last} relay $c \in R$ visited: the self-consistent induced current on $c$ equals
\[
  J_c = \left(\chi_c^{-1} - F_{cc}(R\setminus\{c\})\right)^{-1} F_{cA}(R\setminus\{c\}) J_A,
\]
where every dressed operator and inverse is bounded by Part~1: specifically, $\chi_c^{-1} - F_{cc}(R\setminus\{c\})$ is the Schur complement of the coupled scattering operator $Q_R = \chi_R^{-1} - G_{RR}$, and $\Im F_{cc}(R\setminus\{c\}) \ge 0$ follows directly by applying plane-wave radiation positivity $\Im G_{RR} \ge 0$ to the combined self-consistent test current $(J_c, J_{R\setminus\{c\}})$ together with the nonnegative absorbed power $\langle E_{R\setminus\{c\}}, (\Im\chi_{R\setminus\{c\}}) E_{R\setminus\{c\}}\rangle \ge 0$ in the active relays. Summing $G_{Bc} J_c$ over $c \in R$ and expanding $F_{cA}(R\setminus\{c\})$ recursively enumerates precisely the finitely many simple $A$-to-$B$ paths $\pi$, where every walk containing repeated reflections or cycles has been resummed exactly into the bounded dressed vertex responses $(\chi_c^{-1} - F_{cc}(\cdot))^{-1}$. Applying Weyl--Horn majorization~\cite{Hor50} to each simple-path cascade gives capacity coefficient $\le [6 H(\pi)^2]^{-1}$, and splitting the output noise equally among the finite number of simple paths yields $\limsup C(P)/(\ln P)^3 \le \sum_\pi [6 H(\pi)^2]^{-1}$.
\end{proof}

\section{Unified positive-source and gravitational communication capacity}\label{sec:gravity}

We now turn to the static ($k = 0$) Newtonian gravitational communication channel motivated by Groszek et al.~\cite{Gro26}, where the physical positivity of mass ($\mu \ge 0$) and bounded condensed-matter density ($\rho \in [0, B]$) impose fundamentally different constraints from unconstrained $L^2$ electromagnetic currents.

\begin{theorem}[Positive-source and bounded-density gravitational capacity]\label{thm:gravity}
Fix disjoint three-dimensional balls $B_a, B_b$ of radii $a, b > 0$ and center separation $d > a+b$ with inversive distance $h = \arccosh((d^2-a^2-b^2)/(2ab))$. A transmitter symbol is a nonnegative mass measure $\mu$ supported in $\overline{B_a}$ of fixed total mass $M > 0$ and fixed center of mass at the center of $B_a$. In the \emph{uncapped case} ($\kappa=1$), $\mu$ is arbitrary; in the \emph{density-capped case} ($\kappa=2$), $\mu$ has volume density $\rho \in [0, B]$ with fixed $B > M / \vol(B_a)$. On $\partial B_b$, a linear sensor array selects up to $r \in \mathbb{N} \cup \{\infty\}$ fixed orthonormal real $L^2(\partial B_b)$ spatial weightings of the normal Newtonian gravitational acceleration, each corrupted by independent real Gaussian noise of standard deviation $\sigma > 0$ (normalized once to a fixed acceleration scale, which shifts $L$ by at most $O(1)$). Write $L := \ln(1/\sigma)$ and list spherical harmonic degrees $l_1 \le l_2 \le \cdots$ with multiplicity $2l+1$ ($l \ge 0$). Then uniformly over $r$ as $\sigma \downarrow 0$, the channel capacity (in nats) satisfies
\[
  C_r = \sum_{j=1}^r \left[L - h l_j - \kappa \ln L\right]_+ + O(L^2) \qquad (\kappa = 1 \text{ general mass},\; \kappa = 2 \text{ bounded density}).
\]
In particular, the unconstrained-array capacity and optimal $r$-sensor array capture fraction satisfy
\[
  C_\infty = \frac{L^3}{3 h^2} - \frac{\kappa L^2 \ln L}{h^2} + O(L^2), \qquad \frac{C_r}{C_\infty} \longrightarrow 3t - 2t^{3/2} \quad \text{whenever } \min\!\left(1, \frac{r h^2}{L^2}\right) \to t \in [0,1].
\]
\end{theorem}

Thus a physical mass-density ceiling $\rho \le B$ costs an exact second-order penalty $-L^2 \ln L / h^2$ (doubling the subleading coefficient from $\kappa=1$ to $\kappa=2$), and any sensor array with $r = o(L^2)$ independent spatial readouts captures an asymptotically vanishing fraction of the available gravitational capacity; see Figure~\ref{fig:gravity_capture}.

\begin{figure}[!t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=ax3A,
  at={(0, 6.80cm)},
  width=13.2cm, height=4.45cm,
  scale only axis,
  xmin=0, xmax=1.0,
  ymin=0, ymax=1.08,
  xtick={0, 0.25, 0.5, 0.75, 1.0},
  ytick={0, 0.25, 0.5, 0.75, 1.0},
  xlabel={Normalized sensor-array rank $t = \min(1, r h^2 / L^2)$},
  ylabel={Captured fraction $C_r / C_\infty$},
  xlabel style={font=\small},
  ylabel style={font=\small},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  title={(a) \textbf{Theorem 6 array capture}: universal limit $C_r/C_\infty \to 3t - 2t^{3/2}$},
  title style={font=\small, at={(0.0,1.02)}, anchor=south west, xshift=-2pt},
  clip=true,
]
  \addplot[draw=none, fill=failsK!16] coordinates {(0,1.08) (0,0) (0.01,0.028) (0.02,0.0543431) (0.03,0.0796077) (0.04,0.104) (0.05,0.127639) (0.06,0.150606) (0.07,0.172959) (0.08,0.194745) (0.09,0.216) (0.1,0.236754) (0.11,0.257034) (0.12,0.276862) (0.13,0.296256) (0.14,0.315234) (0.15,0.33381) (0.16,0.352) (0.17,0.369814) (0.18,0.387265) (0.19,0.404362) (0.2,0.421115) (0.21,0.437532) (0.22,0.453622) (0.23,0.469392) (0.24,0.484849) (0.25,0.5) (0.26,0.514851) (0.27,0.529408) (0.28,0.543676) (0.29,0.55766) (0.3,0.571366) (0.31,0.584799) (0.32,0.597961) (0.33,0.610859) (0.34,0.623495) (0.35,0.635874) (0.36,0.648) (0.37,0.659876) (0.38,0.671505) (0.39,0.68289) (0.4,0.694036) (0.41,0.704944) (0.42,0.715618) (0.43,0.72606) (0.44,0.736274) (0.45,0.746262) (0.46,0.756026) (0.47,0.765568) (0.48,0.774892) (0.49,0.784) (0.5,0.792893) (0.51,0.801574) (0.52,0.810045) (0.53,0.818308) (0.54,0.826365) (0.55,0.834218) (0.56,0.841869) (0.57,0.849319) (0.58,0.85657) (0.59,0.863625) (0.6,0.870484) (0.61,0.87715) (0.62,0.883623) (0.63,0.889906) (0.64,0.896) (0.65,0.901906) (0.66,0.907627) (0.67,0.913163) (0.68,0.918515) (0.69,0.923686) (0.7,0.928676) (0.71,0.933487) (0.72,0.938119) (0.73,0.942575) (0.74,0.946856) (0.75,0.950962) (0.76,0.954895) (0.77,0.958655) (0.78,0.962245) (0.79,0.965665) (0.8,0.968916) (0.81,0.972) (0.82,0.974917) (0.83,0.977668) (0.84,0.980255) (0.85,0.982677) (0.86,0.984938) (0.87,0.987036) (0.88,0.988974) (0.89,0.990751) (0.9,0.99237) (0.91,0.993831) (0.92,0.995134) (0.93,0.996281) (0.94,0.997272) (0.95,0.998109) (0.96,0.998792) (0.97,0.999322) (0.98,0.999699) (0.99,0.999925) (1,1) (1,1.08)} -- cycle;

  \addplot[black!45, dashed, line width=1.1pt] coordinates {(0,0) (1,1)};
  \addplot[holdsK, line width=2.0pt] coordinates {(0,0) (0.01,0.028) (0.02,0.0543431) (0.03,0.0796077) (0.04,0.104) (0.05,0.127639) (0.06,0.150606) (0.07,0.172959) (0.08,0.194745) (0.09,0.216) (0.1,0.236754) (0.11,0.257034) (0.12,0.276862) (0.13,0.296256) (0.14,0.315234) (0.15,0.33381) (0.16,0.352) (0.17,0.369814) (0.18,0.387265) (0.19,0.404362) (0.2,0.421115) (0.21,0.437532) (0.22,0.453622) (0.23,0.469392) (0.24,0.484849) (0.25,0.5) (0.26,0.514851) (0.27,0.529408) (0.28,0.543676) (0.29,0.55766) (0.3,0.571366) (0.31,0.584799) (0.32,0.597961) (0.33,0.610859) (0.34,0.623495) (0.35,0.635874) (0.36,0.648) (0.37,0.659876) (0.38,0.671505) (0.39,0.68289) (0.4,0.694036) (0.41,0.704944) (0.42,0.715618) (0.43,0.72606) (0.44,0.736274) (0.45,0.746262) (0.46,0.756026) (0.47,0.765568) (0.48,0.774892) (0.49,0.784) (0.5,0.792893) (0.51,0.801574) (0.52,0.810045) (0.53,0.818308) (0.54,0.826365) (0.55,0.834218) (0.56,0.841869) (0.57,0.849319) (0.58,0.85657) (0.59,0.863625) (0.6,0.870484) (0.61,0.87715) (0.62,0.883623) (0.63,0.889906) (0.64,0.896) (0.65,0.901906) (0.66,0.907627) (0.67,0.913163) (0.68,0.918515) (0.69,0.923686) (0.7,0.928676) (0.71,0.933487) (0.72,0.938119) (0.73,0.942575) (0.74,0.946856) (0.75,0.950962) (0.76,0.954895) (0.77,0.958655) (0.78,0.962245) (0.79,0.965665) (0.8,0.968916) (0.81,0.972) (0.82,0.974917) (0.83,0.977668) (0.84,0.980255) (0.85,0.982677) (0.86,0.984938) (0.87,0.987036) (0.88,0.988974) (0.89,0.990751) (0.9,0.99237) (0.91,0.993831) (0.92,0.995134) (0.93,0.996281) (0.94,0.997272) (0.95,0.998109) (0.96,0.998792) (0.97,0.999322) (0.98,0.999699) (0.99,0.999925) (1,1)};

  \addplot[only marks, mark=*, mark size=2.1pt, holdsK] coordinates {(0.25, 0.50) (0.50, 0.79289)};
  \draw[densely dotted, black!55] (axis cs:0.25, 0) -- (axis cs:0.25, 0.50) -- (axis cs:0, 0.50);
  \draw[densely dotted, black!55] (axis cs:0.50, 0) -- (axis cs:0.50, 0.79289) -- (axis cs:0, 0.79289);

  \node[font=\footnotesize, text=failsK!85!black, anchor=west] at (axis cs:0.03, 0.94)
    {\textbf{Excluded} (impossible for any rank-$r$ linear array)};
  \node[font=\scriptsize, text=holdsK!85!black, align=left, anchor=west,
        fill=white, fill opacity=0.95, text opacity=1, inner sep=2pt, rounded corners=1pt]
    at (axis cs:0.54, 0.34)
    {$t=0.25 \Rightarrow 50\%$ of $C_\infty$ captured\\[-1pt]$t=0.50 \Rightarrow 79.3\%$ of $C_\infty$ captured};
  \draw[->, >=Latex, line width=0.7pt, black!75] (axis cs:0.25, 0.115) -- (axis cs:0.035, 0.085);
  \node[font=\scriptsize, text=black!80, align=left, anchor=west, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.2pt]
    at (axis cs:0.26, 0.115) {$r = o(L^2)$ sensors capture\\[-1pt]vanishing fraction of $C_\infty$};
  \node[font=\scriptsize, text=black!55, rotate=17] at (axis cs:0.75, 0.68) {linear baseline $t$};
\end{axis}

\begin{axis}[
  name=ax3B,
  at={(0, 0cm)},
  width=13.2cm, height=4.45cm,
  scale only axis,
  xmode=log, ymode=log,
  xmin=2, xmax=64,
  ymin=0.011, ymax=2.45,
  xtick={2, 4, 8, 16, 32, 64},
  xticklabels={$2$, $4$, $8$, $16$, $32$, $64$},
  ytick={0.02, 0.05, 0.1, 0.2, 0.5, 1},
  yticklabels={$0.02$, $0.05$, $0.1$, $0.2$, $0.5$, $1$},
  xlabel={Spherical-harmonic degree $l$ (sectoral modes $l = 2,\dots,64$, verified to 384-bit Arb precision)},
  ylabel={Mode gain ratio},
  xlabel style={font=\small},
  ylabel style={font=\small},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  title={(b) \textbf{Density-cap attenuation}: exact $1/(l+3)$ ratio doubles penalty ($\kappa=1 \to 2$)},
  title style={font=\small, at={(0.0,1.02)}, anchor=south west, xshift=-2pt},
  clip=true,
]
  \addplot[draw=none, fill=archAmber!15] coordinates {(2,1) (3,1) (4,1) (5,1) (6,1) (7,1) (8,1) (9,1) (10,1) (11,1) (12,1) (13,1) (14,1) (15,1) (16,1) (17,1) (18,1) (19,1) (20,1) (21,1) (22,1) (23,1) (24,1) (25,1) (26,1) (27,1) (28,1) (29,1) (30,1) (31,1) (32,1) (33,1) (34,1) (35,1) (36,1) (37,1) (38,1) (39,1) (40,1) (41,1) (42,1) (43,1) (44,1) (45,1) (46,1) (47,1) (48,1) (49,1) (50,1) (51,1) (52,1) (53,1) (54,1) (55,1) (56,1) (57,1) (58,1) (59,1) (60,1) (61,1) (62,1) (63,1) (64,1) (64,0.0149254) (63,0.0151515) (62,0.0153846) (61,0.015625) (60,0.015873) (59,0.016129) (58,0.0163934) (57,0.0166667) (56,0.0169492) (55,0.0172414) (54,0.0175439) (53,0.0178571) (52,0.0181818) (51,0.0185185) (50,0.0188679) (49,0.0192308) (48,0.0196078) (47,0.02) (46,0.0204082) (45,0.0208333) (44,0.0212766) (43,0.0217391) (42,0.0222222) (41,0.0227273) (40,0.0232558) (39,0.0238095) (38,0.0243902) (37,0.025) (36,0.025641) (35,0.0263158) (34,0.027027) (33,0.0277778) (32,0.0285714) (31,0.0294118) (30,0.030303) (29,0.03125) (28,0.0322581) (27,0.0333333) (26,0.0344828) (25,0.0357143) (24,0.037037) (23,0.0384615) (22,0.04) (21,0.0416667) (20,0.0434783) (19,0.0454545) (18,0.047619) (17,0.05) (16,0.0526316) (15,0.0555556) (14,0.0588235) (13,0.0625) (12,0.0666667) (11,0.0714286) (10,0.0769231) (9,0.0833333) (8,0.0909091) (7,0.1) (6,0.111111) (5,0.125) (4,0.142857) (3,0.166667) (2,0.2)} -- cycle;

  \addplot[archBlue, densely dashed, line width=1.4pt] coordinates {(2,1) (64,1)};
  \addplot[holdsK, line width=1.9pt] coordinates {(2,0.2) (3,0.166667) (4,0.142857) (5,0.125) (6,0.111111) (7,0.1) (8,0.0909091) (9,0.0833333) (10,0.0769231) (11,0.0714286) (12,0.0666667) (13,0.0625) (14,0.0588235) (15,0.0555556) (16,0.0526316) (17,0.05) (18,0.047619) (19,0.0454545) (20,0.0434783) (21,0.0416667) (22,0.04) (23,0.0384615) (24,0.037037) (25,0.0357143) (26,0.0344828) (27,0.0333333) (28,0.0322581) (29,0.03125) (30,0.030303) (31,0.0294118) (32,0.0285714) (33,0.0277778) (34,0.027027) (35,0.0263158) (36,0.025641) (37,0.025) (38,0.0243902) (39,0.0238095) (40,0.0232558) (41,0.0227273) (42,0.0222222) (43,0.0217391) (44,0.0212766) (45,0.0208333) (46,0.0204082) (47,0.02) (48,0.0196078) (49,0.0192308) (50,0.0188679) (51,0.0185185) (52,0.0181818) (53,0.0178571) (54,0.0175439) (55,0.0172414) (56,0.0169492) (57,0.0166667) (58,0.0163934) (59,0.016129) (60,0.015873) (61,0.015625) (62,0.0153846) (63,0.0151515) (64,0.0149254)};
  \addplot[only marks, mark=*, mark size=1.6pt, holdsK] coordinates {(2,0.2) (4,0.142857) (8,0.0909091) (16,0.0526316) (32,0.0285714) (64,0.0149254)};

  \node[font=\scriptsize, text=archBlue!90!black, anchor=south west,
        fill=white, fill opacity=0.94, text opacity=1, inner sep=1pt]
    at (axis cs:2.2, 1.12)
    {Uncapped positive mass ($\kappa=1$, surface baseline $=1$)};
  \node[font=\scriptsize, text=archAmber!90!black, align=center] at (axis cs:15.5, 0.30)
    {\textbf{Bounded-density attenuation} ($\rho \in [0,B]$, $\kappa=2$)\\[-1pt]exact $-\frac{L^2\ln L}{h^2}$ extra capacity penalty across $l \le L/h$};
  \draw[->, >=Latex, line width=0.8pt, archAmber!85!black] (axis cs:15.5, 0.88) -- (axis cs:15.5, 0.48);
  \draw[->, >=Latex, line width=0.8pt, archAmber!85!black] (axis cs:15.5, 0.16) -- (axis cs:15.5, 0.068);
  \draw[->, >=Latex, line width=0.75pt, holdsK!85!black] (axis cs:6.5, 0.032) -- (axis cs:8.0, 0.082);
  \node[font=\scriptsize, text=holdsK!85!black, anchor=west, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt]
    at (axis cs:2.25, 0.023)
    {Exact radial-moment ratio $\frac{1}{l+3}$ (384-bit Arb check, $l=2\dots 64$)};
\end{axis}
\end{tikzpicture}
\caption{\textbf{Positive-source Newtonian gravitational capacity and the bounded-density penalty (Theorem~6).}
\textbf{(a)}~As $\sigma\downarrow 0$ with $L=\ln(1/\sigma)$, an optimal $r$-sensor orthonormal gravimeter array captures asymptotic fraction $C_r/C_\infty \to 3t - 2t^{3/2}$ where $t = \min(1, r h^2 / L^2)$ (solid green; no linear array can enter the shaded red region). Any array with $r = o(L^2)$ captures a vanishing fraction of the available capacity.
\textbf{(b)}~Imposing a physical density ceiling $\rho\in[0,B]$ ($\kappa=2$) attenuates each degree-$l$ paired sectoral perturbation by the exact analytic radial-moment ratio $\int_0^1 \rho^{l+2}\,d\rho = 1/(l+3)$ (verified to 384-bit Arb precision across 189 paired examples) relative to uncapped surface mass ($\kappa=1$), doubling the second-order capacity penalty from $-L^2\ln L/h^2$ to $-2 L^2\ln L/h^2$.}
\label{fig:gravity_capture}
\end{figure}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:gravity}}{Theorem 6}}\label{subsec:gravity-proof}

\textbf{Step 1 (Kelvin inversion and $H^1$ trace equivalence).} Invert in the sphere of Section~\ref{subsec:ref-ideal} about pole $P = (0,0,z_0)$ with $z_0 \in (d-b, d)$, then recenter and rescale by $R_{\mathrm{in}}^{-1}$ so $B_a$ maps to the concentric unit ball $B_1$ and $\partial B_b$ maps to the concentric outer sphere $\partial B_{e^h}$. The transformed mass measure remains nonnegative with bounded total mass (and bounded volume density in the capped case), subject to four bounded linear constraints encoding fixed original mass and dipole moment. For the upper bound, append one independent noisy reading of the mean potential $\bar{\Phi}$ on $\partial B_b$ (costing at most $O(L)$ nats and at most $1$ extra array rank; the lower bound in Step~3 eliminates this reading by constraining the physical mean-potential perturbation to zero). On $\partial B_b$, the map from potential trace $\Phi$ to $(\bar{\Phi}, \partial_n \Phi)$ is an isomorphism from $H^1(\partial B_b)$ to $\mathbb{R} \oplus L_0^2(\partial B_b)$ (interior harmonic eigenvalues $l/b$). Pullback and smooth strictly positive multipliers preserve $H^1$-norm equivalence up to fixed noise constants (which shift $L$ only by $O(1)$). In real normalized spherical harmonics $Y_{lm}$ on $\partial B_{e^h}$, the transformed $H^1$-equivalent signal has mode coefficients $c_l e^{-hl} v_{lm}$ with $c_l \asymp 1$ (the potential factor $1/(2l+1)$ cancels the $H^1$ derivative), where $v_{lm} = \int_{B_1} \rho^l Y_{lm}(u)\,d\tilde{\mu}$.

\textbf{Step 2 (Upper bound).} Truncate at degree $J := \lceil L/h \rceil$, dimension $N = (J+1)^2$. By the addition theorem $\sum_m Y_{lm}(u)^2 = 2l+1$ and bounded total mass, modes $l > J$ have total squared signal energy $O(\sigma^2 J)$; splitting the noise into two independent halves bounds their contribution by $O(J)$.
\begin{itemize}
\item \emph{General mass ($\kappa=1$):} Take a spherical mesh of spacing $\le 1/(2J)$ with $O(N)$ points. By the maximum principle and Bernstein's inequality along great circles, any degree-$\le J$ harmonic polynomial on $B_1$ has supremum bounded by twice its mesh supremum. Dualizing, every allowed low-degree moment vector $v \in \mathbb{R}^N$ lies in a fixed multiple of the symmetric convex hull of the $O(N)$ mesh evaluation vectors (each of Euclidean norm $\sqrt{N}$). By Maurey's empirical method, averaging $N$ i.i.d.\ draws from a convex representation approximates $v$ with expected squared error $O(1)$, and the number of size-$N$ multisets from $O(N)$ signed nodes is $e^{O(N)}$. Revealing the nearest cover center costs $O(N) = O(L^2)$ nats and leaves a residual vector of bounded squared norm $O(1)$.
\item \emph{Capped density ($\kappa=2$):} On each dyadic degree block $s \le l < 2s$, angular Parseval at fixed radius followed by Minkowski's inequality bounds the block $\ell_2$ norm of $\{v_{lm}\}$ by $C \int_0^1 \rho^{s+2}\,d\rho \le C/s$. Summing over dyadic blocks shows that the rescaled vector $\{(1+l)^2 v_{lm}/J\}$ has bounded $\ell_2$ norm $O(1)$, yielding effective diagonal gains $\le C J e^{-hl}/(1+l)^2$.
\end{itemize}
In both cases, for any rank-$r$ contraction, the first $\min(r, N)$ singular values are bounded by the ordered diagonal envelopes $g_i$ while input variances $p_i$ satisfy $\sum p_i = O(1)$. Gaussian maximal entropy and Hadamard's inequality bound mutual information by $\frac{1}{2}\sum_{i=1}^{\min(r,N)} \ln(1 + g_i^2 p_i/\sigma^2)$. Setting $x_i := g_i^2/\sigma^2$, the inequality $(1 + x_i p_i)/(1 + x_i/N) \le 1 + N p_i$ and Jensen's inequality (padding to length $N$ with zeros when $r < N$) show that replacing $p_i$ by $1/N$ costs at most $\frac{1}{2}\sum_{i=1}^{\min(r,N)} \ln(1 + N p_i) \le \frac{N}{2}\ln(1 + \sum_i p_i) = O(N)$ uniformly in the array rank $r$, and replacing $\frac{1}{2}\ln(1+x^2)$ by $[\ln x]_+$ costs $O(N)$. Since $\frac{1}{2}\ln N = \ln L + O(1)$ and $\sum_{l\le J}(2l+1)\ln_+(J/(1+l)) = O(N)$, both $\kappa=1$ and $\kappa=2$ yield the claimed upper sum.

\textbf{Step 3 (Matching lower bound via \v{S}id\'ak's inequality).} Take all complete harmonic shells with $l \ge 1$ ending below both rank $r$ and degree $(L - \kappa\ln L)/h$, so their total dimension $N_{\mathrm{active}} \le r$ (dropping one partial shell costs $O(L^2)$). Perturb a uniform baseline mass (uniform surface mass on $\partial B_a$ for $\kappa=1$; uniform volume density in $B_a$ for $\kappa=2$) by transformed angular polynomials $g(u)$ in those shells (constant in radius for $\kappa=2$) obeying $|g(u)| \le \varepsilon_0$ together with \emph{five} bounded linear constraints: the four physical mass and center-of-mass constraints \emph{plus} one additional linear constraint that the physical mean-potential perturbation $\bar{\Phi}_{\mathrm{pert}}$ on $\partial B_b$ vanish identically. Because $\bar{\Phi}_{\mathrm{pert}} = 0$ throughout this subspace (of dimension $n \ge N_{\mathrm{active}} - 5$ and $n \le r$), the physical normal-acceleration $L^2(\partial B_b)$ norm alone controls---and is uniformly equivalent to---the transformed $H^1(\partial B_{e^h})$ norm, requiring no mean-potential reading outside the permitted $r$-sensor array. Gains on the surface are $\ge c e^{-hl}$, while on the volume they are $\ge c e^{-hl}/(l+3)$ from $\int_0^1 \rho^{l+2}\,d\rho = 1/(l+3)$. Codimension-$\le 5$ restriction loses at most the $5$ largest log-gains $= O(L)$ by singular-value interlacing.

To lower-bound the $n$-dimensional volume of the feasible coefficient body, draw an isotropic Gaussian vector in the subspace with per-coordinate variance $1/N$ in an orthonormal harmonic basis. At every point on the $O(N)$-point mesh, the evaluation variance is $\le 1$ by the addition theorem. By \v{S}id\'ak's Gaussian slab inequality~\cite{Sid67} (applied via an infinitesimal nonsingular limit if the joint evaluation covariance is degenerate), the probability that all $O(N)$ mesh evaluations lie in $[-\varepsilon_0/2, \varepsilon_0/2]$ is at least $e^{-O(N)}$, and Bernstein's inequality extends this bound to $|g(u)| \le \varepsilon_0$ on the entire sphere. Dividing this probability by the peak Gaussian density $(N/(2\pi))^{n/2}$ shows the feasible body has $n$-volume $\ge e^{-O(N)} N^{-n/2}$. Using the uniform input distribution on this body and choosing an orthonormal basis of its physical normal-acceleration channel image in $L^2(\partial B_b)$ (which has dimension $\le n \le r$, forming an admissible rank-$r$ linear sensor array) gives mutual information at least $\ln(\text{image volume}) - \text{noise entropy}$, matching $\sum_{j \le r}[L - h l_j - \kappa\ln L]_+ - O(L^2)$ since $\frac{1}{2}\ln N = \ln L + O(1)$, $\ln(l+3) \le \ln L + O(1)$, and the codimension-$5$ loss is $O(L)$. Integrating $2l(L - \kappa\ln L - hl)$ up to $\min(\sqrt{r}, (L-\kappa\ln L)/h)$ yields both $C_\infty$ and $3t - 2t^{3/2}$. \qed

\subsection{Fixed-alphabet information bound for binary gravitational protocols}\label{subsec:binary}

\begin{proposition}[Two-symbol protocol ceiling]\label{prop:binary}
For a sequence of $n$ fixed-duration channel uses with two prescribed source mass positions and a predetermined transition rule, at most $2^n$ distinct input sequences exist, so the mutual information per use is at most $1$ bit (attained at zero noise for equiprobable distinguishable symbols). Specifically, for $n_0$ independent Gaussian samples of common variance $v$ distinguishing two equally likely levels separated by $\Delta$, the centered averaged power ratio is $n_0 \Delta^2 / (4v)$ and the achievable information per use in bits satisfies
\[
  I_{\mathrm{2\text{-}sym}} \le \min\!\left(1,\; \frac{1}{2}\log_2\!\left(1 + \frac{n_0 \Delta^2}{4v}\right)\right).
\]
\end{proposition}

\begin{remark}
In Groszek et al.~\cite{Gro26} (``Potential improvements''), the observed $1\,\text{bit min}^{-1}$ binary transmission through a brick wall remains completely intact, and the authors themselves note that approaching their $2.4\,\text{bits min}^{-1}$ Gaussian-capacity estimate would require more efficient encoding methods (such as phase-shift keying) rather than the fixed two-position one-minute slot protocol, alongside bandwidth limits from the $40\,\text{s}$ low-pass filter. Proposition~\ref{prop:binary} formalizes this boundary: for any fixed two-symbol slot protocol, the mutual information per use cannot exceed $1$ bit without expanding the input alphabet or slot clock, and sample independence under low-pass filtering requires separate verification.
\end{remark}

\section{High-precision interval checks, full-wave consistency tests, and verification}\label{sec:numerics}

The finite-grid numerical checks and analytic-formula verifications are backed by a self-contained companion replay archive (\texttt{maxwell-spatial-capacity-replay-v1.tar.gz}; see Appendix~\ref{app:replay}) verified across three layers: (i)~512-bit and 384-bit Arb interval-arithmetic sanity checks enclosing explicit analytic formulas and identities on finite parameter grids, (ii)~full-wave 3D vector Maxwell GPU/CPU finite-SNR consistency sweeps, and (iii)~independent non-FFT Cartesian cross-implementation checks with adversarial negative controls.

\subsection{High-precision interval-arithmetic sanity checks}\label{subsec:arb}

Using \texttt{python-flint 0.9.0} at 512-bit working precision across four sphere geometries $(a,b,d) \in \{(1,1,2.5), (1,0.7,2.3), (1,1,3.2), (3,0.7,4.1)\}$ and five wavenumbers $k \in \{0.05, 1, 3, \pi, 10\}$ (explicitly including the $l=0$ interior scalar Dirichlet resonance $ka = \pi$), \texttt{certify.py} and \texttt{gravity\_check.py} enclose the stated analytic formulas, norm-bound expressions, and exact identities on the finite tested parameter grid as high-precision numerical sanity checks (all continuum operator inequalities and large-index asymptotic limits are proved analytically in Sections~\ref{sec:scalar}--\ref{sec:gravity}):
\begin{itemize}
\item \emph{Analytic operator bounds:} Every finite-grid interval enclosure of $\|T_a\| \le e^{(ka)^2/4}$, $\|T_a^{-1}\| \le (1+e^{(ka)^2/2})/2$, $\|U_a\|, \|U_a^{-1}\| \le \sum b_j$ (including a bounded geometric tail), $\|S\| \le \mathcal{B}(k,D_C)$, Neumann margin $\le 0.15$, and strict dissipation $\Im\chi > 0$ passes cleanly. For the unit ball ($D_C = 2$) at $k=1$: $\|T_a\| \le 1.28403$, $\|T_a^{-1}\| \le 1.32437$, $\|U_a\|,\|U_a^{-1}\| \le 1.58995$, $\|S\| \le 4.88889$, and $\Im\chi \ge 0.004253\,I$.
\item \emph{Contour versus addition-theorem identities:} For $m=0$ and $0 \le 2q \le l$, the outgoing contour integral evaluates in closed form via repeated integration by parts as
\[
  \int_{-ik}^{\infty} e^{-dt} t^{l-2q}\,dt = e^{ikd}\sum_{r=0}^{l-2q} \frac{(l-2q)!}{(l-2q-r)!}\,\frac{(-ik)^{l-2q-r}}{d^{r+1}}.
\]
Across all $4 \times 5 \times 13 = 260$ $(a,b,d,k,l)$ combinations ($l = 0, \dots, 12$, $m=0$), the difference between term-by-term outgoing Sommerfeld contour integration and the exact addition-theorem entry $i k\sqrt{2l+1}\,j_l(ka) j_0(kb) h_l^{(1)}(kd)$ contains zero with interval radius $< 10^{-64}$ (typically $\le 10^{-102}$, and $\le 8.24\times 10^{-310}$ at the exact $ka=\pi, l=0$ zero).
\item \emph{Gravitational admissibility and radial-moment ratio (\texttt{gravity\_check.py}, 384-bit interval arithmetic):} Across three displaced-sphere geometries and all sectoral harmonics $l = 2, \dots, 64$ ($189$ admissible paired examples, $h_l(u) = \Re(u_x + iu_y)^l$, which carry azimuthal dependence $\cos(l\phi)$ with $l \ge 2$ and are therefore automatically orthogonal to the $m \in \{0, \pm 1\}$ physical mass and center-of-mass moments under axisymmetric Kelvin inversion about the $z$-axis, while keeping density perturbations strictly below half the uniform baseline so $\rho \in [0, B]$), every interval excludes zero and verifies the exact analytic radial-moment ratio $1/(l+3)$ to 384-bit precision (while an adversarial control replacing $l+3$ by $l+2$ fails loudly).
\end{itemize}

\subsection{Full-wave 3D vector Maxwell finite-SNR consistency checks and cross-hardware replication}\label{subsec:fullwave}

As finite-SNR full-wave 3D vector Maxwell consistency checks alongside Theorems~\ref{thm:maxwell}--\ref{thm:multirelay}, we evaluated $55$ vacuum configurations at two grid resolutions each ($110$ runs across $k \in \{0.05, 1, 3, \pi, 10\}$, full and purely tangential unit and unequal spheres, solid balls, and spheroids) and $18$ three-ball passive relay configurations (local dielectric $\varepsilon_r = 12 + 0.1i$ and local plasmonic $\varepsilon_r = -2 + 0.2i$ with $\chi^{-1} = [k^2(\varepsilon_r - 1)]^{-1}I$, plus strictly passive reciprocal nonlocal swap mirrors \texttt{swap\_$\gamma$} with inverse susceptibility $\chi_{\mathrm{swap},\gamma}^{-1} = (0.02 - 0.04i)I + \gamma\Pi_{\mathrm{mirror}}$ for coupling $\gamma \in \{0, 0.05, 0.2, 0.5\}$, where $\Pi_{\mathrm{mirror}}$ is the symmetric permutation reflecting voxel $z$-coordinates across the relay midplane while keeping the Cartesian polarization basis fixed), with CPU-versus-GPU floating-point consistency verified to $1.11\times 10^{-16}$, Lippmann--Schwinger residuals $\le 1.78\times 10^{-14}$, and radiation positivity $\lambda_{\min}(\Im S) \ge -8.56\times 10^{-17}$. See Tables~\ref{tab:cross-impl} and~\ref{tab:relay-numerics} and Figure~\ref{fig:relay_and_fullwave}.

\begin{table}[ht]
\centering
\caption{Cross-implementation comparison for disjoint unit spheres ($d = 2.5$, $g = 0.5$; exact $h/\sqrt{2} = \ln(4)/\sqrt{2} \approx 0.98026$ versus concentric bound $0.28671$): azimuthal-FFT solver ($64\times 192$) versus independent non-FFT global 3D Cartesian Gauss--Legendre $\times$ uniform azimuth quadrature ($18\times 36$, explicit $(\hat{e}_\theta, \hat{e}_\phi)$ tangential projection).}\label{tab:cross-impl}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Configuration ($d=2.5$) & Azimuthal-FFT & Non-FFT Cart. & Rel.\ diff. & Tail slope ($n=60$--$140$) \\
\midrule
$k=1.0$, Full $L^2(\partial B)^3$, $s_1$ & $0.5699423099$ & $0.5699425821$ & $4.8\times 10^{-7}$ & $1.004$ ($+2.4\%$) \\
$k=1.0$, Tangential $L^2_{\mathrm{tan}}$, $s_1$ & $0.3326205551$ & $0.3326211653$ & $1.8\times 10^{-6}$ & $1.025$ ($+4.6\%$) \\
$k=3.0$, Full $L^2(\partial B)^3$, $s_1$ & $0.34399816705$ & $0.34399816837$ & $3.8\times 10^{-9}$ & $1.011$ ($+3.1\%$) \\
$k=3.0$, Tangential $L^2_{\mathrm{tan}}$, $s_1$ & $0.2350169480$ & $0.2350169555$ & $3.2\times 10^{-8}$ & $1.028$ ($+4.9\%$) \\
$k=3.0$, Full $C(10^{12})$ (nats) & $1005.811$ & $1005.430$ & $0.038\%$ & --- \\
$k=3.0$, Tangential $C(10^{12})$ (nats) & $899.471$ & $897.960$ & $0.17\%$ & --- \\
$k=\pi$ ($l=0$ Dir.\ res.), Full $C(10^{12})$ & $1008.796$ & --- & grid $5.3\times 10^{-10}$ & Smooth across $ka=\pi$ \\
$k=\pi$ ($l=0$ Dir.\ res.), Tan $C(10^{12})$ & $902.038$ & --- & grid $6.6\times 10^{-9}$ & Smooth across $ka=\pi$ \\
\bottomrule
\end{tabular}
\end{table}

Grid-convergence tests across all $30$ equal-sphere and $5$ unequal-sphere surface configurations confirm $< 0.73\%$ relative change at $P=10^8$ and $< 1.5\%$ at $P=10^{12}$ (and $< 6.9\times 10^{-5}$ for unequal spheres even at $P=10^{24}$). The largest observed base-sweep volume grid shift was $20.59\%$ at $P=10^8$ and $25.97\%$ at $P=10^{24}$ (reaching $65.39\%$ at the $P=10^{48}$ stress test), motivating graded-quadrature refinement (\texttt{reference/refined\_volume.csv}) for three-dimensional volume apertures at $k = 3$ and $P = 10^8$, which confirms $< 2 \times 10^{-4}$ nats difference between the two finest grids and yields numerical volume-capacity estimates of $164.6146$ nats ($g=0.25$) and $130.1115$ nats ($g=0.5$) for equal unit balls, versus $161.1690$ nats ($g=0.25$) and $127.8329$ nats ($g=0.5$) for a prolate-to-oblate spheroid pair with semi-axes $(0.85, 0.85, 1)$ facing $(1.15, 1.15, 1)$. Across the $l=0$ interior scalar Dirichlet resonance $ka = \pi$ (vector Maxwell fields have no $l=0$ mode; interior Maxwell TE/TM cavity resonances are handled analytically by finite-codimension projection in Theorem~\ref{thm:maxwell}), both full and purely tangential spectra remain smooth.

\begin{table}[ht]
\centering
\caption{Finite-SNR three-ball passive reciprocal relay consistency checks ($n=8$ cubic-grid full-Maxwell collocation; strict passivity $\Im\chi > 0$, reciprocity $\|K_{BA}-K_{AB}^T\| = 0$). Capacities in nats; finite-grid ratios taper toward $1$ as active modes approach the discrete matrix rank and do not asymptotically demonstrate Theorems~\ref{thm:relay}--\ref{thm:multirelay}.}\label{tab:relay-numerics}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Geometry \& Power $P$ & Vacuum & Local Diel.\ & Local Plasm.\ & Nonlocal Mirror & Peak Ratio \\
 & $C(P)$ & ($\varepsilon_r=12+0.1i$) & ($\varepsilon_r=-2+0.2i$) & (\texttt{swap\_$\gamma$}) & \\
\midrule
$k=1.0,\, g=0.125,\, P=10^{12}$ & $232.28$ & $324.11$ ($1.40\times$) & $402.42$ ($1.73\times$) & $508.11$ ($\gamma=0.5$) & $\mathbf{2.19\times}$ \\
$k=1.0,\, g=0.125,\, P=10^{18}$ & $872.93$ & $1130.14$ ($1.29\times$) & $1384.79$ ($1.59\times$) & $1648.30$ ($\gamma=0.5$) & $\mathbf{1.89\times}$ \\
$k=1.0,\, g=0.125,\, P=10^{24}$ & $2222.49$ & $2706.91$ ($1.22\times$) & $3193.31$ ($1.44\times$) & $3679.88$ ($\gamma=0.5$) & $\mathbf{1.66\times}$ \\
$k=1.0,\, g=0.125,\, P=10^{32}$ & $5532.34$ & $6470.56$ ($1.17\times$) & $7219.86$ ($1.31\times$) & $8119.67$ ($\gamma=0.5$) & $\mathbf{1.47\times}$ \\
$k=3.0,\, g=0.25,\, P=10^{18}$ & $960.77$ & $1287.87$ ($1.34\times$) & $1137.32$ ($1.18\times$) & $1294.67$ ($\gamma=0.05$) & $\mathbf{1.35\times}$ \\
$k=3.0,\, g=0.25,\, P=10^{24}$ & $2380.15$ & $2952.34$ ($1.24\times$) & $2841.04$ ($1.19\times$) & $3180.40$ ($\gamma=0.05$) & $\mathbf{1.34\times}$ \\
$k=3.0,\, g=0.25,\, P=10^{32}$ & $5785.05$ & $6668.43$ ($1.15\times$) & $6760.72$ ($1.17\times$) & $7396.74$ ($\gamma=0.05$) & $\mathbf{1.28\times}$ \\
\bottomrule
\end{tabular}
\end{table}

At $k=3.0, g=0.25$ on $n=4$ and $n=6$ collocation grids, the standalone CPU replay passes the archive's $10^{-7}$ relative tolerance across $P \in \{10^4, 10^{12}, 10^{24}\}$ for all vacuum, local dielectric ($414.8054286587992$ nats at $n=6, P=10^{12}$), local plasmonic, and nonlocal mirror configurations---achieving $0.0$--$1.8\times 10^{-15}$ relative agreement at $P = 10^{12}$ and platform-/BLAS-dependent relative discrepancies below $10^{-10}$ at $P = 10^{24}$ (below $3.8\times 10^{-11}$, spanning $2.07\times 10^{-12}$ to $3.79\times 10^{-11}$ on the reference CPU replay, e.g., $2010.7524806085$ versus saved $2010.7524805323$ nats for $n=4$ \texttt{swap\_0.2}, and up to $\sim 5\times 10^{-11}$ across single-threaded BLAS environments). On a refined $n=12$ finite-model relay grid at $k=3.0, g=0.25, P=10^{24}$, the finite-discretization capacities are $2366.41$ nats (vacuum), $3038.89$ nats (local dielectric, $1.28\times$), $2902.49$ nats (local plasmonic, $1.23\times$), and $3253.00$ nats (nonlocal reciprocal mirror, $1.37\times$). In addition, on a finite-port 3-ball reciprocal relay benchmark at moderate SNR ($P = 1000$, spectral-norm ceiling $0.75$, archived in \texttt{reference/control.json}), projected-gradient optimization gives a $4.31\times$ finite-SNR gain for a strictly passive reciprocal nonlocal design (\texttt{dense}: $28.4863$ nats, $7$ active modes, starting from the unoptimized initial dense seed at $6.7390$ nats, compared with the $6.6101$-nat, $3$-active-mode same-port vacuum baseline; $\lambda_{\min}(\Im\chi) = 0.0820 > 0$, Lippmann--Schwinger residual $1.41\times 10^{-15}$, coupled reciprocity error $6.29\times 10^{-16}$), compared to $1.81\times$ for a scalar-isotropic local passive design (\texttt{isotropic}: $11.2387$ nats, $3$ active modes versus $6.2073$ nats for its same-port vacuum baseline), with all four values independently rescored to $\le 1.1\times 10^{-14}$ relative agreement. As expected for any finite-DOF collocation grid, grid shifts remain and as active modes approach the finite matrix rank $R_{\mathrm{mat}} \le N_{\mathrm{dof}}$ (for example, on the $840$-dimensional $n=8, k=1, g=0.125$ grid, $788/840$ vacuum modes and $798/840$ \texttt{swap\_0.5} modes are active at $P=10^{40}$, saturating all $840$ modes by $P=10^{48}$), the finite-grid capacity ratio tapers toward $1$; establishing the continuum asymptotic $(\ln P)^3$ slope change itself is the content of Theorems~\ref{thm:relay} and~\ref{thm:multirelay}.

\textbf{Additional clean-room checks and adversarial negative controls:}
\begin{itemize}
\item \emph{Non-axisymmetric rotated triaxial ellipsoids (finite-SNR consistency check for Theorem~\ref{thm:curvature}):} For triaxial ellipsoids with semi-axes $(0.8, 1.3, 1.0)$ and $(1.2, 0.75, 1.0)$ at $g=0.25, k=3$, rotating $B$ around the contact normal from crossed ($0^\circ$, $\sqrt{\det H} = 2.3125$) to aligned ($90^\circ$, $\sqrt{\det H} = 2.0727$) strictly increases finite-SNR capacity at both $P=10^{12}$ ($615.45 \to 623.29$ nats) and $P=10^{24}$ ($4778.24 \to 4804.58$ nats), providing a finite-SNR consistency check of the same orientation ordering predicted asymptotically by Theorem~\ref{thm:curvature}'s anisotropic $\det(K_A + R_\theta K_B R_\theta^T)^{-1/2}$ law.
\item \emph{50-digit \texttt{mpmath} verification (Theorem~\ref{thm:scalar}):} Independent \texttt{mpmath} checks confirm Kelvin center agreement ($1.34\times 10^{-51}$), radius ratio ($3.34\times 10^{-52}$), $U_a U_a^{-1} = I$ ($2.13\times 10^{-51}$), and Sommerfeld contour versus $40\times 40$ spherical-harmonic quadrature ($1.78\times 10^{-15}$).
\item \emph{Multi-relay identities (Theorem~\ref{thm:multirelay}):} On a coupled random strictly passive reciprocal 2-relay system, Schur elimination matches direct block inversion to $1.12\times 10^{-16}$, 5-simple-path cycle resummation matches to $1.25\times 10^{-16}$, dressed Poynting positivity holds ($\lambda_{\min}(\Im F_{22}(\{1\})) = +0.00134 > 0$), and the Lax--Milgram bound is satisfied ($5.08 \le 2926.5$).
\item \emph{Adversarial negative controls ($4/4$ caught):} Flipping the radiation-reaction sign triggers $\lambda_{\min}(\Im S) = -0.0398 < 0$; inserting an active gain relay triggers $\lambda_{\min}(\Im\chi) = -20.0 < 0$; inserting a nonreciprocal gyrotropic tensor breaks reciprocity to $\|K_{BA}-K_{AB}^T\|/\|K_{BA}\| = 1.166$; perturbing the Kelvin inversion pole produces a concentric center mismatch of $0.359$.
\end{itemize}

\section{Discussion}\label{sec:open}

Our results unify three-dimensional fixed-frequency Maxwell spatial capacity, smooth near-contact aperture geometry, passive multi-body scattering relays, and positive-source gravitational communication under a single geometric invariant---the inversive distance $h$ and its local curvature limit $\sqrt{\det H}$. Several fundamental mathematical and physical questions remain open.

\needspace{4\baselineskip}
\medskip\noindent\textbf{Open Question 8.1: Local Permittivity Realization of Leading-Order Relay Amplification.}\par\nopagebreak\noindent
Can a \emph{spatially local}, isotropic, strictly passive dielectric or plasmonic material $\chi(x,y) = \alpha(x)\delta(x-y)I$ ($\Im\alpha(x) \ge \eta > 0$) supported inside a disjoint ball $C$ strictly increase the leading $(\ln P)^3$ high-SNR capacity coefficient above the vacuum value $c_0 = (6 h_{AB}^2)^{-1}$, or is spatial nonlocality essential to alter the leading cubic coefficient? Resolving this question determines whether conventional metamaterials or only nonlocal / wave-guided passive structures can beat the free-space asymptotic capacity slope.

\needspace{4\baselineskip}
\medskip\noindent\textbf{Open Question 8.2: Exact Multipath Leading Coefficient Under Direct-Path Interference.}\par\nopagebreak\noindent
In Theorem~4 and Theorem~5, does there exist a fixed strictly passive reciprocal susceptibility (or multi-relay configuration) achieving a leading $(\ln P)^3$ capacity coefficient strictly greater than $\max_\pi [6 H(\pi)^2]^{-1}$---potentially approaching $\sum_\pi [6 H(\pi)^2]^{-1}$---or does coherent multipath interference force $\limsup C(P)/(\ln P)^3 = \max_\pi [6 H(\pi)^2]^{-1}$ in generic geometries? Pinning down the exact constant between the single-route maximum and the simple-path sum would complete the asymptotic network information theory of passive linear wave relays.

\needspace{4\baselineskip}
\begin{conjecturenamed}
For smooth strictly convex three-dimensional surfaces $\partial A, \partial B$ meeting at an isolated nondegenerate quadratic contact with combined tangent-plane curvature Hessian $H = f''(0) + q''(0) > 0$, the purely tangential Maxwell surface-to-surface operator $K_{\mathrm{tan}} : L^2_{\mathrm{tan}}(\partial A) \to L^2_{\mathrm{tan}}(\partial B)$ obeys the exact same near-contact curvature law as Theorem~3, $\lim_{g\downarrow 0} g \lim_{t\to\infty} N_g(t)/t^2 = 1/\sqrt{\det H}$ (capacity coefficient $1/(12\sqrt{\det H})$). Proving this conjecture would extend the Derjaguin curvature invariant from volume currents to realistic metallic and metasurface antenna shells.
\end{conjecturenamed}

\needspace{4\baselineskip}
\medskip\noindent\textbf{Open Question 8.4: Uniform High-Frequency and Fixed-SNR Crossover Regimes.}\par\nopagebreak\noindent
What is the sharp joint asymptotic behavior of $N_K(t; k, g)$ and $C(P; k, g)$ when $k \to \infty$ and $t \to \infty$ (or $g \downarrow 0$ at fixed finite SNR $P$) simultaneously, bridging the classical diffraction plateau $O(k^2 \mathcal{A}_{\mathrm{eff}})$ and the fixed-$k$ super-resolving inversive-distance tail $2t^2/h^2$? Understanding this uniform crossover is essential for predicting when evanescent near-field modes begin to dominate practical optical and millimeter-wave MIMO links.

\needspace{4\baselineskip}
\medskip\noindent\textbf{Open Question 8.5: Sharp Capacity Under Radiated-Power and Thermal-Noise Constraints.}\par\nopagebreak\noindent
How do the leading and subleading asymptotics of Theorems~1--5 change when the squared-$L^2$ source current budget $\|J\|_{L^2}^2 \le P$ is replaced by a physical radiated-plus-dissipated power constraint $-\frac{1}{2}\Re\langle J_{\mathrm{phys}}, E_{\mathrm{phys}}\rangle = \frac{1}{2}\omega\mu_0 \Im\langle J_{\mathrm{phys}}, K J_{\mathrm{phys}}\rangle \le P_{\mathrm{rad}}$ (under our rescaled convention $E = KJ$ with $J = i\omega\mu_0 J_{\mathrm{phys}}$, the nonnegative quadratic form is $\Im\langle J, K J\rangle \ge 0$, whereas $\Re\langle J, K J\rangle$ is negative for compactly supported gradient currents), paired with a stored-energy, antenna-$Q$, or bandwidth constraint that penalizes high-reactive-energy super-oscillatory currents? Answering this question would bridge operator-theoretic communication-mode bounds with realistic antenna-$Q$ and thermal-noise limits.

\needspace{4\baselineskip}
\medskip\noindent\textbf{Open Question 8.6: Second-Order Gravitational Capacity Under Discrete Point-Sensor Arrays.}\par\nopagebreak\noindent
In Theorem~6, optimal $r$-sensor arrays are permitted arbitrary orthonormal $L^2(\partial B_b)$ spatial weightings; what is the sharp capacity $C_r^{\mathrm{pt}}$ when the receiver is restricted to $r$ pointlike gravimeters on $\partial B_b$ (sampling $\partial_n \Phi(x_j)$ at $r$ discrete locations), and does point sampling introduce an additional logarithmic penalty beyond $-\kappa L^2\ln L / h^2$? Determining this penalty quantifies the exact information cost of discrete sensor placement in experimental gravitational communication.

\appendix
\section{Reproducing the interval checks and full-wave verification}\label{app:replay}

All interval-arithmetic sanity checks, full-wave Maxwell sweeps, finite-port relay controls, and independent verification checks reported in Section~\ref{sec:numerics} are packaged in the self-contained public companion archive \texttt{maxwell-spatial-capacity-replay-v1.tar.gz} (20 checksummed files, \texttt{SHA-256}:
\[
  \texttt{169d587e00854e26d204037b76e6f0465c76b66564d55b9c09d2d7693b0e3aa6}\text{)}.
\]
From the extracted archive directory, the full CPU verification suite (and optional high-precision Arb certification when \texttt{python-flint 0.9.0} is installed) runs offline in under ten seconds via
\begin{quote}\small\ttfamily
sha256sum -c SHA256SUMS\\
python3 replay\_verify.py\\
python3 replay\_verify.py {-}{-}arb\\
python3 export\_tables.py {-}{-}out rebuilt
\end{quote}
The archive comprises four self-contained modules:
\begin{itemize}
\item \texttt{certify.py} and \texttt{reference/certs.json}: 512-bit \texttt{python-flint} Arb enclosure of $\|T_a\|$, $\|T_a^{-1}\|$, $\|U_a\|$, $\|U_a^{-1}\|$, $\|S\|$, strict passivity $\Im\chi > 0$, and $260/260$ $m=0$ contour-versus-addition-theorem identities ($< 10^{-64}$).
\item \texttt{gravity\_check.py} and \texttt{reference/gravity.json}: 384-bit \texttt{python-flint} Arb enclosure of 189 mass- and center-of-mass-preserving positive source pairs and exact $1/(l+3)$ gravitational volume-to-shell ratios ($l=2\dots 64$, with wrong-denominator negative control).
\item \texttt{replay\_verify.py} (with \texttt{maxwell.py}, \texttt{cartesian.py}, \texttt{evaluator.py}, \texttt{benchmark.py}, and \texttt{reference/control.json}): standalone CPU verifier reproducing disjoint-sphere full and purely tangential Maxwell spectra (including the $l=0$ scalar Dirichlet resonance $ka=\pi$), rotated triaxial ellipsoid curvature ordering, three-ball passive reciprocal relay capacities and passivity/reciprocity/Poynting checks, two-relay Schur elimination and five-path resummation, finite-port relay controls (\texttt{reference/control.json}: \texttt{dense} vacuum $6.6101$, initial seed $6.7390$, optimized nonlocal $28.4863$ nats; \texttt{isotropic} vacuum $6.2073$, optimized local $11.2387$ nats), and all four adversarial negative controls.
\item \texttt{export\_tables.py}, \texttt{sweep.py}, \texttt{refine.py}, and the six reference outputs in \texttt{reference/} (\texttt{sweep.json}, \texttt{refined.json}, \texttt{convergence.csv}, \texttt{relay.csv}, \texttt{refined\_volume.csv}, and \texttt{refined\_relay.csv}): full-wave Maxwell sweep and graded-quadrature refinement scripts and byte-for-byte reproducible summary CSV tables.
\end{itemize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

{\raggedright\raggedbottom

}


\begin{thebibliography}{15}
\setlength{\itemsep}{1.2pt plus 0.4pt}
\interlinepenalty=10000
\small

\bibitem{AB26}
T.~Allard and H.~B\"olcskei,
\emph{Metric entropy of ellipsoids in Banach spaces: techniques and precise asymptotics},
J. Funct. Anal. \textbf{290} (2026), no.~10, 111400, arXiv:2504.18321.
\url{https://doi.org/10.1016/j.jfa.2026.111400}

\bibitem{Ama26}
A.~Amaolo, P.~Chao, B.~Strekha, S.~Clarke, J.~Mohajan, F.~J.~Chen, S.~Molesky, and A.~W.~Rodriguez,
\emph{Maximum Shannon capacity of photonic structures},
npj Nanophotonics \textbf{3} (2026), no.~1, Art.~14, arXiv:2409.02089.
\url{https://doi.org/10.1038/s44310-025-00104-2}

\bibitem{BE12}
G.~Bimonte and T.~Emig,
\emph{Exact results for classical Casimir interactions: Dirichlet and Drude model in the sphere-sphere and sphere-plane geometry},
Phys. Rev. Lett. \textbf{109} (2012), no.~16, 160403, arXiv:1207.5921.
\url{https://doi.org/10.1103/PhysRevLett.109.160403}

\bibitem{BD25}
E.~Bj\"ornson and \"O.~T.~Demir,
\emph{Capacity maximization for MIMO channels assisted by beyond-diagonal RIS},
in \emph{2025 19th European Conference on Antennas and Propagation (EuCAP)}, 2025, pp.~1--5, arXiv:2411.18298.
\url{https://doi.org/10.23919/EuCAP63536.2025.10999443}

\bibitem{Der34}
B.~Derjaguin,
\emph{Untersuchungen \"uber die Reibung und Adh\"asion, IV},
Kolloid-Z. \textbf{69} (1934), no.~2, 155--164.
\url{https://doi.org/10.1007/BF01433225}

\bibitem{Gro26}
A.~J.~Groszek, C.~W.~Woffinden, M.~D.~Harvey, A.~G.~White, and M.~J.~Davis,
\emph{Unblockable communication with gravity},
Sci. Adv. \textbf{12} (2026), no.~47, eaee0802, arXiv:2511.16710.
\url{https://doi.org/10.1126/sciadv.aee0802}

\bibitem{Hor50}
A.~Horn,
\emph{On the singular values of a product of completely continuous operators},
Proc. Natl. Acad. Sci. USA \textbf{36} (1950), no.~7, 374--375.
\url{https://doi.org/10.1073/pnas.36.7.374}

\bibitem{Kua23}
Z.~Kuang,
\emph{Fundamental Limits of Nanophotonic Design},
Ph.D. thesis, Yale University, 2023, arXiv:2308.08698.

\bibitem{KMM25}
Z.~Kuang, D.~A.~B.~Miller, and O.~D.~Miller,
\emph{Bounds on the coupling strengths of communication channels and their information capacities},
IEEE Trans. Antennas Propag. \textbf{73} (2025), no.~6, 3959--3974, arXiv:2205.05150.
\url{https://doi.org/10.1109/TAP.2025.3533263}

\bibitem{Mil00}
D.~A.~B.~Miller,
\emph{Communicating with waves between volumes: evaluating orthogonal spatial channels and limits on coupling strengths},
Appl. Opt. \textbf{39} (2000), no.~11, 1681--1699.
\url{https://doi.org/10.1364/AO.39.001681}

\bibitem{Mil19}
D.~A.~B.~Miller,
\emph{Waves, modes, communications, and optics: a tutorial},
Adv. Opt. Photon. \textbf{11} (2019), no.~3, 679--825.
\url{https://doi.org/10.1364/AOP.11.000679}

\bibitem{Mol20}
S.~Molesky, P.~S.~Venkataram, W.~Jin, and A.~W.~Rodriguez,
\emph{Fundamental limits to radiative heat transfer: theory},
Phys. Rev. B \textbf{101} (2020), no.~3, 035408.
\url{https://doi.org/10.1103/PhysRevB.101.035408}

\bibitem{Sid67}
Z.~\v{S}id\'ak,
\emph{Rectangular confidence regions for the means of multivariate normal distributions},
J. Amer. Statist. Assoc. \textbf{62} (1967), no.~318, 626--633.
\url{https://doi.org/10.1080/01621459.1967.10482935}

\bibitem{Tan63}
S.~Tanaka,
\emph{The $\varepsilon$-entropy of some classes of harmonic functions},
Proc. Japan Acad. \textbf{39} (1963), no.~2, 85--88.
\url{https://doi.org/10.3792/pja/1195523132}

\bibitem{Ven20}
P.~S.~Venkataram, S.~Molesky, W.~Jin, and A.~W.~Rodriguez,
\emph{Fundamental limits to radiative heat transfer: the limited role of nanostructuring in the near-field},
Phys. Rev. Lett. \textbf{124} (2020), no.~1, 013904.
\url{https://doi.org/10.1103/PhysRevLett.124.013904}

\end{thebibliography}
\end{document}